\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,microtype,needspace,etoolbox}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\hypersetup{pdftitle={Sharp stability for shadows of linear and affine subspaces},pdfauthor={Zirun Nie},pdflang={en}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\pretocmd{\section}{\Needspace{9\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{6\baselineskip}}{}{}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\G}{\operatorname{Gr}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\symd}{\mathbin{\triangle}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\diag}{diag}

\begin{document}
\begin{center}
{\fontsize{18bp}{22bp}\selectfont\bfseries
Sharp stability for shadows of linear\\
and affine subspaces\par}
\vspace{6pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 1.0, 31 December 2026
\end{center}

\noindent\textbf{Abstract.}
We determine the optimal stability exponent for Grassmannian shadows and classify equality for affine families of positive-dimensional planes, answering two questions of Nowicki and Eve. The exponent is $1/2$ over the real numbers, the complex numbers and the quaternions, for all pairs of ranks. Our estimate controls both families by caps about the same line. It is uniform down to vanishing relative measure when distances and deficits are measured in units of the corresponding cap derivatives. In affine space the extremizers are the families of planes meeting a common ball, up to null sets. We prove sharp stability there as well.
At small volume we recover the center by exchanging rows of two random matrices, and the scale by comparing two projective variations. We also obtain the exact leading stability coefficients by reducing both boundaries to one function on a sphere. The odd functions in this variational problem give the coefficient for orthogonality avoidance and, over the reals, for the Euclidean isodiametric inequality. In the plane the latter coefficient is $2\sqrt{2\sqrt{3}/\pi-1}$. We determine its counterparts for every admissible radius on the sphere and in hyperbolic space, including the limiting regimes of antipodal and unbounded diameter. The unrestricted quotient gives sharp asymptotic stability for pairs of quermassintegrals. For the isoperimetric problem we compute the optimal leading Hausdorff coefficients in every dimension. In Euclidean three-space the optimal local bound in the quotient of Bove, Croce and Pisante is $128\pi^3$.

\section{Shadows and extremal families}\label{sec:intro}

Consider a collection of lines in three-dimensional affine space and all the planes containing one of these lines. Specify the size of the collection by choosing a uniform direction and measuring the area of the corresponding set of offsets. For the planes use the mean length of the sets of offsets. Lines meeting the unit ball have size $\pi$, and their planes have size $2$. How much can the line family change if the second number is allowed to increase to $2(1+\eps)$ while the first stays fixed?

We show that after a translation the proportion of lines that must be changed is $O(\sqrt{\eps})$. The same translation works for the planes. This example illustrates a distinction from projection problems for point sets. The set of offsets can have a different shape and center in every direction. It is the requirement that all the projections fit inside one family of planes that forces a common center.

In the compact version a family of $a$-planes through zero casts a shadow on the $m$-planes by inclusion. The minimizing families consist of the subspaces that meet a fixed circular cone. Nowicki and Eve \cite[Theorems~10 and 11, Corollary~13 and p.~22]{NE} gave the sharp profile, a fourth-root stability estimate for interior masses and the real affine inequality. They asked for the optimal exponent and for the affine equality cases in positive input dimension. The real line-to-hyperplane case of the interior square-root estimate is due to Tolmachev \cite[Theorem~1]{Tol}. Our first result includes the entire mass range. Its two endpoint regimes are essential for the affine result.

\subsection{The compact inequality}

Let $\F$ be $\R$, $\mathbb C$ or $\mathbb H$, let $d=\dim_{\R}\F$, and use right vector spaces. Throughout,
\[
 1\le a<m<N,\qquad
 D=d(N-a),\quad L=d(N-m),\quad q=L/D,\quad p=dN .
\]
Write $G_i=\G_i(\F^N)$ with invariant probability $\mu_i$. A flag $(E,F)$ of ranks $a,m$ has $E\subset F$. Its invariant probability can be sampled by taking $E$ uniform and then $F$ uniform among its extensions. Call $A\subset G_a$, $B\subset G_m$ a \emph{shadow pair} if
\[
 \Prob(E\in A,\ F\notin B)=0 .
\]
All measures are completed. The condition includes the ordinary shadow, the set of $F$ containing some member of $A$, whenever this shadow is measurable. For Borel $A$ the ordinary shadow is analytic. The smallest admissible $B$ modulo null sets is the essential shadow, defined by positivity of the conditional probability of $A$ given $F$.

For clarity we record the density argument that also works for affine flags. At any flag, the two maps to the individual planes are smooth submersions, and the measures have positive smooth densities in local charts. In a submersion chart the inverse image of a density-one point of a set is made up of density-one points of its inverse image, by the product description. This property is unchanged under smooth coordinate changes. A flag joining a density-one point of the input to a density-one point of the complement of the output would therefore force a positive measure of forbidden flags. Thus the ordinary shadow of the density-one input lies in the output modulo a null set.

For a unit vector $e$ let
\[
 y_i(E,e)=|P_E e|^2,\qquad C_i(e,t)=\{E:y_i(E,e)>t\}.
\]
Here $P_E$ is orthogonal projection. The law of $y_i$ has beta density $f_i$ with parameters $di/2,d(N-i)/2$, by normalizing a standard real Gaussian vector. Put
\[
 B_i(t)=\int_t^1 f_i(s)\dd s,\quad
 \Gamma_i(t)=2t(1-t)f_i(t),\quad
 H(x)=B_m(B_a^{-1}(x)).
\]
The letter $B$ without a subscript denotes the output family. Both shadows of $C_a(e,t)$ equal $C_m(e,t)$ up to null sets. Indeed, a plane in the latter cap contains a line whose squared projection of $e$ exceeds $t$, and a relatively open set of its $a$-planes has the same property.

Fix $0<x=\mu_a(A)<1$ and $t=B_a^{-1}(x)$. Write
\begin{equation}\label{eq:delta}
 \Delta=\mu_m(B)-H(x),\qquad \delta=\Delta/\Gamma_m(t).
\end{equation}
The factor $\Gamma_i$ is the derivative of cap mass with respect to $\log r$ for $r=\sqrt{(1-t)/t}$. It is comparable with $\min(B_i(t),1-B_i(t))$, uniformly for $0<t<1$. For $S_a=A$, $S_m=B$ put
\begin{align}
 \mathcal D_i(e)&=\frac{\mu_i(S_i\symd C_i(e,t))}{\Gamma_i(t)},\label{eq:dist}\\
 \mathcal M_i(e)&=\frac{1}{\Gamma_i(t)}
 \int_{S_i\symd C_i(e,t)}\min\left(1,\frac{|y_i(E,e)-t|}{t(1-t)}\right)\dd\mu_i(E).
 \label{eq:moment}
\end{align}

\begin{theorem}[Uniform shadow stability]\label{thm:main}
For every shadow pair, $\Delta\ge0$. There is a unit vector $e$ such that
\[
 \mathcal M_a(e)+\mathcal M_m(e)\le C\delta,\qquad
 \mathcal D_a(e)+\mathcal D_m(e)\le C(\sqrt{\delta}+\delta).
\]
The constant depends only on $\F,N,a,m$. At each fixed $0<t<1$ the exponent $1/2$ is optimal, even for ordinary shadows of open sets.
\end{theorem}

A strip $|y_i-t|\le s\,t(1-t)$ has probability at most $C s\Gamma_i(t)$ for $0<s\le1/2$, by the density formula. Splitting the integral into this strip and its complement proves the second bound from the first. For $\delta$ bounded away from zero both bounds follow from the masses alone. Only the limit $\delta\to0$ needs study. We use $C$ for positive constants depending on the fixed ranks and field, also on a specified compact interval when working on such an interval.

\begin{corollary}[Orthogonality]\label{cor:indep}
Suppose $2a<N$ and the invariant probability of an orthogonal pair in $A\times A$ is zero for $A\subset G_a$. Then
\[
  \mu_a(A)\le B_a(1/2),\qquad
  \inf_e\mu_a(A\symd C_a(e,1/2))
     \le C\sqrt{B_a(1/2)-\mu_a(A)} .
\]
The exponent is optimal even when $A$ contains no orthogonal pair.
\end{corollary}

\begin{proof}
Take $m=N-a$ and $B=G_m\setminus\{E^\perp:E\in A\}$. Then $1-x\ge B_m(t)=1-B_a(1-t)$, giving $t\ge1/2$. Near equality, both $\delta$ and the change of cap mass are bounded by a constant times the mass deficit. The other cases follow by increasing the constant. We give sharp examples below.
\end{proof}

\subsection{The affine inequality}

Set $n=N-1$, $j=a-1$, $k=m-1$. An affine $i$-plane in $\F^n$ is $U+z$ with $z\in U^\perp$. Its measure $\nu_i$ is invariant probability in $U$ times Lebesgue measure in $z$ divided by the volume of the unit ball in $\R^{d(n-i)}$. Write $\mathcal B_i(w,R)$ for planes meeting the open ball of radius $R$ centered at $w$. Its measure is $R^{d(n-i)}$.

The affine shadow pair condition means that for $\nu_j$-almost all $U+z$ in $\mathcal A$ and almost every $V\supset U$ of dimension $k$, the plane $V+P_{V^\perp}z$ belongs to $\mathcal B$. It also holds when $\mathcal B$ is the ordinary shadow of the Borel family $\mathcal A$.

\begin{theorem}[Affine shadow stability]\label{thm:affine}
Suppose $\nu_j(\mathcal A)=R^D$ with $0<R<\infty$, and $\nu_k(\mathcal B)=(1+\eps)R^L<\infty$ for an affine shadow pair. Then $\eps\ge0$ and there is a point $w\in\F^n$ such that
\[
 \frac{\nu_j(\mathcal A\symd\mathcal B_j(w,R))}{R^D}
 +\frac{\nu_k(\mathcal B\symd\mathcal B_k(w,R))}{R^L}
 \le C(\sqrt{\eps}+\eps).
\]
Equality in the volume inequality holds exactly for a common ball modulo null sets on both sides. The exponent is optimal for ordinary shadows.
\end{theorem}

For the actual shadow of a Borel family, the condition on the output is significant. A null collection of input planes can add a positive measure of planes to the shadow. If the input agrees almost everywhere with a ball family, its essential shadow agrees almost everywhere with the corresponding ball family. Equality for the actual shadow requires that the additional planes outside this family have measure zero.

\subsection{Earlier results and the proof}

For real lines, the compact profile is the orthogonal neighborhood inequality of Ibiapina, Gomes, Pio, Belo and Ferreira \cite[Theorem~1.1 and Corollaries~4.1 and 4.4]{IGPBF}. They proved qualitative stability and the double-cap conjecture. Taking the orthogonal complements of the hyperplanes gives their formulation. Tolmachev's quantitative theorem \cite{Tol} keeps the cap radii in a compact subinterval of $(0,\pi/2)$. We adapt his use of cone-preserving transformations and weighted errors to the matrix variation of \cite{NE} in the interior. We give the underlying sharp comparison with its proof to specify all ingredients used here.

For a real point input, the affine shadow measures the average volume of the projections onto $(n-k)$-planes. Karasev, Petrunin and Plakhov \cite{KPP} proved the sharp mean shadow inequality and a chain of inequalities for the normalized projection radii. Abas \cite{Abas} obtained sharp stability for hyperplane projections. Together these results already imply the square-root estimate on both sides for all real point projections. Indeed, compact approximation and the chain give the input estimate. At unit input volume, if the symmetric difference from a ball has measure $\alpha$, projecting the intersection gives a common part of the two shadows of measure at least $(1-\alpha/2)^q$. This proves the output estimate as well. For the essential shadow one may first take the density-one representative of the input. Its ordinary shadow is contained in the prescribed output modulo a null set, by the density argument above. Our affine theorem treats arbitrary input ranks and uses one argument for the three fields.

At small input measure the infinitesimal comparison permits two very different limits. One consists of planes through a fixed line. The other is uniform measure on the whole Grassmannian, even though the original inputs occupy a vanishing proportion of it. We exclude this second possibility using a row exchange that preserves volume on pairs of matrices. A positive fraction of exchanges succeed by a projection estimate. Repetition would smooth a marginal that must stay on sets of vanishing volume.

The first limit identifies a line but leaves the scale open. We rescale by a radius containing most of the input. Two second variations in the affine chart, a compactification and a projective shear, bound the second moment of the output from opposite sides. Their distinct coefficients rule out further collapse. A variation preserving the unit ball then makes this comparison quantitative. We derive the affine conclusion in Section~\ref{sec:affine} by zooming in on small caps.

\subsection{The two asymptotic constants and their geometric consequences}

Even for lines in three dimensions the leading term reveals a difference between two uses of the shadow inequality. One may prescribe the mass of a line family and ask how far it is from a cap if its shadow is nearly minimal. One may instead require the family to contain no orthogonal pair and ask how far it is from a largest such family. In the second problem the output, after taking orthogonal complements, must fit inside the complement of the input. At first order the displacements at opposite directions therefore cancel. In the first problem they are free to have the same sign.

Theorem~\ref{asy:sharp} computes both leading terms at once. The boundary of a family of planes has extra variables recording the directions in a plane. We show that all these variables disappear in the first variation. The common displacement lives on the sphere of closest lines. Changes of center remove the linear functions, and the remaining cost is a quadratic differential form. In the real case on $S^{n-1}$ it is
\[
 \mathcal E(f)=\frac{1}{n-1}\int|\nabla_S f|^2\dd\sigma-\int f^2\dd\sigma
\]
on functions of mean zero, with $\sigma$ the probability measure. The constants $\mathfrak C$ and $\mathfrak C_{\rm odd}$ measure the largest $L^1$ distance to the linear functions at unit cost, respectively without and with the oddness constraint. Over each of the three fields, $\mathfrak C>2\mathfrak C_{\rm odd}/\sqrt\pi$. On the circle the two optimizers have four and six alternating arcs, respectively.

For a Euclidean set of diameter two, put $\delta=|B|/|E|-1$ with $B$ the unit ball. Maggi, Ponsiglione and Pratelli \cite[Theorem~1 and Remark~4]{diam:MPP} proved the square-root bound and discussed its constant. We obtain the optimal leading term
\[
 \inf_z\frac{|E\symd(z+B)|}{|B|}
 \le \left(\sqrt{\frac{2n}{n-1}}\,\mathfrak C_{\rm odd}+o(1)\right)\sqrt\delta .
\]
Theorems~\ref{pole:uniform} and \ref{hyp:uniform} determine the corresponding asymptotics at a prescribed deficit uniformly over the radius. Near antipodal diameter one must compare the relative deficit with the distance from the antipodal threshold. On the two-sphere the circumradius has successive jumps governed by a disk covering problem (Theorem~\ref{ring:pole}). For hyperbolic disks a different transition occurs if one asks for concentric inner and outer radii. Three equal contacts give way first to a triple with exactly two equal weights and then to two opposite contacts. Corollary~\ref{ring:threshold} gives both transition values.

The unrestricted constant occurs when the constraint compares averages of projections. Theorems~\ref{diam:sharp}, \ref{caf:sharp} and \ref{mod:sharp} compute the optimal leading coefficients, including for nonsmooth convex bodies. In the curved spaces the invariant measures of planes of different ranks have a common density in the central chart. This is why the same quadratic form survives the change of curvature. For the distance between the boundaries in the Hausdorff metric the dimension plays a different role. In ambient dimensions two, three and at least four the optimal orders at deficit $D$ are, respectively,
\[
 \sqrt D,\qquad \sqrt{D\log(1/D)},\qquad D^{2/(n+1)} .
\]
For geodesic circles the leading coefficients distinguish a prescribed radius from a free radius (Proposition~\ref{haus:plane}). A quadratic harmonic and a localized cap give explicit tests of the earlier coefficients and powers in Sections~\ref{vw:section} and \ref{haus:section}.

For the isoperimetric problem in dimension three, the optimal squared Hausdorff distance divided by $D\log(1/D)$ tends to $1/(8\pi)$ in the sense of Theorem~\ref{log:sharp}, with $D$ the unnormalized area excess at fixed volume. In the quotient of Bove, Croce and Pisante \cite{log:BCP} this gives an optimal local lower bound six times the one used to prove existence of a global minimizer. In dimension at least four the leading term comes from a point constraint on a tangent plane. The outward and inward point energies are different. The proof of Theorem~\ref{hd:sharp} uses their interaction to treat contacts that approach each other on the scale of the perturbation.

\section{Projective variations and the compact profile}\label{sec:comparison}

We give the comparison argument of \cite[Sections~15--18]{NE}, including a direct compactness proof. We will also use its second variation for probability measures singular with respect to $\mu_i$.

\subsection{The flag average}

\begin{lemma}\label{lem:compact}
The averaging operator $Tf(F)=\E(f(E)\mid F)$ on flags is compact from $L^2(G_a)$ to $L^2(G_m)$.
\end{lemma}

\begin{proof}
Use the compact connected group $K=\mathrm{SO}(N),\mathrm U(N)$ or $\mathrm{Sp}(N)$, respectively. Lift functions to $K$ by their values on the images of the standard coordinate planes. Let $K_i$ be the identity component of the stabilizer of the standard $i$-plane. The lifted $T$ and $T^*$ act by right averages over $K_m$ and $K_a$, respectively. In the real case the connected blocks already act transitively on the relevant unoriented fibers.

Write $b=N-m$. The multiplication map from $b+1$ consecutive pairs of factors $K_a,K_m$ to $K$ has surjective differential somewhere. To see this, take $U_0=I$ and choose $U_s\in K_a$ carrying the coordinate vector $e_{a+1}$ to $e_{m+s}$ by a rotation in their plane, $1\le s\le b$. Take the $K_m$ factors equal to $I$ and the $K_a$ factors successively equal to
\[
 I,\ U_0^{-1}U_1,\ U_1^{-1}U_2,\ \ldots,\ U_{b-1}^{-1}U_b .
\]
After right translation the image of the differential contains the Lie algebras of $K_a,K_m$ and the conjugates of the latter by all $U_s$. The two original algebras contain all skew-Hermitian blocks except possibly the entries joining the first $a$ coordinates to the last $b$. These entries occur in the conjugates.

Analyticity and connectedness give full rank almost everywhere. In submersion coordinates the pushforward of product Haar probability has a density, hence the full pushforward has an $L^1$ density. Convolution by that density is compact on $L^2(K)$ by approximation in $L^1$ by continuous kernels. This proves compactness of $(T^*T)^{b+1}$ on the lifted input subspace, and the spectral theorem gives the claim.
\end{proof}

For any continuous increasing function $H_0$ on $[0,1]$, the maximum of $H_0(\mu_a(A))-\mu_m(B)$ over shadow pairs is attained. Indeed, take weak limits in $L^2$ of the indicators of $A$ and of $G_m\setminus B$ along a maximizing sequence. The limits $f,g$ belong to $[0,1]$ and $\langle Tf,g\rangle=0$ by Lemma~\ref{lem:compact}. Replacing them by the indicators of their positive sets preserves this identity and weakly increases the objective.

\subsection{A matrix identity}

For a positive Hermitian matrix $M$ let $\det_{\F} M=(\det_{\R}M)^{1/d}$. For an invertible map $T$ write $D(T)$ for the product of its singular values, each counted once over $\F$. The factor $D(T|E)$ has the same meaning for a restriction. The action $E\mapsto TE$ has Jacobian
\begin{equation}\label{eq:jac}
 J_i(T,E)=D(T)^{di} D(T|E)^{-p}.
\end{equation}
Indeed the tangent space consists of maps from $E$ to $E^\perp$. The derivative acts on the right by $(T|E)^{-1}$ and on the left by the induced map on quotient spaces. The latter has singular-value product $D(T)/D(T|E)$. Taking real volume gives \eqref{eq:jac}. The action preserves null sets also on the smooth compact flag manifold.

Use the real inner product $\langle U,V\rangle=\operatorname{Re}\tr(UV)$ on Hermitian matrices. For a finite measure $\alpha$ on $G_i$ set
\[
 f_\alpha(T)=\int J_i(T,E)\dd\alpha(E).
\]
Its first and second derivatives at zero in $Z\mapsto f_\alpha(\exp Z)$, for $Z$ Hermitian, will be denoted by $G_\alpha,Q_\alpha$. Scalars do not affect the action. When $\alpha=\mu_i|_A$ we write $f_A,G_A,Q_A$. Direct differentiation gives
\begin{align}
 g_i(P)&=d(iI-NP),\qquad G_\alpha=\int g_i(P_E)\dd\alpha(E),\label{eq:gradient}\\
 Q_\alpha[Z,Z]&=\int \big(\langle g_i(P_E),Z\rangle^2
             -2p\|(I-P_E)ZP_E\|_{\mathrm{HS}}^2\big)\dd\alpha(E).
 \label{eq:q}
\end{align}
In fact the log of the restricted singular-value product is one half the log determinant of $U^*\exp(2Z)U$ for an orthonormal frame $U$ of $E$. Its derivatives along $Z$ are $\operatorname{Re}\tr(P_E Z)$ and $2\|(I-P_E)ZP_E\|_{\mathrm{HS}}^2$. The real determinant convention proves the same formulas over $\mathbb H$. These functions are real analytic near every invertible map by compactness and \eqref{eq:jac}.

Let $\Psi$ be the linear map on symmetric forms defined by $\Psi(v\otimes v)=v^2$ under the inner product identification. It sends positive semidefinite forms to positive semidefinite matrices. We have
\begin{equation}\label{eq:psi}
 \Psi(Q_\alpha)=\lambda_i G_\alpha,\qquad
 \lambda_i=-d(N-2i)/2 .
\end{equation}
For a coordinate projection $P$ the second term in \eqref{eq:q} is $-p$ times orthogonal projection onto the Hermitian off-diagonal block between $P$ and $I-P$, as a quadratic form. The sum of squares of an orthonormal basis of that block is
$d((N-i)P+i(I-P))/2$. Subtracting $p$ times this matrix from $g_i(P)^2$ gives $\lambda_i g_i(P)$, as required.

\begin{lemma}[Vanishing first variation]\label{lem:flat}
Let $\alpha,\beta$ be finite positive measures of ranks $a,m$, respectively. Suppose $H_0$ is twice continuously differentiable near $f_\alpha(I)$ with $H_0'>0$, and
$H_0(f_\alpha(T))-f_\beta(T)$ has a local maximum at $I$. If $G_\alpha=0$, then $\alpha$ is a multiple of invariant measure.
\end{lemma}

\begin{proof}
Put $f=f_\alpha$, $g=f_\beta$, $c=H_0'(f(I))$. If $f(\exp Z)-f(I)$ has first nonzero term of degree $j$, then $j\ge2$. The function
\[
 u(T)=c(f(T)-f(I))-(g(T)-g(I))
\]
satisfies $u(\exp Z)\le C|Z|^{2j}$ near zero. Its average under $Z\mapsto RZR^*$ for $R\in K$ vanishes, since the conjugation average of either Jacobian in \eqref{eq:jac} is one. A first nonzero term of lower degree would have one sign and zero average on every conjugacy orbit, which is impossible. Thus $u(\exp Z)=O(|Z|^{2j})$.

Differentiate $u(\exp Y\exp Z)$ at $Y=0$. Left unitary factors disappear by \eqref{eq:jac}, so the log strain in the argument is
\[
 \frac12\log(\exp Z\exp(2Y)\exp Z).
\]
The first and second derivatives in $Y$ are $O(|Z|^{2j-1})$ and $O(|Z|^{2j-2})$ for the composite function $u$. By the Jacobian chain rule, \eqref{eq:psi} holds at this new base for the left variations of $f$ and $g$, using the measures transported with their Jacobian weights. Applying $\Psi$ to the second derivative and subtracting $\lambda_m$ times the first gives
\[
 c(\lambda_a-\lambda_m)\nabla_Y f(\exp Y\exp Z)|_{Y=0}=O(|Z|^{2j-2}).
\]
The strain change has invertible derivative in $Y$ near the origin. This contradicts the nonzero term of degree $j-1$ in the gradient. Thus $f$ is constant for positive definite maps by analyticity.

For completeness, these Jacobians determine even singular measures. For $P\in G_a$ let $T_P$ act by $\eps$ on $P$ and by one on $P^\perp$. The kernel $J_a(T_P,E)$ is symmetric in $P,E$, by the singular values of the overlap of orthonormal frames. Against $\mu_a(E)$ it gives the law of $T_P^{-1}E$ for uniform $E$, which converges weakly to the point mass at $P$ as $\eps\downarrow0$. The projection of a generic $E$ onto $P$ is invertible. Integrating the identity $f(T_P)=\alpha(G_a)$ against a continuous test function of $P$ and using symmetry and bounded convergence proves the lemma.
\end{proof}

\subsection{The sharp comparison}

\begin{proposition}[Nowicki and Eve {\cite[Theorem~10]{NE}}]\label{prop:profile}
For shadow pairs $\mu_m(B)\ge H(\mu_a(A))$. At equality with $0<\mu_a(A)<1$ both sets agree almost everywhere with caps about a common line at the threshold $t$.
\end{proposition}

\begin{proof}
Write $K_0=d(m-a)>0$. Differentiating the beta tails gives
\begin{equation}\label{eq:slope}
 H'(x)=f_m(t)/f_a(t),\qquad H''(x)/H'(x)=-K_0/\Gamma_a(t).
\end{equation}
In particular $H$ is concave. At an interior maximizing pair for $H_0(\mu_a(A))-\mu_m(B)$, first and second variations give
\[
 G_B=H_0'G_A,\qquad
 H_0''G_A^2-K_0 H_0'G_A\preceq0
\]
by \eqref{eq:psi}. Here $H_0$ is smooth with strictly positive derivative in the interior. Lemma~\ref{lem:flat} excludes $G_A=0$ since a restricted indicator measure of intermediate mass is not proportional to $\mu_a$. The trace is zero, so there is a least eigenvalue $-\gamma<0$. Let $e$ be a corresponding unit eigenvector. Integration over the upper tail maximizes the integral of $d(Ny_a-a)$ at mass $x$, giving
\begin{equation}\label{eq:bathtub}
 \gamma\le\gamma_*=\Gamma_a(t),\qquad
 \gamma_*-\gamma=p\int_{A\symd C_a(e,t)}|y_a(E,e)-t|\dd\mu_a(E).
\end{equation}
The first identity for the cap integral follows by differentiating $2t(1-t)f_a(t)$. The contracted inequality implies $H_0''/H_0'\le -K_0/\gamma\le H''/H'$.

If the comparison failed, choose $H_0(0)=0$, $H_0(1)=1$ with derivative proportional to $\exp(\eps x)H'(x)$. A sufficiently small $\eps>0$ preserves a strict violation, so the maximum is positive and attained at an interior mass. This contradicts $H_0''/H_0'=H''/H'+\eps$. At equality take $H_0=H$. Then $\gamma=\gamma_*$ and \eqref{eq:bathtub} forces the input cap. The essential shadow and the output mass force the other cap.
\end{proof}

We will use the following consequence. On compact interior mass intervals, sequences with $\Delta\to0$ have subsequences converging in measure to a pair of extremal caps. Indeed the compactness argument at the start of the section gives equality for the supports of the weak limits. Strict monotonicity forces both limiting functions to be indicators, and convergence of the norms gives strong $L^2$ convergence.

\section{Square-root stability away from the endpoints}\label{sec:interior}

Here $t$ ranges over a fixed compact subinterval of $(0,1)$. The comparison proof used all projective variations. At an extremal pair a general variation may introduce an error independent of the original deficit. We use the observation of Tolmachev \cite[Section~2]{Tol} that the relevant directions can be realized by paths along which the model pair remains extremal.

Choose $e,\gamma,\gamma_*$ as in \eqref{eq:bathtub}. Set
\[
 s_i=p\int_{S_i\symd C_i(e,t)}|y_i(E,e)-t|\dd\mu_i(E),\qquad s=s_a+s_m .
\]
We prove $s\le C\Delta$. Suppose along a sequence that $\Delta=o(s)$ and $s>0$. Necessarily $\Delta\to0$. By compactness and the simple least eigenvalue of a cap gradient, $\gamma/\gamma_*\to1$. Indeed the cap gradient has eigenvalue $-\gamma_*$ on the axis and a common positive eigenvalue on its orthogonal complement. Moreover
\begin{equation}\label{eq:sign}
 e^*G_Ae=-\gamma=-\gamma_*+s_a,\qquad
 e^*G_Be=-H'\gamma_*+s_m+d(m-Nt)\Delta .
\end{equation}

Write $P=ee^*$ and $W(T)=H(f_A(T))-f_B(T)\le0$. Consider the functions
\[
 W_0(z)=W(\exp(zP)),\quad
 W_1(z)=\E_u W(\exp(zL_u)),\quad
 L_u=\sqrt{2}\big(t e u^*+(1-t)u e^*\big),
\]
where $u$ is uniform on the unit sphere of $e^\perp$. The first path takes caps to caps with a common new threshold. For the second,
\[
 L_u^*(P-tI)+(P-tI)L_u=0 .
\]
It preserves the open positive cone of $P-tI$. Since a subspace belongs to the cap precisely when it meets this cone, the two caps are preserved for all ranks. Thus both functions vanish identically for the reference pair.

On a fixed neighborhood of zero the derivatives through order four of $W_0,W_1$, including order zero, are $O(s)$. To verify this, subtract the corresponding cap integrals in the two masses. Each difference and its derivatives are $O(\sqrt{s})$ by the strip estimate and the smooth Jacobian. After averaging, the Jacobian depends only on $y_i$ by invariance under the stabilizer of $e$. Its derivatives in $z$ have bounded first derivative in $y_i$ near $t$. One may evaluate them on the plane generated by
$\sqrt{y_i}e+\sqrt{1-y_i}u_0$ and a fixed $(i-1)$-plane perpendicular to $e,u_0$. Subtract the averaged value at $t$. The integral of the remainder is $O(s)$, and the subtracted value contributes at most $C\Delta$ because the signed masses are zero and $\Delta$. The same argument applies to the axial path without averaging. Taylor expansion of $H$ at the transformed model mass, independent of $u$, leaves a remainder with derivatives $O(s)$, since each term contains two factors of size $O(\sqrt{s})$. This proves the bound.

For either function, its value at zero is $-\Delta$. Using both signs of a fixed small $z$, dividing by $s$ and then sending $z$ to zero gives
\begin{equation}\label{eq:tests}
 W'_0(0)=o(s),\qquad W''_0(0)\le o(s),\qquad W''_1(0)\le o(s).
\end{equation}
For example the centered second difference bounds $W''_i(0)$ from above by $2\Delta/z^2+Cs z^2$. By \eqref{eq:sign}, $s_m=H's_a+o(s)$.

Let $Q$ be the log-strain Hessian of $W$. The Hermitian part of $L_u$ is $H_u=(eu^*+ue^*)/\sqrt{2}$ and its skew-Hermitian part is $K_u$. The log of the positive polar factor of $\exp(zL_u)$ equals
\[
 zH_u+\tfrac12 z^2[H_u,K_u]+O(z^3),\qquad
 [H_u,K_u]=(1-2t)(P-uu^*).
\]
Its averaged acceleration is a linear combination of $P$ and $I$ with bounded coefficients. Thus \eqref{eq:tests} implies
\[
 e^*\Psi(Q)e=Q[P,P]+\tfrac{d(N-1)}2\E_u Q[H_u,H_u]\le o(s).
\]
The identity follows by testing a square $v\otimes v$ and averaging the mixed entries of $v$ as real coordinates. On the other hand, \eqref{eq:psi} and \eqref{eq:slope} give
\[
 e^*\Psi(Q)e
 =K_0 H'\gamma(1-\gamma/\gamma_*)+\lambda_m W'_0(0).
\]
The first term is bounded below by a positive multiple of $s_a=\gamma_*-\gamma$ for large indices. This contradicts $s_m=H's_a+o(s)$. It proves Theorem~\ref{thm:main} on every compact interval of thresholds.

\section{Finite charts and measures of tails}\label{sec:charts}

We first give a uniform estimate which will allow us to truncate unbounded coordinates. Put $h=N-a$, $b=N-m$, so $1\le b<h$ and $q=b/h$. Here and below volumes of matrices refer to real Lebesgue measure in their independent entries.

\begin{lemma}[Row projections]\label{lem:rows}
Let $Z$ be a measurable set of $h$ rows in a fixed real Euclidean space, viewed as a set of matrices. If the projection onto each subset $I$ of $b$ rows lies almost everywhere in a set of volume at most $V$, then $|Z|\le V^{h/b}$.
\end{lemma}

\begin{proof}
For each $I$ let $f_I$ be the indicator of its given set. Every row occurs in $l=\binom{h-1}{b-1}$ subsets. The product $\prod_I f_I^{1/l}$ dominates the indicator of $Z$ almost everywhere. Integrate one row at a time, using H\"older with the $l$ equal exponents for the factors containing that row. At each step those factors are replaced by their integrals in that row, still raised to $1/l$. The resulting bound is $\prod_I(\int f_I)^{1/l}$.
\end{proof}

Fix a splitting $\F^N=J\oplus U$ of dimensions $a,h$. Write an input plane as the graph of $X:J\to U$. Output planes whose projection onto $J$ is onto have unique equations
\begin{equation}\label{eq:chart}
 P_W v=Z u,\qquad (u,v)\in J\oplus U,\quad
 W\in\G_b(U),\quad Z:J\to W .
\end{equation}
Inclusion is precisely $Z=P_W X$. These are smooth coordinates. For the inverse, take $W$ orthogonal in $U$ to the intersection of the output plane with $U$, and lift $u$ to the unique vector whose second entry belongs to $W$. The measure densities relative to $\dd X$ and $\dd W\dd Z$ are smooth and strictly positive, with $\dd W$ invariant probability. On $\|X\|\le M$, $\|Z\|\le M$ they are bounded above and below by positive constants. In flag coordinates $(X,W)$ the same assertion holds. Finitely many such bounded input charts cover $G_a$.

\begin{lemma}[Concentration of tails]\label{lem:tail}
For any shadow pair and any unit vector $e$, put $s_e(E)=|P_{E^\perp}e|$. There are $c\in(0,1)$ and $C$ independent of the pair and of $e$ such that for $R\ge0$
\[
 \mu_a\{E\in A:s_e(E)>R\}
 \le C\big(\mu_m\{F\in B:s_e(F)>cR\}\big)^{1/q}.
\]
\end{lemma}

\begin{proof}
In a bounded chart decompose $e=(e_J,e_U)$ and put $v_X=e_U-Xe_J$. Then $s_e(E)\le |v_X|$. For the output through $E$ in \eqref{eq:chart}, its defining linear map has norm at most $\sqrt{1+M^2}$, so
\[
 s_e(F)\ge |P_Wv_X|/\sqrt{1+M^2}.
\]
Take a random orthonormal basis of $U$ with its invariant distribution. For each subset $I$ of $b$ rows let $W_I$ be the span of the corresponding vectors. Every $W_I$ is uniform. For a fixed $X$ in the input tail the probability that all the output distances exceed $cR$ is at least $3/4$ if $c$ is small enough. This follows from the beta law for $|P_Wv_X|^2/|v_X|^2$ and a union bound.

Let $v$ be the measure of the output tail. For each $W_I$ the admissible matrices $Z$ of norm at most $M$ in that tail have expected volume at most $Cv$. By Markov's inequality all their volumes are at most $C'v$ simultaneously with probability at least $3/4$. The flag condition holds for almost every choice of $X$ and the frame. Fubini now supplies a frame with these volume bounds for which at least half the chart input tail projects into all the indicated sets. Lemma~\ref{lem:rows}, in the coordinates of this frame, bounds the input volume by $2(C'v)^{h/b}$. Summing over the finite charts proves the claim.
\end{proof}

\section{Concentration about a line}\label{sec:swap}

Consider a sequence of shadow pairs indexed by $\ell$, with $x=\mu_a(A)\to0$ and $\mu_m(B)/H(x)\to1$. We usually suppress the index. As $x\downarrow0$,
\begin{equation}\label{eq:power}
 H(x)\sim c_{a,m}x^q,\qquad c_{a,m}>0,
\end{equation}
by the beta densities. Pass to weak limits $\alpha,\beta$ of the probability measures $\mu_a|_A/x$ and $\mu_m|_B/\mu_m(B)$.

\begin{proposition}\label{prop:concentrate}
There exists a line contained in $\alpha$-almost every plane.
\end{proposition}

\begin{proof}[First reduction]
Apply Proposition~\ref{prop:profile} after a fixed invertible transformation, divide by $H(x)$ and pass to the limit. Equation \eqref{eq:power} yields
\[
 f_\alpha(T)^q\le f_\beta(T),
\]
with equality at the identity. Applying \eqref{eq:psi} as in the comparison proof gives
\[
 (q-1)G_\alpha^2-d(m-a)G_\alpha\preceq0 .
\]
As $G_\alpha\succeq-DI$, a negative eigenvalue must equal $-D$. For its unit eigenvector $e$, \eqref{eq:gradient} gives $\int |P_E e|^2\dd\alpha=1$, proving the conclusion. Otherwise the trace forces $G_\alpha=0$ and Lemma~\ref{lem:flat} gives $\alpha=\mu_a$. We exclude this alternative below.
\end{proof}

Suppose then that $\alpha=\mu_a$. Restrict the inputs in one fixed graph chart to a bounded open ball of matrices with positive volume. Change to Lebesgue measure there. The resulting sets $S$ and the probability measures $\sigma$ uniform on $S$ satisfy
\begin{equation}\label{eq:chartmass}
 |S|\asymp x,\qquad \sigma\ \longrightarrow\ 
 \text{normalized Lebesgue measure on the ball}
\end{equation}
weakly. This follows by using the reciprocal of the smooth density as a test function, with the boundary of the ball a null set for the limit. Let $\rho_0=x^{1/h}$. The $b$-row output fibers in \eqref{eq:chart} have average volume $O(\rho_0^b)$ on the bounded chart.

\subsection{A product set for every good frame}

Call a frame good if for every $b$-subset $I$ the row projection of almost all of $S$ lies in the corresponding output fiber $B_I$ of volume at most $C\rho_0^b$. As in Lemma~\ref{lem:tail}, taking $C$ large makes the probability of a good frame at least $3/4$. The following argument uses a single row even when a shadow specifies several rows jointly.

\begin{lemma}\label{lem:thin}
In every good frame, all but a null subset of the last $h-1$ rows of inputs, in the sense of the marginal of $\sigma$, lie in a set of volume at most $C'\rho_0^{h-1}$. For each $\eta>0$, the first row lies with probability at least $1-\eta$ in a set of volume at most $C_\eta\rho_0$.
\end{lemma}

\begin{proof}
The first assertion follows from Lemma~\ref{lem:rows} with the subsets missing the first row. For the other assertion $b=1$ is immediate. Otherwise let $z$ denote the first row and let $F(z)$ be the sum, over $I$ containing that row, of the volumes of the corresponding slices of $B_I$. Then $\int F\le C'\rho_0^b$. Each slice $S_z$ satisfies
\[
 |S_z|\le F(z)^{(h-1)/(b-1)}
\]
almost everywhere by Lemma~\ref{lem:rows}. Where $F(z)\le \eps\rho_0^{b-1}$, integration bounds the volume of $S$ by $C'\eps^{(h-b)/(b-1)}\rho_0^h$. Choose $\eps$ small in terms of $\eta$ and use \eqref{eq:chartmass}. The remaining set of first rows has volume at most $C'\rho_0/\eps$.
\end{proof}

\subsection{Repeated exchanges}

For independent $X,Y$ of law $\sigma$, interchange the rows along a random unit vector $u\in\F^h$. Write
\[
 X'=(I-uu^*)X+uu^*Y,\qquad Y'=(I-uu^*)Y+uu^*X .
\]
The event $X',Y'\in S$ has probability bounded below by a constant $c_0>0$. Indeed in each good frame, with $u$ its first vector, Lemma~\ref{lem:thin} with $\eta=1/2$ places at least half of $S$ in a product $J_1\times J_2$ of volume at most $C|S|$. Give each factor its uniform probability. The set $S$ has relative density $\theta\ge1/(2C)$ in this product. For two independently sampled first rows and two independently sampled remaining blocks, the probability that all four combinations lie in $S$ is at least $\theta^4$, by Cauchy--Schwarz first in the two rows and then in a block. Multiplying by $|J_1\times J_2|^2/|S|^2\ge1/4$ and averaging over frames proves the claim.

On $L^2(\sigma)$ let
\[
 (Kf)(X)=\E_{Y,u}\big[{\bf1}_{S}(X'){\bf1}_{S}(Y')f(X')\big].
\]
This is a self-adjoint substochastic operator. For each $u$ the interchange on pairs is a volume-preserving involution, so the measure on successful pairs is invariant under it. Choose an integer $l\ge a$ that is a power of two. Then
\begin{equation}\label{eq:swaps}
 \langle 1,K^l1\rangle\ge\langle 1,K1\rangle^l\ge c_0^l
\end{equation}
by repeated Cauchy--Schwarz. In probabilistic terms let $X_0,\ldots,X_l$ be independent with law $\sigma$, let $u_1,\ldots,u_l$ be independent uniform unit vectors independent of those matrices, and put
\[
 Y_0=X_0,\qquad Y_i=(I-u_i u_i^*)Y_{i-1}+u_i u_i^* X_i.
\]
The event that all exchanges succeed has probability \eqref{eq:swaps} on the left. The law of $Y_l$ restricted to this event is dominated by $\sigma$, since $K^l1\le1$.

Along a subsequence we may fix a single frame that is good at every index, by applying the reverse Fatou inequality to the indicators of good frames. Denote its first vector by $g$. Take $\eta=c_0^l/2$ in Lemma~\ref{lem:thin}. For some sets $J_\ell$ of volume $O(\rho_0)$,
\begin{equation}\label{eq:smallrow}
 \Prob(g^*Y_l\in J_\ell)\ge c_0^l/2 .
\end{equation}
This bound holds for the unrestricted exchange process.

\begin{lemma}[Smoothing by random directions]\label{lem:smoothrow}
Under \eqref{eq:chartmass}, the unrestricted laws of $g^*Y_l$ converge in total variation to an absolutely continuous measure.
\end{lemma}

\begin{proof}
Fix the tuple $\mathbf X=(X_0,\ldots,X_l)$ and regard $g^*Y_l$ as an analytic function of the unit vectors. Take all $u_i$ equal to a fixed unit $v\perp g$, possible since $h\ge2$. Vary $u_i$ with tangent $g z$, $z\in\F$. At that tuple $v^*Y_{i-1}=v^*X_{i-1}$. The derivative in the final row is
\[
 z\,v^*(X_i-X_{i-1}).
\]
Indeed each later multiplication on the left by $I-vv^*$ preserves the $g$ row. For Lebesgue-almost every $\mathbf X$ the rows $v^*(X_i-X_{i-1})$, $1\le i\le l$, span the row space under left multiplication over $\F$. The condition follows, for example, by choosing the first $a$ differences successively to give the coordinate rows and using real minors. Thus the differential is onto there. By analyticity and connectedness of the product of spheres it is onto almost everywhere in the directions for each such $\mathbf X$.

The resulting law is absolutely continuous and varies continuously in total variation at every such $\mathbf X$. To see the continuity, cover a compact subset of the full-rank locus of direction probability at least $1-\eps$ by finitely many submersion charts. Use smooth cutoffs supported in these charts whose sum is at most one and equals one on the compact set. In each chart use the output and the unused coordinates as new coordinates. After shrinking the charts, the inverse function theorem with parameters gives the same change for all nearby $\mathbf X$, with continuous Jacobians on compact supports. The cutoff densities converge in $L^1$ by dominated convergence, also after integrating out unused coordinates. Omitted mass is at most $\eps$.

Finally couple the independent tuples with their weak limit so that they converge almost surely, using the Skorokhod representation theorem on a finite-dimensional space. By \eqref{eq:chartmass} the limiting tuple has a density. The conditional laws therefore converge in total variation almost surely. Bounded convergence proves the assertion for the mixtures.
\end{proof}

Since $|J_\ell|\to0$, Lemma~\ref{lem:smoothrow} contradicts \eqref{eq:smallrow}. This completes the proof of Proposition~\ref{prop:concentrate}.

\section{Affine coordinates and two moment inequalities}\label{sec:moments}

We prepare the argument that identifies the scale. In affine coordinates the first variation we use changes the curvature of the density. The second moves the hyperplane at infinity while preserving the unit ball. The former gives an upper bound for the output moment and the latter a lower bound.

\subsection{Changing the scale}

Fix the last axis $e$ of $\F^N$. Except for a null set, a plane of compact rank $i+1$ has unique coordinates
\[
 \widehat E_v(U,z)=\operatorname{span}\big((U,0),(v z,1)\big),
 \qquad z\perp U,\quad \dim_{\F} U=i,\quad v>0.
\]
Then
\begin{equation}\label{eq:chartmeasure}
 y_{i+1}=\frac{1}{1+v^2|z|^2},\qquad
 \dd\mu_{i+1}=k_i v^{c_i} w_v(z)\dd\nu_i,\qquad
 c_i=d(n-i),\quad w_v(z)=(1+v^2|z|^2)^{-p/2}.
\end{equation}
The constants $k_i>0$ follow by substituting the displayed value of $y_{i+1}$ into the beta law. The conditional angular distribution is invariant by rotations fixing the last vector. Inclusion in these coordinates is exactly affine inclusion. The two flag measures have the same null sets since in coordinates $(U,V,z)$ with $U\subset V$ they have smooth positive densities. In particular an essential shadow pair may be transferred in either direction.

For $c>0$ define
\[
 \Phi_c(v,s)=c\int_0^s (1+v^2u^2)^{-p/2}u^{c-1}\dd u.
\]
It is the weighted volume of the family of planes meeting the centered ball of radius $s$ when the offset dimension is $c$. By Proposition~\ref{prop:profile}, for every affine shadow pair and $v>0$,
\begin{equation}\label{eq:lift}
 \int_{\mathcal A}w_v\dd\nu_j=\Phi_D(v,s)
 \quad\Longrightarrow\quad
 \int_{\mathcal B}w_v\dd\nu_k\ge\Phi_L(v,s).
\end{equation}
For a finite input measure the radius exists and is unique since the weighted integral is strictly below the full weighted volume. The implication holds also at $v=0$ by monotone convergence and continuity of the inverse in the second variable near every finite positive radius. In particular
\begin{equation}\label{eq:affinebound}
 \nu_k(\mathcal B)\ge\nu_j(\mathcal A)^q .
\end{equation}
The implication is useful after normalizing input and output measures by $\alpha$ and $\alpha^q$, respectively. Then the right-hand sides in \eqref{eq:lift} become $\Phi_D(v\alpha^{1/D},s)$ and $\Phi_L(v\alpha^{1/D},s)$, by putting $\alpha^{1/D}s$ in place of the old radius. This statement has a continuous limit as $\alpha\downarrow0$.

\subsection{A projective action preserving the ball}

For a unit vector $u$ in $\F^n$ consider
\[
 T_{\lambda,u}=\exp\left(\lambda
 \begin{pmatrix}0&u\\ u^*&0\end{pmatrix}\right).
\]
It preserves $|z|^2-|s|^2$ on vectors $(z,s)$, and $D(T_{\lambda,u})=1$. Acting on the chart with $v=1$ it preserves each family $\mathcal B_i(0,1)$ up to null sets. The map and its inverse act on almost every affine plane and preserve the affine shadow pair condition by the compact flag action.

\begin{lemma}\label{lem:boost}
The Jacobian in affine measure at $U+z$, with $s=|z|^2$, is
\begin{equation}\label{eq:Jboost}
 J_i(\lambda,u;U,z)=
 \left(|\cosh\lambda+\sinh\lambda\,u^*z|^2
       +(s-1)\sinh^2\lambda\,|P_Uu|^2\right)^{-p/2}.
\end{equation}
For real uniform spherical averaging in $u$ it satisfies
\begin{align}
 \partial_\lambda J_i(0,u;U,z)&=-p\operatorname{Re}(u^*z),\label{eq:firstboost}\\
 \E_u\partial_\lambda^2 J_i(0,u;U,z)
 &=\frac{p}{dn}\big((c_i+2)|z|^2-c_i\big).\label{eq:secondboost}
\end{align}
\end{lemma}

\begin{proof}
Use an orthonormal frame also denoted by $U$, and let $Z$ have columns $(U,0),(z,1)$. The last row of $TZ$ for $T=T_{\lambda,u}$ is
\[
 \ell=(\sinh\lambda\,u^*U,\ \cosh\lambda+\sinh\lambda\,u^*z).
\]
Preservation of the indefinite form gives the Gram matrix
$G=(TZ)^*(TZ)=\diag(I_i,s-1)+2\ell^*\ell$.
The squared last-axis projection of the image plane is $\ell G^{-1}\ell^*$. By \eqref{eq:jac} and the ratio of the densities in \eqref{eq:chartmeasure}, the affine Jacobian is
\[
 \big(\det_{\F}G\cdot \ell G^{-1}\ell^*\big)^{-p/2}.
\]
In this product the factor $1+s$ from the original Gram determinant cancels the initial chart density. For $\tau$ close to $2$ the determinant of $\diag(I_i,s-1)+\tau\ell^*\ell$ is
\[
 (s-1)(1+\tau|\ell_{1:i}|^2)+\tau|\ell_{i+1}|^2 .
\]
This follows by taking the Schur complement of the first block and uses only a real scalar inverse along the rank-one direction. Differentiation at $2$ gives the desired product, proving \eqref{eq:Jboost}. These calculations apply also if $s=1$.

For the second derivative put $a_u=\operatorname{Re}(u^*z)$. The expression inside the power equals
\[
 1+2\lambda a_u+
 \lambda^2(1+|u^*z|^2+(s-1)|P_Uu|^2)+O_{s}(|\lambda|^3).
\]
Use $\E a_u^2=s/(dn)$, $\E |u^*z|^2=s/n$ and $\E |P_Uu|^2=i/n$. This gives \eqref{eq:firstboost} and \eqref{eq:secondboost}.
\end{proof}

\subsection{The moment comparison at a limiting scale}

We phrase the next lemma for local limits, where the limiting pair of probability measures need not itself be a shadow pair. This distinction matters when the normalization tends to zero.

\begin{lemma}\label{lem:pinch}
Let $(\mathcal A_\ell,\mathcal B_\ell)$ be affine shadow pairs, and let $\alpha_\ell>0$ with $\alpha_\ell^{1/D}\to r\ge0$. Assume that
\[
 \frac{\nu_j|_{\mathcal A_\ell}}{\alpha_\ell}\to P,\qquad
 \frac{\nu_k|_{\mathcal B_\ell}}{\alpha_\ell^q}\to Q
\]
against continuous functions of compact support, where $P,Q$ are probability measures with finite sixth offset moments. After a common translation let
\[
 \int z\dd P=0,\qquad X=\int|z|^2\dd P,\qquad Y=\int|z|^2\dd Q .
\]
Such a translation always exists. Then, with $X_0=D/(D+2)$ and $Y_0=L/(L+2)$,
\begin{equation}\label{eq:pinch}
 Y-r^2Y_0\le q(X-r^2X_0),\qquad
 (L+2)(Y-r^2Y_0)\ge q(D+2)(X-r^2X_0).
\end{equation}
Consequently $X=r^2X_0$ and $Y=r^2Y_0$. For $r>0$ the two measures are the normalized restrictions to the families meeting the centered ball of radius $r$. For $r=0$ they are supported on planes through the origin.
\end{lemma}

\begin{proof}
Translating the origin by $w$ replaces $z$ by $z-P_{U^\perp}w$. The matrix $\int P_{U^\perp}\dd P$ has kernel perpendicular to $\int z\dd P$, so the centering equation has a solution. Translation preserves local convergence and incidence.

Fix $\lambda>0$ small and truncate both members of each pair to $|z|\le\lambda^{-1/2}$. The truncated families still form a shadow pair since the offset can only decrease under inclusion. Take $\lambda\downarrow0$ through values at which both limiting measures give the bounding surfaces measure zero. At each such fixed $\lambda$ we may apply the two inequalities to the truncated families and pass to the limit in $\ell$ first. All integrands then used are bounded and continuous on the truncation. Its discarded limiting mass is $O(\lambda^3)$ by the sixth moments. More generally the discarded moments of orders $i=0,1,2$, multiplied by $\lambda^i$, are $O(\lambda^3)$.

First use \eqref{eq:lift} with $v=\lambda$ in its normalized form. The limiting input integral equals
$1-(p/2)\lambda^2 X+o(\lambda^2)$, and the output has the same expansion with $Y$. The expansion
\[
 \Phi_c(\lambda r,s)=s^c-\frac{p}{2}\lambda^2 r^2
               \frac{c}{c+2}s^{c+2}+O(\lambda^4)
\]
holds for $s$ near one. Thus the matching radius is
\[
 s=1-\frac{p}{2D}\lambda^2(X-r^2 X_0)+o(\lambda^2).
\]
Substitution on the output side gives the first inequality of \eqref{eq:pinch}.

For the second, apply \eqref{eq:affinebound} to the images of the truncated families under $T_{\lambda,u}$, with the same normalization. On the truncation the parenthesis in \eqref{eq:Jboost} stays bounded away from zero for all parameters between zero and $\lambda$. Taylor remainders through order two are bounded by $C\lambda^3(1+|z|^3)$ uniformly in $u$. By \eqref{eq:firstboost} and centering, the linear term in the limiting input integral vanishes up to the discarded tail error. Thus raising the input integral to $q$ multiplies its quadratic coefficient by $q$. Averaging the inequality in $u$ and using \eqref{eq:secondboost} gives
\[
 (L+2)Y-L\ge q((D+2)X-D).
\]
Since $L=qD$ this gives the second assertion.

For $r>0$, $P\le r^{-D}\nu_j$ and $Q\le r^{-L}\nu_k$, by local convergence. The smallest second moment under each density constraint is achieved uniquely by filling the ball family to that density. Indeed subtract $r^2$ from the integrand and compare inside and outside the ball. Thus $X\ge r^2X_0$, also true when $r=0$. Since $(D+2)/(L+2)>1$, \eqref{eq:pinch} forces both equalities. This proves all the claims.
\end{proof}

\section{Uniform stability at small volume}\label{sec:small}

We now assume $x\to0$, $\delta\to0$ and set $\rho=\sqrt{(1-t)/t}\to0$. All limiting statements in the proof may be taken along subsequences. Our first goal is to center the families so that at scale $\rho$ they converge in relative measure to the unit ball families.

\subsection{Tightness at the first scale of concentration}

For a given center $e$ use the tail functions
\[
 a_e(s)=\frac{\mu_a(A\cap\{s_e>s\})}{x},\qquad
 b_e(s)=\frac{\mu_m(B\cap\{s_e>s\})}{H(x)} .
\]
Cutting both sets to $s_e\le s$ preserves the shadow condition. By concavity of $H$ and \eqref{eq:power}, and then by Lemma~\ref{lem:tail},
\begin{equation}\label{eq:tails}
 b_e(s)\le C\delta+a_e(s),\qquad
 a_e(s)\le C b_e(cs)^{1/q}.
\end{equation}
In the first inequality we used $H((1-a_e)x)\ge(1-a_e)H(x)$ and bounded $\Gamma_m(t)/H(x)$.

Fix a small $\eta>0$ depending only on the ranks and the field. Let $R$ be the smallest radius at which some unit $e$ gives $a_e(R)\le\eta$. Existence follows from compactness and continuity since the level surfaces are null. Proposition~\ref{prop:concentrate} implies $R\to0$ after passage to a subsequence. The cap volume bound gives $R\ge c'\rho$. For this choice of $e$,
\begin{equation}\label{eq:polytail}
 a_e(sR)+b_e(sR)\le C(s^{-16}+\delta)\qquad(s\ge1).
\end{equation}
Indeed for $u\ge R$ the two inequalities \eqref{eq:tails} give
$a_e(u/c)\le C_1\delta^{1/q}+C_1\eta^{1/q-1}a_e(u)$.
Choose $\eta$ so that the second coefficient is smaller than $c^{16}/2$, iterate at the geometric radii and use monotonicity.

Rotate the center onto the last axis and take the chart \eqref{eq:chartmeasure} at scale $v=R$. Denote the two affine families by $\mathcal A_\ell,\mathcal B_\ell$. Their masses with the weight $w_R$ are
\begin{align*}
 \alpha_\ell&=x/(k_jR^D)=(\rho/R)^D\Phi_D(\rho,1),\\
 \beta_\ell&=\mu_m(B)/(k_kR^L)
   =(\rho/R)^L\Phi_L(\rho,1)(1+\Delta/H(x)).
\end{align*}
In particular $\alpha_\ell$ is bounded, $\beta_\ell/\alpha_\ell^q\to1$ and we may suppose $\alpha_\ell^{1/D}\to r=\lim\rho/R$.

The weighted measures divided by $\alpha_\ell$ and $\alpha_\ell^q$ are tight. In fact, for fixed $s\ge2$ and all sufficiently large indices,
$|z|>s$ implies $s_e>Rs/\sqrt{1+R^2s^2}\ge Rs/2$. Hence \eqref{eq:polytail} gives limiting tails bounded by $Cs^{-16}$. The direction spaces are compact. Extract weak limits $P,Q$, which are probabilities with finite sixth moments. Since the weights tend uniformly to one on bounded sets, the unweighted restrictions with the same normalization have these limits against continuous functions of compact support.

Lemma~\ref{lem:pinch} now applies. In the original coordinates let $w$ be the translating center of that lemma. The squared distance of the line $[e+Rw]$ to the compact plane with coordinates $U,z$ is
\begin{equation}\label{eq:shift}
 \frac{R^2}{1+R^2|w|^2}
 \left(|a_z|^2-\frac{R^2|z^*a_z|^2}{1+R^2|z|^2}\right),
 \qquad a_z=P_{U^\perp}w-z,
\end{equation}
by first subtracting $(Rz,1)$ and projecting the remaining horizontal vector. If $r=0$, then $a_z=0$ almost surely under $P$. On bounded sets the squared distance divided by $R^2$ converges uniformly to $|a_z|^2$. Tightness would give $a_{[e+Rw]}(R/2)<\eta$ for large indices, contradicting the choice of $R$.

We conclude that $r>0$. The limiting probabilities are normalized ball families of radius $r$ about $w$. The boundary of either ball family has zero measure. By \eqref{eq:shift}, the moving cap about $[e+Rw]$ of chordal radius $\rho/\sqrt{1+\rho^2}$ therefore captures a proportion tending to one on each side. Since the cap masses are $x,H(x)$, this proves
\begin{equation}\label{eq:qual}
 \mathcal D_a(e')+\mathcal D_m(e')=o(1)
\end{equation}
for suitable unit centers $e'$. This argument does not use any a priori relation between $R$ and $\rho$ other than $R\ge c'\rho$.

\subsection{Choice of the center}

Return to the chart at scale $\rho$ with a center from \eqref{eq:qual}, denoted by $e$. Here $w_\rho\dd\nu_j,w_\rho\dd\nu_k$ are the two measures after removing the constant factors in \eqref{eq:chartmeasure}. Both family indicators converge to the unit ball indicators in the corresponding weighted $L^1$ spaces. We make a small adjustment of the center so that the first moment in the next argument is negligible.

Choose a smooth nonnegative nonincreasing $\chi$ supported on $[0,9]$ and affine with slope $-1$ on $[0,4]$. Maximize over $w\in e^\perp$, $|w|\le1/2$, the integral
\[
 x^{-1}\int_A\chi\big(s_{[e+\rho w]}(E)^2/\rho^2\big)\dd\mu_a(E).
\]
Replacing the input by its model cap changes this by $o(1)$ uniformly. By \eqref{eq:shift} the limit is a constant minus
$\int|P_{U^\perp}w|^2\dd U=(n-j)|w|^2/n$, since the cross term vanishes by symmetry. Thus a maximizer satisfies $w=o(1)$ and is interior. The new center still satisfies \eqref{eq:qual} by \eqref{eq:shift}. Rotate it to the last axis. Stationarity with respect to all tangent directions gives, in the new coordinates,
\begin{equation}\label{eq:center}
 \int_{\mathcal A} z\,\frac{\chi'(|z|^2/(1+\rho^2|z|^2))}{1+\rho^2|z|^2}
               w_\rho(z)\dd\nu_j=0 .
\end{equation}
Indeed the differential of the expression inside $\chi$ in \eqref{eq:shift} at $w=0$ is $-2\operatorname{Re}(z^*w)/(1+\rho^2|z|^2)$.

\subsection{The weighted deficit}

Let $\mathcal S_j=\mathcal A$, $\mathcal S_k=\mathcal B$ in the adjusted chart, and set $\mathcal O_i=\mathcal B_i(0,1)$. Put
\[
 S=\sum_{i=j,k}\int_{\mathcal S_i\symd\mathcal O_i}
             \min(1,\big||z|^2-1\big|)\,w_\rho(z)\dd\nu_i.
\]
This tends to zero. It is comparable to $\mathcal M_a(e)+\mathcal M_m(e)$ by \eqref{eq:chartmeasure} and
\[
 \frac{|y_{i+1}-t|}{t(1-t)}
 =\frac{(1+\rho^2)\big||z|^2-1\big|}{1+\rho^2|z|^2}.
\]
Suppose for a contradiction that $\delta=o(S)$ and $S>0$ along a sequence. Fix a large constant $M$ so that $cM/2>2$ for $c$ in \eqref{eq:tails}, and take $M>10$. Cut both families at $|z|\le M$, denoting the results by $\mathcal S_i^*$. On $|z|>M$ the chordal distance exceeds $\rho M/2$ for small $\rho$. The output tail beyond chordal distance $c\rho M/2$ has normalized mass $O(S)$. Thus \eqref{eq:tails} bounds the discarded input and output masses respectively by
\begin{equation}\label{eq:discard}
 O(S^{1/q}),\qquad O(\delta+S^{1/q})
\end{equation}
in the weighted measures. Both are $o(S)$.

Let $\omega_i=({\bf1}_{\mathcal S_i^*}-{\bf1}_{\mathcal O_i})\nu_i$ be signed measures and define
\[
 m_i=\int\dd\omega_i,\qquad E_i=\int(|z|^2-1)\dd\omega_i\ge0 .
\]
By boundedness of the truncation and \eqref{eq:discard},
\begin{equation}\label{eq:momerror}
 E_j+E_k\asymp S,\qquad
 \|\omega_i\|_{\mathrm{TV}}=O(\sqrt S),\qquad m_i=o(S),
 \qquad \left|\int z\dd\omega_j\right|=O(S).
\end{equation}
For the first comparison use $||z|^2-1|\le M^2$ and the sign of each difference. The strip estimate gives the variation bound. The signed weighted masses are $o(S)$ by \eqref{eq:discard} and \eqref{eq:delta}. Replacing $w_\rho$ by its value at the unit radius costs $O(\rho^2 E_i)$, giving the third bound. Finally subtract the ball in \eqref{eq:center}. Its integrand is supported within the truncation. Replacing the scalar weight multiplying $z$ by its nonzero value at radius one costs $O(E_j)$ since it has uniformly bounded derivative in $|z|^2$ on this fixed interval. This proves the last bound.

\subsection{The two variations on the truncated families}

Fix a small parameter $\lambda>0$ independent of the sequence. All constants below can depend on the fixed $M$. Subtracting the boundary value of $w_\lambda$ gives
\[
 \int w_\lambda\dd\omega_i
 =-\tfrac p2\lambda^2 E_i+O(\lambda^4 S)+o(S).
\]
Indeed the derivative with respect to $|z|^2$ is $-p\lambda^2/2+O(\lambda^4)$ on the truncation. At radius one the ratio of the radial derivatives of $\Phi_L$ and $\Phi_D$ equals $q$ for every $\lambda$. Their derivatives are uniformly smooth there and the denominator stays positive. Hence \eqref{eq:lift} gives
\begin{equation}\label{eq:upper}
 E_k\le q E_j+O(\lambda^2 S)+o_\lambda(S).
\end{equation}
Here we used that the Taylor remainder for the output as a function of the input mass is $O(S^2)$ before dividing by $\lambda^2$.

For the other comparison set $b_i(u)=\int J_i(\lambda,u;U,z)\dd\omega_i$. The reference ball families are preserved, so \eqref{eq:affinebound} gives
$1+b_k(u)\ge(1+b_j(u))^q$. By \eqref{eq:firstboost} and \eqref{eq:momerror},
\[
 b_j(u)=m_j+O(\lambda S+\lambda^2\sqrt{S})
\]
uniformly. By \eqref{eq:secondboost} and evenness of the average in $\lambda$,
\[
 \E_u b_i(u)=\frac{p\lambda^2}{2dn}(c_i+2)E_i+O(\lambda^4 S)+o(S).
\]
For this remainder subtract the averaged Jacobian at the unit radius. Its fourth $\lambda$ derivative has bounded radial derivative near one, by smoothness on the fixed truncation and invariance in the direction and offset at each radius. Away from one use the bounded fourth derivative and the weight in $E_i$. The error in linearizing the power $(1+b_j)^q$ is $O(S^2+\lambda^4S)$. Thus
\begin{equation}\label{eq:lower}
 (L+2) E_k\ge q(D+2)E_j-O(\lambda^2S)-o_\lambda(S).
\end{equation}
Since $D>L$, \eqref{eq:upper} and \eqref{eq:lower} give $E_j+E_k\le C\lambda^2 S+o_\lambda(S)$. Choose $\lambda$ sufficiently small and use \eqref{eq:momerror} for a contradiction. We have proved $S=O(\delta)$. In particular, the input bound of \eqref{eq:discard} is $O(\delta^{1/q})$ for the chosen centers, by its derivation from \eqref{eq:tails}.

\subsection{Complementation at the opposite endpoint}

Suppose $x\to1$ and $\delta\to0$. Replace the pair by
\[
 A'=\{F^\perp:F\notin B\},\qquad B'=\{E^\perp:E\notin A\}
\]
of ranks $N-m,N-a$. It is a shadow pair by reversing the flag. At the reference threshold $1-t$, its input mass is $B_{N-m}(1-t)-\Delta$ and its output mass is $B_{N-a}(1-t)$. In the coordinate $u=\tfrac12\log(t/(1-t))$ one has
\[
 \frac{\mathrm d B_i}{\mathrm d u}=-\Gamma_i,\qquad
 \frac{\mathrm d\log\Gamma_i}{\mathrm d u}=d(i-Nt).
\]
Also $\Gamma_{N-i}(1-t)=\Gamma_i(t)$. The adjusted input threshold therefore changes the complementary coordinate by $\delta+O(\delta^2)$, and the new normalized deficit is $\delta+O(\delta^2)$, uniformly. The small-mass estimate applies. Changing the threshold back costs $O(\delta)$ in each normalized distance. It also changes each weight in \eqref{eq:moment} by $O(\delta)$ uniformly, since the threshold shift has size $O(\delta\,t(1-t))$. The cap difference is a strip of normalized mass $O(\delta)$. Taking complements thus proves the two estimates at the remaining endpoint. Together with Section~\ref{sec:interior} this proves the bounds in Theorem~\ref{thm:main}.

\section{Affine stability and the size of the distant part}\label{sec:affine}

By dilation take $R=1$ in Theorem~\ref{thm:affine}. Assume $\eps$ is small, since the other cases follow directly from the masses. Lift at scale $v\downarrow0$ by \eqref{eq:chartmeasure}. The matching radius $r_v$ in the chart tends to one by \eqref{eq:lift} and monotone convergence. The threshold and normalized deficit satisfy
\[
 t_v=\frac1{1+v^2r_v^2},\qquad
 \delta_v=\frac{\int_{\mathcal B} w_v\dd\nu_k-\Phi_L(v,r_v)}
  {Lr_v^L(1+v^2r_v^2)^{-p/2}}\longrightarrow\frac{\eps}{L}.
\]
In fact differentiating the mass of a ball family in the logarithm of its radius gives the denominator after removing $k_k v^L$.

Let $e_v$ be centers in Theorem~\ref{thm:main}. A positive fraction of the lifted input lies in $C_a(e_v,t_v)$, by smallness of $\eps$ and the distance estimate. The horizontal component of $e_v$ is $O(v)$. Otherwise along a subsequence its norm divided by $v$ tends to infinity and its unit direction tends to a fixed $u$. For every fixed affine plane $U+z$ whose direction misses $u$, the chordal distance from $e_v$ to $\widehat E_v(U,z)$ divided by $v$ tends to infinity. Indeed the projection onto $U\oplus\F e$ changes by $O(v|z|)$ on passing to the lifted plane. Almost every direction misses $u$, so dominated convergence on the finite input family contradicts the positive fraction.

Thus the axes are $[e+v w_v']$ with $w_v'$ bounded. Take a subsequence with limit $w$ for $w_v'$. By \eqref{eq:shift}, chart indicators of the caps converge almost everywhere to those of $\mathcal B_i(w,1)$, $i=j,k$. Their boundaries are null. The compact moment estimate and Fatou's lemma give the stronger conclusion
\begin{equation}\label{eq:affmoment}
 \sum_{i=j,k}\int_{\mathcal S_i\symd\mathcal B_i(w,1)}
  \min(1,\big|\dist(w,E)^2-1\big|)\dd\nu_i(E)\le C\eps ,
 \qquad \mathcal S_j=\mathcal A,\quad \mathcal S_k=\mathcal B .
\end{equation}
Here $\dist(w,E)$ is Euclidean distance from the point to the affine plane. The normalized densities converge to $1/c_i$ times the affine measures, and the weights converge to those displayed. A strip of width $s$ in squared distance about one has measure $O(s)$, giving Theorem~\ref{thm:affine} except for sharpness of the exponent, established in the next section.

\begin{corollary}\label{cor:far}
For a suitable fixed $M>1$, with the same center as in \eqref{eq:affmoment},
\[
 \nu_j\{E\in\mathcal A:\dist(w,E)>M\}\le C\eps^{D/L}.
\]
The exponent $D/L$ is optimal for every fixed sufficiently large $M$.
\end{corollary}

\begin{proof}
Take the far input estimate \eqref{eq:discard} at the chosen compact centers and pass to the affine chart as above. More explicitly the compact output beyond chordal distance $2vr_v$ has measure at most $C\delta_v\Gamma_m(t_v)$ by \eqref{eq:moment}. Lemma~\ref{lem:tail} bounds the input beyond $2vr_v/c$. Divide by $k_j v^D$, take $M>2/c$ and use Fatou's lemma.

For sharpness take the union of two ball families with radii $1,\tau$ and centers separated by a distance tending to infinity sufficiently fast as $\tau\downarrow0$. The actual shadow is the union of the corresponding output families. For fixed $\tau$ and a fixed direction of separation the overlap in either rank tends to zero by dominated convergence on the first family, since almost every plane direction misses the direction of separation. The same holds for the intersection of the second input family with planes meeting a fixed enlarged first ball. Choose the separation so all these overlaps are $o(\tau^D)$. Then the input and output masses are $1+\tau^D+o(\tau^D)$ and $1+\tau^L+o(\tau^D)$. After scaling to make the input mass one, $\eps\sim\tau^L$. Every center giving vanishing relative error stays bounded relative to the first ball by the same overlap argument. The distant input mass is at least $(1-o(1))\tau^D$.
\end{proof}

\section{The optimal asymptotic constants}\label{asy:section}

For a shadow pair \(A\subset G_a\), \(B\subset G_m\), recall the two
deficits in \eqref{eq:delta},
\begin{equation}\label{asy:deficits}
 \Delta=\mu_m(B)-H(\mu_a(A)),\qquad
 \delta=\frac{\Delta}{\Gamma_m(t)},\qquad
 t=B_a^{-1}(\mu_a(A)).
\end{equation}
We assume \(0<t<1\). For \(0\leq\lambda\leq1\) put
\begin{equation}\label{asy:asymmetry}
 \mathcal A_{t,\lambda}(A,B)=\inf_{|e|=1}
 \left\{
 \lambda\frac{\mu_a(A\triangle C_a(e,t))}{\Gamma_a(t)}
 +(1-\lambda)\frac{\mu_m(B\triangle C_m(e,t))}{\Gamma_m(t)}
 \right\}.
\end{equation}
The two marginal errors have the same first variation after this normalization.
The reason is geometric. At a flag where both projections of \(e\) have
squared length \(t\), the two planes have the same closest line to \(e\).
Changing that line through an angle of order \(s\) costs only order \(s^2\)
in the radial variable. We show that every sequence with
\(\delta=O(s^2)\) has, after rescaling and passage to a subsequence,
a common first-order boundary displacement in \(L^1\) on the sphere
of closest lines.

Write \(S\) for the real unit sphere of \(\mathbb F^{N-1}\), with probability
measure \(\sigma\). At \(u\in S\) let
\(\mathcal H_u=\{v:u^*v=0\}\). This is the real tangent space for
\(\mathbb F=\mathbb R\). Over \(\mathbb C\) and \(\mathbb H\) it is the part
orthogonal to the whole right line \(u\mathbb F\).
Write \(\nabla_{\mathcal H}\) for the orthogonal projection of the spherical
gradient onto these spaces. For real \(f\) of mean zero define
\begin{align}
 \mathcal E(f)&=\frac1{N-2}\int_S|\nabla_{\mathcal H}f|^2\dd\sigma
                   -d\int_S f^2\dd\sigma,\label{asy:energy}\\
 \Phi(f)&=\inf_{v\in\mathbb F^{N-1}}
               \int_S|f(u)-\operatorname{Re}(v^*u)|\dd\sigma(u).
                    \label{asy:quotient}
\end{align}
The linear functions in \eqref{asy:quotient} are precisely the infinitesimal
changes of center. Set
\begin{equation}\label{asy:constant}
 \mathfrak C=\sup_f\frac{\Phi(f)}{\sqrt{\mathcal E(f)}},\qquad
 \mathfrak C_{\rm odd}=\sup_{f(-u)=-f(u)}
                          \frac{\Phi(f)}{\sqrt{\mathcal E(f)}} .
\end{equation}
Both suprema run over smooth real functions of mean zero outside the space
of real linear functions. They depend only on \(N\) and \(\mathbb F\).

\begin{theorem}\label{asy:sharp}
Both constants in \eqref{asy:constant} are positive and finite.
The suprema are attained upon allowing \(L^2\) functions with weak
horizontal gradient in \(L^2\). Uniformly for \(0<t<1\) and \(0\leq\lambda\leq1\),
\begin{equation}\label{asy:joint}
 \lim_{\varepsilon\downarrow0}
 \sup_{\substack{\mu_a(A)=B_a(t)\\0<\delta\leq\varepsilon}}
 \frac{\mathcal A_{t,\lambda}(A,B)}{\sqrt{\delta}}
 =\sqrt{\frac{2}{m-a}}\,\mathfrak C .
\end{equation}
Here the supremum is over shadow pairs. The same limit holds
when \(B\) is required to be the essential shadow of \(A\), or its measurable
ordinary shadow.

For \(2a<N\) let \(A\subset G_a\) be orthogonally independent and write
\[
 \delta_{\rm ind}=\frac{B_a(1/2)-\mu_a(A)}{\Gamma_a(1/2)},\qquad
 \mathcal A_{\rm ind}=\inf_{|e|=1}
       \frac{\mu_a(A\triangle C_a(e,1/2))}{\Gamma_a(1/2)}.
\]
Then
\begin{equation}\label{asy:odd}
 \lim_{\varepsilon\downarrow0}
 \sup_{0<\delta_{\rm ind}\leq\varepsilon}
 \frac{\mathcal A_{\rm ind}}{\sqrt{\delta_{\rm ind}}}
 =\frac{2}{\sqrt{N-2a}}\,\mathfrak C_{\rm odd}.
\end{equation}
The same formula holds if independence is imposed almost everywhere
under the invariant law of orthogonal pairs.
\end{theorem}

In particular, at fixed \(t\) the optimal asymptotic coefficient of
\(\sqrt{\Delta}\) for the unscaled sum of the two symmetric differences is
\[
  \big(\Gamma_a(t)+\Gamma_m(t)\big)
  \sqrt{\frac{2}{(m-a)\Gamma_m(t)}}\,\mathfrak C .
\]
This follows by taking \(\lambda=\Gamma_a(t)/(\Gamma_a(t)+\Gamma_m(t))\).

\subsection{Radial coordinates and changes of center}\label{asy:coordinates}

Fix a unit vector \(e\) and identify \(e^\perp\) with \(\mathbb F^{N-1}\).
Put \(R=\sqrt{(1-t)/t}\). Away from the two exceptional levels
\(|P_Ee|^2=0,1\), write an \(i\)-plane as
\begin{equation}\label{asy:flags}
 E=(e+r u)\mathbb F\oplus W,\qquad
 u\in S,\quad W\in\G_{i-1}(\mathcal H_u),\qquad
 r=R\exp\rho .
\end{equation}
Indeed \(W=E\cap e^\perp\), and the projection \(P_Ee\) spans the first
line. The group fixing \(e\) acts transitively on the angular flags
\((u,W)\). Their probability law \(\omega_i\) is uniform in \(u\) and then
uniform in \(W\), independently of \(\rho\). This convention includes
the zero and full fibers. Recall \(c_{i-1}=d(N-i)\) in the notation
of \eqref{eq:chartmeasure}, so \(c_{a-1}=D\), \(c_{m-1}=L\).
Changing variables in the beta law gives
\begin{equation}\label{asy:weights}
 \frac{\mathrm d\mu_i}{\Gamma_i(t)}=q_i(\rho)\dd\rho\dd\omega_i,\qquad
 q_i(\rho)=\frac{\exp(c_{i-1}\rho)}
 {(t+(1-t)\exp(2\rho))^{dN/2}} .
\end{equation}
In particular \(q_i(0)=1\), \(q_i'(0)=d(Nt-i)\), and
\(q_m/q_a=\exp(-d(m-a)\rho)\). On every bounded interval the densities,
their reciprocals and their derivatives of each fixed order are uniformly
bounded in \(t\). A cap has indicator \(\chi(\rho)=\mathbf 1_{\{\rho<0\}}\).

We will use the following uniform description of nearby centers. For two
centers \(e,e'\) put \(\beta=\arccos|e^*e'|\) and \(b_t=\sqrt{t(1-t)}\).
Then
\begin{equation}\label{asy:angle}
 \frac{\mu_i(C_i(e,t)\triangle C_i(e',t))}{\Gamma_i(t)}
 \ \geq\ c\min\{1,\sin\beta/b_t\}.
\end{equation}
On an interior compact interval this follows by integrating \(d(iI-NP_E)\).
The cap moment is \(-\Gamma_i(t)N(P_e-I/N)/(N-1)\) by invariance and
its component along \(e\), where \(P_e=ee^*\).
For \(t\geq3/4\) choose the phase so that
\(e'=e\cos\beta+v\sin\beta\) with \(v\in S\).
On the fixed positive fraction \(\operatorname{Re}(v^*u)<-19/20\)
of each angular level \(y=|P_Ee|^2>t\), we have
\(|P_Ev|^2\leq1-y|u^*v|^2\). Thus for \(0<y-t<c_0 b_t^2\),
\[
 y-|P_Ee'|^2
 =\sin^2\beta\,(y-|P_Ev|^2)
   -2\sin\beta\cos\beta\sqrt{y(1-y)}\,\operatorname{Re}(v^*u)
 \geq c_1\sin\beta\,b_t .
\]
Taking \(0<y-t<\min(c_0 b_t^2,c_1 b_t\sin\beta)\) proves
\eqref{asy:angle} by \eqref{asy:weights}. Orthogonal complementation
gives the case \(t\leq1/4\).

For bounded \(v\in e^\perp\), a center
\(e'=(e+s b_t v)/|e+s b_t v|\) changes the cap threshold in \(\rho\) to
\begin{equation}\label{asy:tilt}
 \rho=s\operatorname{Re}(v^*u)+O(s^2).
\end{equation}
The expansion is uniform in \(t,u,W\). In fact the angle from a unit vector
to a plane changes by at most the angle of the displacement. The angle for
\(e\) is \(\arctan(R\exp\rho)\), whose derivative is comparable to \(b_t\)
on \(|\rho|\leq1\). Thus membership changes only for \(|\rho|=O(|s|)\).
There, dividing \(|P_Ee'|^2-t\) by \(2b_t^2\) gives
\(-\rho+s\operatorname{Re}(v^*u)+O(s^2)\) with \(\rho\)-derivative
\(-1+O(|s|)\), as follows directly from \eqref{asy:flags}.
Consequently, for a family at normalized distance \(O(s)\) from the
reference cap, all competing centers at this distance have the form used
in \eqref{asy:tilt} with bounded \(v\). For the weighted sum
\eqref{asy:asymmetry}, it suffices to apply \eqref{asy:angle} to the
term of weight at least \(1/2\).

\subsection{Smooth perturbations and the lower bounds}\label{asy:recovery}

Take a smooth mean-zero function \(f\) on \(S\), and a smooth real function
\(g\). For small \(s>0\) consider the open family of lines with
\[
 \rho<s f(u)+s^2g(u)+b_s,\qquad b_s=O(s^2),
\]
including \(e\mathbb F\). Let \(A_i(s)\) consist of all \(i\)-planes meeting
this family of lines. The ordinary and essential shadows of \(A_a(s)\) both
equal \(A_m(s)\). Indeed every \(m\)-plane containing a chosen line
contains a nonempty open set of \(a\)-planes meeting the line family.
In the coordinates \eqref{asy:flags}, every line of \(E\) outside
\(e^\perp\) has the form \((e+r(u+w))\mathbb F\) with \(w\in W\).
Writing \(u_w=(u+w)/\sqrt{1+|w|^2}\), we obtain the exact boundary
\begin{align}
 \rho_i(u,W)&=b_s+\sup_{w\in W}
  \big\{s f(u_w)+s^2 g(u_w)-\tfrac12\log(1+|w|^2)\big\}\notag\\
 &=b_s+s f(u)+s^2g(u)+\tfrac{s^2}2|P_W\nabla f(u)|^2+O(s^3).
 \label{asy:envelope}
\end{align}
Indeed \(|u_w-u|\leq\min(2,|w|)\) and comparison with \(w=0\)
forces \(|w|=O(s)\) at every maximizer. Taylor expansion and completing
the square then give the second line uniformly. Since
\(\mathbb E_W P_W=(i-1)P_{\mathcal H_u}/(N-2)\), integration of
\eqref{asy:weights} gives
\begin{align}
 \frac{\mu_i(A_i(s))-B_i(t)}{\Gamma_i(t)}
 &= b_s+s^2\int_S g\dd\sigma\notag\\
 &\quad+\frac{s^2}2\int_S
 \left(\frac{i-1}{N-2}|\nabla_{\mathcal H}f|^2+d(Nt-i)f^2\right)\dd\sigma
 +O(s^3).
 \label{asy:volume}
\end{align}
For \(g=0\) choose \(b_s=O(s^2)\) so the input mass is exactly \(B_a(t)\).
This is possible uniformly in \(t\) since the derivative of the left
side in \(b_s\) is \(1+O(s)\). Subtracting the two expansions and using
\eqref{asy:tilt} gives
\begin{equation}\label{asy:recover}
 \delta=\tfrac12(m-a)s^2\mathcal E(f)+O(s^3),\qquad
 \mathcal A_{t,\lambda}=s\Phi(f)+O(s^2).
\end{equation}
In the second formula the errors are uniform in both \(t\) and \(\lambda\).
Indeed the normalized mass between the two boundaries in each fiber is
\(s|f(u)-\operatorname{Re}(v^*u)|+O(s^2)\) for bounded \(v\), and
\eqref{asy:angle} restricts the infimum to a bounded set.

The shadow inequality gives \(\mathcal E(f)\geq0\), and the upper bound
in Theorem~\ref{thm:main}
applied to \eqref{asy:recover} gives \(\Phi(f)\leq C\sqrt{\mathcal E(f)}\).
In particular the energy is positive off the real linear functions, a
closed finite-dimensional subspace. Its value on these functions is zero
by \eqref{asy:energy} and spherical symmetry. The constants in
\eqref{asy:constant} are finite and positive, as witnessed for instance by
\(f(u)=(\operatorname{Re}u_1)^3\). This proves the lower bound in
\eqref{asy:joint}, uniformly, by fixing one smooth test function at a time.

For \eqref{asy:odd} take \(t=1/2\), odd \(f\),
\(g=-|\nabla_{\mathcal H} f|^2/4\), and \(b_s=-C_0s^3\).
We verify that the line family contains no orthogonal pair if \(C_0\)
is sufficiently large. Orthogonality forces
\(u^*u'=-1/(rr')\), a negative real number even over \(\mathbb H\).
Thus \(u'=(-u+w)/\sqrt{1+|w|^2}\) for \(w\in\mathcal H_u\) and
\(\log(rr')=\frac12\log(1+|w|^2)\). By oddness and the Lipschitz bound,
membership of both lines first forces \(|w|=O(s)\). The sum of the two
thresholds minus \(\log(rr')\) is then at most
\[
 s\langle\nabla_{\mathcal H} f(u),w\rangle_{\mathbb R}
 -\tfrac12s^2|\nabla_{\mathcal H} f(u)|^2-\tfrac12|w|^2
 +(C_1-2C_0)s^3\leq0
\]
for \(2C_0\geq C_1\). This contradicts strict membership.
Hence the entire hitting family \(A_a(s)\) is independent, and
\eqref{asy:volume} yields
\begin{equation}\label{asy:recoverodd}
 \delta_{\rm ind}=\tfrac14(N-2a)s^2\mathcal E(f)+O(s^3),\qquad
 \mathcal A_{\rm ind}=s\Phi(f)+O(s^2).
\end{equation}
This proves the lower bound in \eqref{asy:odd}.

\subsection{Compactness of rescaled boundaries}\label{asy:compactness}

We turn to arbitrary measurable shadow pairs. A useful feature of the
argument is that the two families need have no radial monotonicity at all.
We derive this property in the limit by moving a small distance along a
horizontal great circle and then returning along the same arc.

Allow the reference threshold \(t\) to vary and the two masses to differ
slightly from the corresponding cap masses. Put \(S_a=A\), \(S_m=B\) and
\[
 b_i=\frac{\mu_i(S_i)-B_i(t)}{\Gamma_i(t)} .
\]
In the coordinates \eqref{asy:flags}, denote the two indicators by
\(\alpha(\rho,u,W_a)\) and \(\beta(\rho,u,W_m)\), respectively. Bars
denote angular averages with respect to \(\omega_a,\omega_m\).
We use \(s\downarrow0\) as a sequence parameter and suppress its index.
After rotating the centers to a fixed \(e\), suppose
\begin{align}
 &|b_a|+|b_m|=O(s^2),\qquad t\longrightarrow t_0\in(0,1],\label{asy:hyp1}\\
 &\int_{\mathbb R}\min(1,|\rho|)\big(
       q_a|\bar\alpha-\chi|+q_m|\bar\beta-\chi|\big)\dd\rho=O(s^2).
                                                        \label{asy:hyp2}
\end{align}
If \(t_0=1\), choose \(M>0\) such that \(c\exp(M)/2>\exp(1)\)
for the constant \(c\) of Lemma~\ref{lem:tail}.
For small \(R\), the condition \(\rho>M\) implies
\(|P_{E^\perp}e|>R\exp(M)/2\). On the output side,
\(|P_{F^\perp}e|>cR\exp(M)/2\) implies \(\rho>1\).
Lemma~\ref{lem:tail}, \eqref{asy:hyp2} and
\(\Gamma_m(t)^{D/L}\asymp\Gamma_a(t)\) therefore give
\begin{equation}\label{asy:hyp3}
 \int_M^\infty q_a(\rho)\bar\alpha(\rho)\dd\rho
 \leq\frac{C(\Gamma_m(t)s^2)^{D/L}}{\Gamma_a(t)}
 =O(s^{2D/L})=o(s^2).
\end{equation}

\begin{lemma}[Boundary compactness]\label{asy:compact}
Under \eqref{asy:hyp1} and \eqref{asy:hyp2}, after passing to a subsequence
there is a mean-zero \(f\in L^2(S)\) such that
\begin{equation}\label{asy:L1}
 \iint_{|\rho|<1}
 \left|\alpha_i(\rho,u,W_i)-\mathbf 1_{\{\rho<s f(u)\}}\right|
 \dd\rho\dd\omega_i=o(s),\qquad
 \alpha_a=\alpha,\quad\alpha_m=\beta .
\end{equation}
Moreover, with \(K=d(m-a)\),
\begin{align}
 \mathcal R_s
 &=\int_0^\infty(q_a-q_m)\bar\alpha\dd\rho
   +\int_{-\infty}^0(q_m-q_a)(1-\bar\beta)\dd\rho\notag\\
 &=\tfrac12 K s^2\int_S f^2\dd\sigma+o(s^2).
                                                        \label{asy:radialcost}
\end{align}
\end{lemma}

\begin{proof}
\emph{Contact of angular sections.}
We may use representatives for which every \(E\in A\) has all its
extensions in \(B\). Indeed take the density-one points of \(A\) and
remove from the output space just the density-one points of \(B^c\).
The inverse image of a density-one set at a point under a smooth
submersion has density one at each point of the fiber, by local product
coordinates. Applied to both projections from the flag manifold, this
excludes an incident pair of such density points.

For \(W_a\subset W_m\) the planes with the same \((\rho,u)\) are incident.
In particular
\[
 h(\rho)=\bar\beta(\rho)-\bar\alpha(\rho)\geq0,\qquad
 q_*(\rho)=\min(q_a(\rho),q_m(\rho)).
\]
By separating the half-lines \(\rho>0\) and \(\rho<0\) we obtain the
exact identity
\begin{equation}\label{asy:split}
 b_m-b_a=\int_{\mathbb R} q_*h\dd\rho-\mathcal R_s .
\end{equation}
Since \(1-\exp(-K|\rho|)\leq C\min(1,|\rho|)\),
\eqref{asy:hyp2} implies \(\mathcal R_s=O(s^2)\).
Thus \(\int q_*h=O(s^2)\) and \(\int_I h=O_I(s^2)\) for every fixed
bounded interval \(I\).

At given \(\rho,u\) let \(x_0,y_0\) be the respective conditional means
of \(\alpha,\beta\) over \(W_a,W_m\). There is a constant \(c>0\) with
\[
 y_0-x_0\geq c\min(x_0,1-x_0).
\]
Indeed, in the nontrivial fibers the shadow inequality for ranks
\(a-1,m-1\) in \(\mathbb F^{N-2}\) applies. Its strictly concave profile
lies above the identity by at least this amount, by interpolation at
\(0,1/2,1\). When \(a=1\) or \(m=N-1\), one of \(x_0,y_0\) takes only
the values zero and one and the claim follows directly. Define
\[
 c(\rho,u)=
 \begin{cases}
  \mathbf 1_{\{x_0\geq1/2\}},&\rho\geq0,\\
  \mathbf 1_{\{y_0\geq1/2\}},&\rho<0.
 \end{cases}
\]
The smaller of \(y_0,1-y_0\) is at most
\(\min(x_0,1-x_0)+y_0-x_0\). Either choice therefore gives
\begin{equation}\label{asy:contact}
 \int|\alpha-c|\dd\omega_a+\int|\beta-c|\dd\omega_m\leq C h(\rho).
\end{equation}

\emph{Short arcs and radial monotonicity.}
For \(0\leq\theta<\pi/2\) put \(\ell(\theta)=-\log\cos\theta\).
Given \(u\), take a uniform flag \(W_a\subset W_m\) in \(\mathcal H_u\)
and choose \(v\) uniformly on the unit sphere of \(W_m\ominus W_a\).
Then \(u_\theta=u\cos\theta+v\sin\theta\) is the endpoint of a horizontal
arc. The \(a\)-plane with parameters \((\rho+\ell(\theta),u_\theta,W_a)\)
lies in the \(m\)-plane with parameters \((\rho,u,W_m)\), since
\(\exp(\ell(\theta))u_\theta=u+v\tan\theta\).
By invariance both angular flags have their original laws. Also \(v\)
given \(u\) is uniform on the unit sphere of \(\mathcal H_u\).
The law of \((u,u_\theta)\) is symmetric by invariance of the orthonormal
two-frame \((u,v)\) under a real orthogonal change of columns. Hence
\eqref{asy:contact} yields
\begin{equation}\label{asy:arc}
 \mathbb E\big(c(\rho,u)-c(\rho-\ell(\theta),u_\theta)\big)_+
 \leq C\big(h(\rho)+h(\rho-\ell(\theta))\big),
\end{equation}
where \(x_+=\max(x,0)\).
The inequality adds along any sequence of arcs with these adjacent
marginals. More explicitly, if the successive losses are
\(\ell_1,\ldots,\ell_k\) and \(p_j=\sum_{l=1}^j\ell_l\), then
\begin{equation}\label{asy:path}
 \mathbb E\big(c(\rho,u_0)-c(\rho-p_k,u_k)\big)_+
 \leq C\sum_{j=0}^k h(\rho-p_j),\qquad p_0=0 .
\end{equation}
We may condition on the prescribed lengths. The steps need not be
independent. In particular a single great-circle arc may be subdivided
into equal pieces since its moving two-frame remains uniform.

Go out and back with equal losses \(b/2\) for \(0<b\leq1\).
Integration of \eqref{asy:path} for \(|\rho|\leq2\) gives
\begin{align}
 \int_{-2}^2\!\int_S\big(c(\rho,u)-c(\rho-b,u)\big)_+\dd\sigma\dd\rho
 &\leq C s^2,\notag\\
 \int_{-2}^2\!\int_S|c(\rho,u)-c(\rho-b,u)|\dd\sigma\dd\rho
 &\leq C(s^2+b).
 \label{asy:radialtranslation}
\end{align}
The second estimate uses cancellation of the signed integrals except
on the two end intervals of length \(b\).
Next subdivide an arc of length \(\theta\leq1/4\) into
\(k=\max(1,\lceil\theta/s\rceil)\) equal parts. Its total loss is
\(k\ell(\theta/k)\leq C\theta s\). Combining \eqref{asy:path} with
\eqref{asy:radialtranslation} and using identical marginal laws at
equal radius gives
\begin{equation}\label{asy:angulartranslation}
 \int_{-1}^1 \mathbb E|c(\rho,u)-c(\rho,u_\theta)|\dd\rho
 \leq C(s^2+s\theta).
\end{equation}

\emph{A two-step averaging kernel.}
For \(0<r_0<1/8\), take two successive independent choices of horizontal
direction, each uniform given its starting point, with independent
angles uniform in \([r_0,2r_0]\). Denote the resulting transition by
\(P_{r_0}(u,\cdot)\). It has a density with respect to \(\sigma\) of
the form \(k_{r_0}(u^*u')\). To see this, let \(\theta,\varphi\) be
the angles and \(v\) the first direction. In the second horizontal
space take the first basis vector \(-u\sin\theta+v\cos\theta\).
If \(\zeta\in\mathbb F\) is the first coordinate of the second unit
direction in this basis, then
\[
 u^*u'=\cos\theta\cos\varphi-\sin\theta\sin\varphi\,\zeta .
\]
The two real coefficients have a joint density, since the Jacobian
of their map from \((\theta,\varphi)\) is nonzero off the diagonal.
The variable \(\zeta\) is independent of the angles. It has a density
in the unit ball if \(N>3\). If \(N=3\) it is uniform on the unit sphere
of \(\mathbb F\), and the second coefficient has a density given the
first, so polar coordinates again give absolute continuity in
\(\mathbb F\). This includes the two signs for \(\mathbb R\).
The projection \(u^*u'\) of a uniform \(u'\in S\) has positive density
inside the unit ball. The stabilizer of \(u\) is transitive on each
fiber, which proves the density assertion.

Approximating \(k_{r_0}\) in \(L^1\) of this projected uniform law by
continuous functions gives kernel approximation in \(L^1(\mathrm d\sigma(u'))\)
uniformly in \(u\). In particular
\begin{equation}\label{asy:uniformac}
 \lim_{\eta\downarrow0}
 \sup_{u,\,\sigma(J)\leq\eta} P_{r_0}(u,J)=0.
\end{equation}
The averaging operator maps the unit ball of \(L^\infty(S)\) into an
equicontinuous family, by the same approximation.

Consider \(c(sx,u)\) on a fixed bounded interval of \(x\).
Applying \(P_{r_0}\) changes it in \(L^1(\mathrm dx\dd\sigma)\) by
\(O(s+r_0)\), by \eqref{asy:angulartranslation}.
Convolution in \(x\) with a smooth probability kernel supported in
\((-r_0,r_0)\) has the same error bound by \eqref{asy:radialtranslation}
on a slightly enlarged interval. For fixed \(r_0\) the doubly averaged
functions form a bounded equicontinuous family. Letting \(r_0\) decrease
to zero proves local \(L^1\) precompactness. The limit along a subsequence
is an indicator. The first bound of \eqref{asy:radialtranslation}
with \(b=s b'\), divided by \(s\), makes it nonincreasing in \(x\)
for almost every \(u\). It suffices to take rational \(b'>0\) and then
use continuity of translations in local \(L^1\).

By \eqref{asy:contact} the same limit holds for the two original
indicators in their respective angular spaces. On bounded \(x\)-intervals
\eqref{asy:hyp2} bounds the integral of \(|x|\) times the absolute
difference from \(\chi(x)\) by a constant independent of the interval,
once \(s\) is small. The limiting indicator is therefore
\(\mathbf 1_{\{x<f(u)\}}\), with
\(\frac12\int f^2\dd\sigma<\infty\). On \(T s<|\rho|<1\) the unweighted
mass of either difference from \(\chi\) is \(O(s/T)\) by
\eqref{asy:hyp2}. This proves \eqref{asy:L1} by truncation. On
\(|\rho|\geq1\) the weighted mass of each difference is \(O(s^2)\).
Consequently \(b_a/s\to\int f\dd\sigma\) by
\eqref{asy:weights} and \eqref{asy:L1}, giving mean zero.

\emph{Exclusion of second-order concentration.}
Local \(L^1\) convergence alone would allow thin excursions far beyond
the scale \(s\) to change the coefficient in \eqref{asy:radialcost}.
We first treat excursions a fixed distance away from \(\rho=0\).
For each fixed \(b>0\) we claim
\begin{equation}\label{asy:far}
 \int_b^\infty q_a\bar\alpha\dd\rho+
 \int_{-\infty}^{-b}q_m(1-\bar\beta)\dd\rho=o(s^2).
\end{equation}
Rescale \(e^\perp\) by \(R^{-1}\), preserving flags, so that the
reference radius is one. Write tildes for the rescaled families.
The densities for \(t=1/2\) are bounded by constant multiples of
\(q_i\) everywhere by \eqref{asy:weights}. Thus in the rescaled compact
Grassmannians the portions of \(\widetilde A,\widetilde B\) with
\(\rho>b/2\), and of their complements with \(\rho<-b/2\), all have
mass \(O_b(s^2)\).

For every input with \(\rho>b\), a fraction bounded below in terms of
\(b\) of its extensions have \(\rho>b/2\). Indeed at fixed input
projection \(y\) the output projection has the law \(y+(1-y)Z\)
with \(Z\) beta of parameters \(d(m-a)/2,d(N-m)/2\).
For every output with \(\rho<-b\), a fraction bounded below of its
subplanes have \(\rho<-b/2\) by the same argument on orthogonal
complements. By Lemma~\ref{lem:compact},
the joint flag probability of any two sets of masses \(O_b(s^2)\)
is \(o(s^2)\). In fact each indicator divided by \(s\) is bounded
and weakly zero in \(L^2\), by absolute continuity of the integral
of the square of each test function. Applying this to the two indicated
pairs of sets and using incidence gives
\(\mu_a(\widetilde A\cap\{\rho>b\})=o(s^2)\) and
\(\mu_m(\widetilde B^c\cap\{\rho<-b\})=o(s^2)\).
To change back, the original \(q_i\) are bounded by constant multiples
of the rescaled densities on the whole line when \(t_0<1\), and on
\((-\infty,M]\) when \(t_0=1\). Now \eqref{asy:hyp3} proves
\eqref{asy:far}.

It remains to treat the region between the scales \(s\) and one.
Write \(J_\rho=\{u:c(\rho,u)=1\}\).
For \(0<\rho\leq1\) one has
\begin{equation}\label{asy:smallsections}
 \sigma(J_\rho)+\sigma(S\setminus J_{-\rho})
 \leq C s^2/\rho^2 .
\end{equation}
Indeed, by taking the angular means of the incidence along a single
arc, \(\bar\alpha(\rho)\leq\bar\beta(\rho')\) whenever
\(\rho'\leq\rho\). Integrate over \(\rho/2<\rho'<\rho\) and use
\eqref{asy:hyp2} and \(\sigma(J_\rho)\leq2\bar\alpha(\rho)\).
For the other side integrate
\(1-\bar\beta(-\rho)\leq1-\bar\alpha(\rho')\) over
\(-\rho<\rho'<-\rho/2\) and use the negative-radius convention
\(\sigma(S\setminus J_{-\rho})\leq2(1-\bar\beta(-\rho))\).

Fix \(0<r_0<1/8\). For \(T s\leq b\leq r_0^2\) consider
\(b\leq\rho\leq 2b\). We construct a path with endpoint law
\(P_{r_0}\) and \emph{fixed} radial loss \(b/2\). Subdivide each
of the two random arcs of the kernel into
\(k=\lceil C_2 r_0^2/b\rceil\) equal parts. For a sufficiently large
absolute \(C_2\) the combined loss is at most \(b/2\), since
\(\ell(\theta)\leq C\theta^2\) for these angles. Append an out-and-back
arc at the endpoint with half of the remaining loss each way.
Conditionally on the two chosen angles every adjacent pair still has
the uniform law required for \eqref{asy:path}. The added steps ensure
that the target section is independent of those angles.

Choose \(T=T(r_0)\) sufficiently large that
\eqref{asy:uniformac} and \eqref{asy:smallsections} imply
\(\sup_u P_{r_0}(u,J_{\rho-b/2})\leq1/2\).
The left side of \eqref{asy:path}, averaged over the two angles, is
therefore at least \(\sigma(J_\rho)/2\). Integrating over the annulus,
each of the \(2k+3\) translated integrals of \(h\) is bounded by
\(\int_{b/2}^{2b}h\). Hence
\[
 \int_b^{2b}\rho\,\sigma(J_\rho)\dd\rho
 \leq C r_0^2\int_{b/2}^{2b}h(\rho)\dd\rho .
\]
For the holes at \(-\rho\) use the reversed path from
\(-\rho+b/2\) to \(-\rho\). Its endpoint pair has the same law,
since the one-step kernel is symmetric and the two steps are
identically distributed. Equivalently one may use the reversed
inequality for the complementary indicators. This gives the same
bound for \(\sigma(S\setminus J_{-\rho})\) with \(h(-\rho)\).
By \eqref{asy:contact} the inequalities hold also for
\(\bar\alpha(\rho)\) and \(1-\bar\beta(-\rho)\), with a change of
constant. Summing over \(b=2^j T s\leq r_0^2\) uses only bounded overlap
of \([b/2,2b]\). We obtain
\begin{equation}\label{asy:annuli}
 \int_{T s}^{r_0^2}\rho
       \big(\bar\alpha(\rho)+1-\bar\beta(-\rho)\big)\dd\rho
 \leq C r_0^2 s^2 .
\end{equation}
The constant is independent of \(r_0\) and \(T\) once \(T\geq T(r_0)\).
On \(|\rho|\leq T s\) the expansion
\(q_a-q_m=K\rho+O(\rho^2)\) and the local \(L^1\) limit identify
the integral in \eqref{asy:radialcost} after division by \(s^2\).
The complement contributes at most \(C r_0^2+o(1)\) by
\eqref{asy:annuli} and \eqref{asy:far}. Taking first the limit in
\(s\), then \(T\to\infty\), then \(r_0\downarrow0\), gives
\(K\int_S f^2\dd\sigma/2\), as required.
\end{proof}

\subsection{The cost of angular displacement}\label{asy:angular}

The positive term in \eqref{asy:split} measures the gain of the output
section over the input section at the same radius. A small angular
motion depending on the flag tests this gain against every horizontal
vector field. Only its projection onto the added directions can be used.
This accounts for the coefficient \((m-a)/(N-2)\) below.

\begin{lemma}\label{asy:lower}
The function \(f\) of Lemma~\ref{asy:compact} has a weak horizontal
gradient in \(L^2(S)\). Along the subsequence selected in that lemma,
\begin{equation}\label{asy:liminf}
 \liminf_{s\downarrow0}\frac{b_m-b_a}{s^2}
 \geq\frac{m-a}{2}\mathcal E(f).
\end{equation}
Here the weak gradient is the horizontal field \(Y_f\) satisfying
\(\int\langle Y_f,X\rangle_{\mathbb R}\dd\sigma
 =-\int f\operatorname{div}_S X\dd\sigma\) for every smooth horizontal
field \(X\).
\end{lemma}

\begin{proof}
Let \(\omega\) be the invariant probability on angular flags
\(\xi=(u,W_a,W_m)\) with \(W_a\subset W_m\subset\mathcal H_u\)
of dimensions \(a-1,m-1\). Fix a smooth horizontal field \(X\) on \(S\)
and put
\[
 Y(\xi)=P_{W_m\ominus W_a}X(u),\qquad
 U_s(\xi)=\exp\big(s(Yu^*-uY^*)\big).
\]
This unitary fixes \(W_a\) pointwise and sends \(u\) along its horizontal
great circle through angle \(s|Y|\). For small \(s\) the map
\(\Theta_s(\xi)=(U_su,W_a,U_sW_m)\) is a diffeomorphism of the
angular flag manifold, since it is a smooth perturbation of the
identity on a compact manifold. Write \(V=\partial_s\Theta_s|_{s=0}\)
and \(p_s(\xi)=-\log\cos(s|Y|)=s^2|Y|^2/2+O(s^4)\).
Regard \(\alpha,\beta\) as functions on the flag manifold by the
respective projections. The same incidence used in \eqref{asy:arc}
gives the pointwise inequality
\[
 \alpha(\rho+p_s(\xi),\Theta_s(\xi))\leq\beta(\rho,\xi).
\]
Fix \(0<\varepsilon<1\) and choose a smooth nonnegative \(w\) supported
in \((-1/2,1/2)\), with \(w(0)=1-\varepsilon\) and \(w\leq q_*\)
for all \(t\). Such a function exists by the uniform bounds near zero.
It follows that
\begin{equation}\label{asy:test}
 \int q_*h\dd\rho
 \geq \iint w(\rho)
 \big(\alpha(\rho+p_s,\Theta_s(\xi))-\alpha(\rho,\xi)\big)\,
 \dd\rho\dd\omega(\xi).
\end{equation}
Split \(\alpha=\chi+\eta\). The term with \(\chi\) on the right is
\(-s^2w(0)\int|Y|^2\dd\omega/2+O(s^4)\).
In the term with \(\eta\), change variables in the first integral by
\((\rho,\xi)\mapsto(\rho+p_s(\xi),\Theta_s(\xi))\).
The inverse angular Jacobian is
\(1-s\operatorname{div}_{\omega} V+O(s^2)\), and the change in \(w\)
is \(O(s^2)\). The error is multiplied by the integral of \(|\eta|\)
on \(|\rho|<1\), which is \(O(s)\) by \eqref{asy:L1}.
Hence this term is
\[
 -s\iint w(\rho)\eta(\rho,\xi)
     \operatorname{div}_{\omega}V(\xi)\dd\rho\dd\omega(\xi)+O(s^3)
 =-s^2w(0)\int f(u)\operatorname{div}_{\omega}V\dd\omega+o(s^2).
\]
The last equality follows by \eqref{asy:L1} and dominated convergence
for the integral between \(0\) and \(s f(u)\).

Write \(\kappa=(m-a)/(N-2)\). Conditional on \(u\) we have
\(\mathbb E(Y\mid u)=\kappa X(u)\) and
\(\mathbb E(|Y|^2\mid u)=\kappa|X(u)|^2\) by invariance.
Also \(\mathbb E(\operatorname{div}_{\omega}V\mid u)
=\kappa\operatorname{div}_S X\). Indeed, testing against any smooth
function of \(u\) and integrating by parts on the flag manifold gives
this identity because the \(u\)-component of \(V\) is \(Y\).
Divide \eqref{asy:test} by \(s^2\), take the lower limit and let
\(\varepsilon\downarrow0\). We obtain
\[
 \liminf_{s\downarrow0}s^{-2}\int q_*h\dd\rho
 \geq\kappa\left(
 -\int_S f\operatorname{div}_S X\dd\sigma
 -\frac12\int_S |X|^2\dd\sigma\right).
\]
The left side is finite by \eqref{asy:split}.
Replacing \(X\) by arbitrary real multiples shows that the linear
functional in \(X\) is bounded in \(L^2\). The Riesz representation
theorem gives the weak gradient, since smooth horizontal fields are
dense by smoothing and pointwise projection. Optimizing in \(X\)
gives the lower bound \(\kappa\int|\nabla_{\mathcal H} f|^2\dd\sigma/2\).
Subtracting \eqref{asy:radialcost} in \eqref{asy:split} proves
\eqref{asy:liminf}.
\end{proof}

\subsection{The limiting ratios and attainment}\label{asy:finish}

\begin{proof}[Proof of Theorem~\ref{asy:sharp}]
First, the inequalities
\(\Phi(f)\leq\mathfrak C\sqrt{\mathcal E(f)}\) and its odd counterpart
extend to functions with weak horizontal gradient in \(L^2\).
Average \(f(g^{-1}u)\) in the unitary group of \(\mathbb F^{N-1}\)
against smooth approximate identities at the group identity.
These averages are smooth on the sphere by transitivity. The action
preserves \(\mathcal H\), so their weak gradients are the corresponding
averages of \(g\nabla_{\mathcal H}f(g^{-1}u)\), by the weak definition.
Both averages converge in \(L^2\), first for continuous functions or
fields by uniform continuity and then by density. Mean zero and oddness
are preserved. This proves the extension since \(\Phi\) is Lipschitz
in \(L^1\).

Take any sequence of shadow pairs with \(s=\sqrt{\delta}\downarrow0\),
and take a subsequence on which the thresholds converge.
If \(t\to0\), pass to the dual pair
\[
 A'=\{F^\perp:F\notin B\},\qquad
 B'=\{E^\perp:E\notin A\}
\]
of ranks \(N-m,N-a\) with reference threshold \(1-t\).
The two normalized distances are interchanged, and the normalized mass
errors \(b_a,b_m\) change from \(0,s^2\) to \(-s^2,0\). These assertions
follow from \(B_{N-i}(1-t)=1-B_i(t)\) and
\(\Gamma_{N-i}(1-t)=\Gamma_i(t)\).
The rank difference \(m-a\) is preserved. Thus, after relabeling if
needed, \(t\to t_0\in(0,1]\) and \(b_m-b_a=s^2\).

Apply Theorem~\ref{thm:main} at the exact input threshold.
Changing the reference log radius by \(O(s^2)\) suffices to pass
between this threshold and the one just specified, by
\eqref{asy:weights} and \(|b_a|=O(s^2)\). The two \(\Gamma_i\)
change by factors \(1+O(s^2)\), and the exact scaled deficit is
\(O(s^2)\). Moreover
\[
 \frac{|y_i-t|}{t(1-t)}
 =\frac{|\exp(2\rho)-1|}{t+(1-t)\exp(2\rho)}
\]
is comparable with \(|\rho|\) near zero and bounded below away
from zero elsewhere, uniformly in \(t\).
The weighted estimate therefore gives \eqref{asy:hyp2} at the chosen
center, since the intervening cap strip has normalized mass \(O(s^2)\).

Lemmas~\ref{asy:compact} and \ref{asy:lower} now give
\(\mathcal E(f)\leq 2/(m-a)\). For bounded \(v\), equations
\eqref{asy:L1}, \eqref{asy:weights} and \eqref{asy:tilt} give on each
side the normalized symmetric difference from the displaced cap,
divided by \(s\), in the form
\[
 \int_S |f(u)-\operatorname{Re}(v^*u)|\dd\sigma(u)+o(1).
\]
Indeed \eqref{asy:hyp2} controls the contribution from \(|\rho|\geq1\),
and within this interval the assertion follows first for bounded \(f\),
then by truncation in \(L^1\). The error is uniform on bounded sets of
\(v\), and \eqref{asy:angle} restricts the infimum to such a set.
It follows that along this subsequence, for any varying weights,
\[
 \frac{\mathcal A_{t,\lambda}}{s}\longrightarrow\Phi(f)
 \leq \mathfrak C\sqrt{\frac{2}{m-a}} .
\]
This proves the uniform upper bound in \eqref{asy:joint}.

For independence take \(m=N-a\), \(B=\{E^\perp:E\notin A\}\),
reference threshold \(1/2\) and \(s=\sqrt{\delta_{\rm ind}}\).
Now \((b_a,b_m)=(-s^2,s^2)\). The same change of reference radius
as above gives \eqref{asy:hyp2}. In \eqref{asy:flags} orthogonal
complementation sends
\[
  (\rho,u,W)\longmapsto
  (-\rho,-u,\mathcal H_u\ominus W).
\]
The indicators are complementary under this map. Their common limit
in \eqref{asy:L1} therefore satisfies \(f(-u)=-f(u)\) almost everywhere.
Since \(b_m-b_a=2s^2\), we obtain
\(\mathcal E(f)\leq4/(N-2a)\) and
\(\mathcal A_{\rm ind}/s\to\Phi(f)\), proving the upper bound in
\eqref{asy:odd}.

Finally choose sequences approaching the limiting ratios in
\eqref{asy:joint} and \eqref{asy:odd}, respectively, with \(t\) fixed
in the first case. The limiting functions have \(\Phi(f)>0\) by
\eqref{asy:recover} and \eqref{asy:recoverodd}. In both cases the
upper bounds just proved must be equalities. Thus the limiting
functions attain the suprema in \eqref{asy:constant} in the claimed
weak gradient class.
\end{proof}

\subsection{A strict improvement for orthogonal independence}

Applying the unrestricted estimate \eqref{asy:joint} to the complementary
pair generated by an independent family gives a leading coefficient
\(2\mathfrak C/\sqrt{N-2a}\), since
\(\delta=2\delta_{\rm ind}+O(\delta_{\rm ind}^2)\) and the change of
threshold costs \(O(\delta_{\rm ind})\) in the distances.
The antipodal constraint on the limiting displacement strictly improves
this coefficient in every dimension.

\begin{proposition}\label{asy:separation}
For all three fields and \(N\geq3\),
\[
 \mathfrak C>\frac2{\sqrt\pi}\,\mathfrak C_{\rm odd}.
\]
\end{proposition}

\begin{proof}
Set \(n=N-1\), \(M=dn\). On \(S^{M-1}\) the negative Laplacian
has eigenvalue \(l(l+M-2)\) on degree-\(l\) harmonics, by the polar
coordinate formula. For \(d>1\) the directions tangent to the fibers
\(u\mathbb F\cap S\) have an orthonormal frame \(u\zeta\) indexed by
an orthonormal real basis of the imaginary scalars \(\zeta\).
Differentiation along each frame field preserves harmonic degree,
since its flow is right multiplication by \(\exp(t\zeta)\).
On a fiber, a harmonic of degree \(l\) restricts to a polynomial of
degree at most \(l\). Its integrated squared fiber gradient is
therefore at most \(l(l+d-2)\) times its squared norm on that fiber.
Subtracting this bound from the full gradient energy gives
\[
 \int|\nabla_{\mathcal H}f_l|^2\dd\sigma
 \geq l d(n-1)\int f_l^2\dd\sigma
\]
for every degree-\(l\) harmonic \(f_l\). The energy splits by degree
because the fiber derivatives preserve degree. For \(d=1\) the
horizontal energy is the full gradient energy.

For odd \(f\), subtract its first harmonic. Only odd degrees \(l\geq3\)
remain, and the quotient distance is at most the \(L^2\) norm of this
remainder. Thus
\[
 \mathfrak C_{\rm odd}^2\leq
 \begin{cases}
 (n-1)/(2(n+2)),& d=1,\\
 1/(2d),& d>1 .
 \end{cases}
\]
For the unrestricted quotient let \(b=2\lfloor M/2\rfloor\).
Use the quadratic harmonic \(F\) given by the sum of \(b/2\) squared
real coordinates minus the sum of another \(b/2\) squared coordinates.
For \(d>1\) take half the real coordinates of each field entry with
each sign. Its restriction to every fiber is a trace-free quadratic,
since multiplication by each fixed entry is a similarity or zero.
The fiber estimate is then an equality. Consequently
\[
 \frac{\mathcal E(F)}{\int F^2\dd\sigma}=
 \begin{cases}(n+1)/(n-1),&d=1,\\ d,&d>1.\end{cases}
\]
Evenness gives \(\Phi(F)=\int|F|\dd\sigma\) by pairing antipodes.
Write \(F=Z(2U-1)\), where \(Z\) is the sum of the \(b\) used
squared coordinates. By the Gaussian representation \(U\) is
independent of \(Z\), with equal beta parameters \(z=b/4\).
Direct integration gives
\[
 \frac{(\mathbb E Z)^2}{\mathbb E Z^2}=\frac{b(M+2)}{M(b+2)},\qquad
 \frac{(\mathbb E|2U-1|)^2}{\mathbb E(2U-1)^2}
 =\frac{(2z+1)\Gamma(z+1/2)^2}{\pi\Gamma(z+1)^2}>\frac2\pi .
\]
The strict inequality follows by Cauchy--Schwarz in the gamma
integral, \(\Gamma(z+1)^2<(z+1/2)\Gamma(z+1/2)^2\).
For \(d>1\) we have \(Z=1\) and obtain
\(\mathfrak C^2>2/(\pi d)\). For \(d=1\) the ratio between the
resulting lower bound for \(\mathfrak C^2\) and the upper bound for
\(\mathfrak C_{\rm odd}^2\) is at least
\[
 \frac4\pi\,\frac{b(n+2)^2}{n(b+2)(n+1)}\geq\frac4\pi .
\]
The final fraction after \(4/\pi\) is \((n+2)/(n+1)\) for even
\(n\), and exceeds one by
\((n^2-n-4)/(n(n+1)^2)\) for odd \(n\geq3\).
\end{proof}

\subsection{The affine constant}\label{asy:affine}

Return to the affine notation of Theorem~\ref{thm:affine}. By dilation
we may take the input measure equal to one. We normalize the two
distances by \(D\) and \(L\), the derivatives of the ball-family
measures with respect to log radius at radius one.

\begin{corollary}\label{asy:affineratio}
For affine shadow pairs with \(\nu_j(\mathcal A)=1\), put
\(\delta_{\rm aff}=(\nu_k(\mathcal B)-1)/L\) and
\[
 \mathcal A_{{\rm aff},\lambda}
 =\inf_{w\in\mathbb F^n}
 \left\{\lambda\frac{\nu_j(\mathcal A\triangle\mathcal B_j(w,1))}{D}
 +(1-\lambda)\frac{\nu_k(\mathcal B\triangle\mathcal B_k(w,1))}{L}
 \right\}.
\]
Uniformly for \(0\leq\lambda\leq1\),
\begin{equation}\label{asy:affineformula}
 \lim_{\varepsilon\downarrow0}
 \sup_{0<\delta_{\rm aff}\leq\varepsilon}
 \frac{\mathcal A_{{\rm aff},\lambda}}{\sqrt{\delta_{\rm aff}}}
 =\sqrt{\frac{2}{m-a}}\,\mathfrak C .
\end{equation}
The lower bound holds for ordinary shadows of open families.
\end{corollary}

\begin{proof}
Lift a fixed affine pair at scale \(v\downarrow0\) as in
Section~\ref{sec:affine}. The compact scaled deficit tends to
\(\delta_{\rm aff}\), and
\(\Gamma_i(t_v)\sim c_{i-1} k_{i-1}v^{c_{i-1}}\) for \(i=a,m\).
Select centers minimizing \eqref{asy:asymmetry}. When
\(\delta_{\rm aff}\) is sufficiently small, \eqref{asy:joint} gives
positive relative overlap on the side of weight at least \(1/2\).
The bounded-center argument of Section~\ref{sec:affine} applies to
that side, giving a subsequence of axes \([e+v w_v']\) with
\(w_v'\to w\). By \eqref{eq:shift} the cap indicators converge almost
everywhere to those of \(\mathcal B_j(w,1)\) and \(\mathcal B_k(w,1)\)
in their affine charts. Fatou's lemma and the preceding normalizations
bound \(\mathcal A_{{\rm aff},\lambda}\) by the lower limit of the
compact minima, taking a subsequence realizing this lower limit first.
The uniformity of \eqref{asy:joint} now gives the upper bound.

For the reverse inequality use the affine point set
\(\log|z|<s f(z/|z|)+b_s\), including the origin, and its hitting
families of \(j\)-planes and \(k\)-planes. For an affine plane
\(W+\exp(\rho)u\) the same envelope \eqref{asy:envelope} holds with
\(g=0\). In affine rank \(i-1\) the radial measure divided by \(c_{i-1}\)
is \(\exp(c_{i-1}\rho)\dd\rho\dd\omega_i\), exactly the \(t=1\) limit of
\eqref{asy:weights}. Choose \(b_s=O(s^2)\) to fix the input mass at
one. Equation \eqref{asy:volume} at \(t=1\) now gives
\(\delta_{\rm aff}=(m-a)s^2\mathcal E(f)/2+O(s^3)\).
Translation by \(s v\) moves the unit ball-family boundary to
\(\rho=s\operatorname{Re}(v^*u)+O(s^2)\), by expanding
\(|\exp(\rho)u-sP_{W^\perp}v|^2=1\).
All competing translations are \(O(s)\). Indeed two unit balls in a
fiber whose centers differ by \(z\) have symmetric difference at least
\(c\min(1,|z|)\), by slicing along \(z\) over a transverse disk of
radius \(1/2\). A fixed positive fraction of directions \(W\) satisfy
\(|P_{W^\perp}w|\geq |w|/2\).
Consequently \(\mathcal A_{{\rm aff},\lambda}=s\Phi(f)+O(s^2)\)
uniformly in the weight. Optimizing over smooth \(f\) finishes the proof.
\end{proof}

\subsection{The projection and isoperimetric coefficients}

In the real case put \(n=N-1\), and let \(\kappa_l\) be the volume
of the Euclidean unit ball in dimension \(l\). For a Borel set
\(E\subset\mathbb R^n\) of volume \(\kappa_n\), write
\[
 \alpha(E)=\inf_w\frac{|E\triangle(w+B^n)|}{\kappa_n},\qquad
 M_k(E)=\int_{\G_k(\mathbb R^n)}
          \frac{|P_{V^\perp}E|}{\kappa_{n-k}}\dd V ,
\]
where \(B^n\) is the unit ball and the Grassmannian has probability
measure. The projected volume is taken in dimension \(n-k\).
Let \(P(E)\) be perimeter in the sense of total variation.

\begin{corollary}\label{asy:iso}
Let \(Q_n\) be the small-asymmetry isoperimetric coefficient,
as in Cicalese and Leonardi \cite[Remark~4.4]{CL}. Then
\begin{align}
 Q_n&=\liminf_{\alpha(E)\to0^+}
 \frac{P(E)/(n\kappa_n)-1}{\alpha(E)^2}
 =\frac{n-1}{2n^2\mathfrak C^2},\label{asy:ison}\\
 \liminf_{\alpha(E)\to0^+}
 \frac{M_k(E)-1}{\alpha(E)^2}
 &=\frac{k(n-k)}{n-1}\,Q_n,\qquad 1\leq k<n .
 \label{asy:project}
\end{align}
All these lower limits are unchanged if one restricts to smooth
strictly convex bodies.
\end{corollary}

\begin{proof}
The ordinary affine shadow of the point family \(E\) has measure
\(M_k(E)\). Apply \eqref{asy:affineformula} with
\(j=0\), \(\lambda=1\). Then
\(\mathcal A_{{\rm aff},1}=\alpha(E)/n\),
\(\delta_{\rm aff}=(M_k(E)-1)/(n-k)\), and \(m-a=k\).
It follows that the lower limit in \eqref{asy:project} is
\(k(n-k)/(2n^2\mathfrak C^2)\). Indeed only sequences with
\(M_k(E)\to1\) can have a bounded quotient, and the radial examples
in the proof of Corollary~\ref{asy:affineratio} realize the matching
upper bound. For each fixed smooth \(f\) their closures are strictly
convex for small \(s\). The defining function
\(|z|^2\exp(-2s f(z/|z|)-2b_s)\) has Hessian uniformly close to
\(2I\) off zero by homogeneity, and extends with zero gradient at
zero. Passing to the closure changes the projected volumes by zero.

For the perimeter comparison take the density-one representative
\(E^{(1)}\). It preserves \(\alpha(E)\) and \(P(E)\), and
\[
 M_1(E^{(1)})\leq P(E)/(n\kappa_n).
\]
This is the line-variation inequality of Abas \cite[Lemma~10.1]{Abas}.
In brief, smooth mollifications of \(\mathbf 1_E\) tend to one
at every density-one point and vanish at infinity. On each line
through such a point their variation has lower limit at least two.
Integrating in the offsets and directions and applying Fatou gives
the comparison, since the average of \(|u\cdot v|\) for unit \(v\)
and uniform \(u\in S^{n-1}\) is \(2\kappa_{n-1}/(n\kappa_n)\)
and mollification does not increase total variation.
For convex bodies equality holds by Cauchy's projection formula.
Thus the coefficient for \(k=1\) equals \(Q_n\), proving both claims.
\end{proof}

\subsection{Explicit constants for real lines in three dimensions}

For real lines in three dimensions the limiting sphere is a circle.
The unrestricted and the odd problems have different optimal profiles,
with four and six alternating arcs, respectively.
The unrestricted value also follows from the sharp inequality of
Croce and Henrot \cite[Theorem~1]{CH}. In fact one can first subtract
the orthogonal projection onto the first harmonics, apply their bound
to the resulting \(L^1\) norm, and use their \(\pi\)-periodic optimizer
for equality. Here we give a joint derivation by duality. The odd
constraint in our problem is antipodal, \(f(x+\pi)=-f(x)\).

\begin{proposition}\label{asy:circle}
For \(\mathbb F=\mathbb R\) and \(N=3\),
\[
 \mathfrak C^2=\frac4\pi-1,\qquad
 \mathfrak C_{\rm odd}^2=\frac{2\sqrt3}{\pi}-1 .
\]
Up to rotation, multiplication by a nonzero scalar and addition of
a first harmonic, all optimizers are given by
\[
 f_k(x)=\frac{\cos x}{\cos(\pi/(2k))}-1
 \quad\text{for } |x|\leq\pi/(2k),\qquad
 f_k(x+\pi/k)=-f_k(x),
\]
with \(k=2\) in the unrestricted problem and \(k=3\) in the odd problem.
\end{proposition}

\begin{proof}
Use probability measure on the circle and let \(f\) attain the
corresponding supremum, as in Theorem~\ref{asy:sharp}.
Subtract a best first harmonic in \(L^1\), which leaves both
\(\Phi\) and \(\mathcal E\) unchanged, and scale \(f\) so that
\(\mathcal E(f)=\Phi(f)=\int|f|\).
By \(L^1\) duality for the quotient by the first harmonics, there is
a real \(g\) with \(|g|\leq1\), orthogonal to \(\cos x,\sin x\), and
\(\int fg=\Phi(f)\). In particular \(g=\operatorname{sign} f\) off
the zero set. In the odd problem replace \(g\) by
\((g(x)-g(x+\pi))/2\). This preserves the stated properties.

The quotient \(\int vg/\sqrt{\mathcal E(v)}\) is bounded above by
\(\Phi(v)/\sqrt{\mathcal E(v)}\) and is maximal at \(v=f\).
Differentiation in mean-zero directions gives, with \(b=\int g\),
\begin{equation}\label{asy:ode}
 -f''-f=g-b .
\end{equation}
In the odd case testing against odd directions suffices, since the
even part pairs to zero on both sides. A mean-zero nonzero continuous
function takes both signs, so \(|b|<1\). Equation \eqref{asy:ode}
gives a Lipschitz first derivative and the first integral
\[
 (f')^2+f^2+2|f|-2bf=v_0^2 .
\]
Indeed its derivative vanishes almost everywhere, since \(f'=0\)
almost everywhere on the zero set. The constant is positive, so
each zero is simple and the absolute slope there is \(v_0\).

Starting from a zero with positive slope, the positive arc is
\(v_0\sin x+(1-b)(\cos x-1)\). Its length \(2\alpha\) satisfies
\(\tan\alpha=v_0/(1-b)\), with \(0<\alpha<\pi/2\).
Similarly each negative arc has length \(2\beta\) with
\(\tan\beta=v_0/(1+b)\) and \(0<\beta<\pi/2\).
Since \(b=(\alpha-\beta)/(\alpha+\beta)\), we have
\(\tan\alpha/\alpha=\tan\beta/\beta\). Strict increase of
\(\tan x/x\) gives \(\alpha=\beta\) and \(b=0\).
There are \(k\geq2\) positive arcs and as many negative ones,
so \(\alpha=\pi/(2k)\). The resulting solution is \(f_k\) up to
rotation. The condition \(f(x+\pi)=-f(x)\) requires \(k\) odd.

Conversely these functions are continuously differentiable, satisfy
\eqref{asy:ode} with \(g=\operatorname{sign}f_k\), and have mean
zero. Their sign functions annihilate the first harmonics by
\(2\pi/k\)-periodicity. Thus the square of the quotient is
\[
 \frac{\Phi(f_k)^2}{\mathcal E(f_k)}
 =\int|f_k|=\frac{2k}{\pi}\tan\frac{\pi}{2k}-1 .
\]
It decreases strictly in \(k\), giving the two asserted values.
\end{proof}

For affine point sets in the real plane this gives
\(Q_2=1/(8\mathfrak C^2)=\pi/(8(4-\pi))\), the coefficient in
Hall's conjecture proved by Cicalese and Leonardi
\cite[Theorem~4.6]{CL}. For planar Borel sets Abas
\cite[Theorem~3(1)]{Abas} obtained the same sharp leading term
for mean projections with a stronger remainder, in the normalization
\(e=M_1(E)^2-1\).

\begin{corollary}[The spherical double cap]\label{asy:spherical}
Let \(\sigma_2\) be uniform probability on the real sphere \(S^2\).
For a measurable \(U\subset S^2\) containing no orthogonal pair put
\[
 \eta=1-1/\sqrt2-\sigma_2(U),\qquad
 \mathcal D(U)=\inf_{e\in S^2}
 \sigma_2\big(U\triangle\{v:|v\cdot e|>1/\sqrt2\}\big).
\]
Then
\[
 \lim_{\varepsilon\downarrow0}
 \sup_{0<\eta\leq\varepsilon}\frac{\mathcal D(U)}{\sqrt\eta}
 =2^{1/4}\sqrt{\frac{2\sqrt3}{\pi}-1}.
\]
\end{corollary}

\begin{proof}
Pass to \(U\cup(-U)\), which is still independent and is the lift of
a projective family. The mass gain is at most \(\eta\), so the change
in \(\mathcal D\) is at most \(\eta\). Apply \eqref{asy:odd} with
\(a=1\), \(N=3\), and use \(\Gamma_1(1/2)=1/(2\sqrt2)\) and
Proposition~\ref{asy:circle}. The examples of \eqref{asy:recoverodd}
lift to independent antipodally symmetric sets, giving the lower bound.
\end{proof}

\subsection{The odd constant and bodies of constant width}

Let \(\mathbb F=\mathbb R\), \(n=N-1\) and \(r=n-1\) in this subsection.
All integrals on \(S^{n-1}\) use probability measure.
Consider the class of real \(g\) with \(|g|\leq1\), \(g(-u)=-g(u)\)
and vanishing first harmonics. Solve
\[
 -(\Delta_S/r+1)h=g
\]
in the odd class modulo first harmonics, where \(\Delta_S\) is the
spherical Laplacian. The eigenvalues of \(-\Delta_S\) in degree \(l\)
are \(l(l+n-2)\), by applying the polar Laplacian to homogeneous
harmonic polynomials. Thus the inverse on odd degrees \(l\geq3\)
is well defined. As in the proof of Proposition~\ref{asy:circle},
\(L^1\) duality gives
\begin{equation}\label{asy:duality}
 \mathfrak C_{\rm odd}^2
 =\sup_g\sup_f\frac{(\int fg)^2}{\mathcal E(f)}
 =\sup_g\int hg .
\end{equation}
Indeed one may take the odd part of any dual test function.
The inner supremum runs over the odd class in \eqref{asy:constant}
with weak gradient in \(L^2\). The second equality follows from
Cauchy--Schwarz in the energy inner product on the quotient, with
equality at \(f=h\) for \(g\ne0\). The last problem is Harrell's
quadratic problem associated with the Blaschke--Lebesgue inequality
\cite[Problem~2, equation~(11), p.~5]{Harrell}. In the notation of
that problem, at width two the centered sum of the principal radii
is \(rg\) and the reduced resolvent sends \(rg\) to \(-h\).

In the plane put \(p_0=1-h\). Then \(p_0(x)+p_0(x+\pi)=2\) and
\(p_0+p_0''=1+g\geq0\), so \(p_0\) is a support function of a convex
body of width two. Conversely every such support function gives an
admissible \(g\), since the two opposite nonnegative curvature measures
sum to \(2\dd x\). Its area is
\[
 \pi\int p_0(p_0+p_0'')=\pi\left(1-\int hg\right).
\]
For the criterion and the area formula see
Hynd \cite[Propositions~2.1 and 2.17, pp.~4 and 12]{Hynd}.
Thus the odd coefficient is equivalent to the minimum area
\(2(\pi-\sqrt3)\) for width two. The six alternating arcs of \(f_3\)
give three intervals of curvature radius two alternating with three
intervals of radius zero, the support function description of the
Reuleaux triangle.

In every real dimension the quadratic problem relaxes a geometric
problem for mean two-dimensional projection area. In fact, if \(p_0\)
is the support function of a body \(K_0\) of width two, then
\begin{equation}\label{asy:twoshadow}
 \frac1\pi\int_{\G_2(\mathbb R^n)} |P_V K_0|\dd V
 =1-\mathcal E(1-p_0).
\end{equation}
To see this, restrict \(p_0\) to each great circle \(V\cap S^{n-1}\).
It is the support function of the projection. The planar area formula
and integration by parts give the circle average of
\(p_0^2-(p_0')^2\) for the area divided by \(\pi\).
Choose a uniform oriented two-plane and then a uniform point \(u\)
on its unit circle. Conditional on \(u\), the oriented unit tangent
is uniform in the tangent sphere at \(u\). The average
of the squared derivative is therefore \(|\nabla_S p_0|^2/r\).
Now use \(\int p_0=1\) to get \eqref{asy:twoshadow}.
In dimensions \(n\geq3\), bounding the trace of the curvature matrix
loses the separate bounds on its eigenvalues. The loss forces a
strict gap at the level of the optimal values.

For the body \(K_0/2\) of width one, the spectral estimate
\(\mathcal E(1-p_0)\leq1/(3n+2)\) recovers Nishioka's volume
bound \(4\pi/33\) in dimension three
\cite[Lemma~1, Proposition~1 and Theorem~1]{gap:Nishioka}
and Wang's surface area bound \(11\pi^2/56\) in dimension four
\cite[Lemma~5.1 and (5.1)]{gap:Wang}, also given in normalized
form in \cite[(3.2)--(3.4)]{gap:WangFour} and sharpened in
\cite[Theorem~5.3]{gap:Wang}.
\begin{proposition}\label{asy:gap}
For \(n\geq3\) and every support function \(p_0\) of a body of constant
width two in \(\mathbb R^n\), one has
\begin{equation}\label{asy:gapformula}
 \mathcal E(1-p_0)\leq\frac1{3n+2}
 <\frac7{2\pi^3}\leq
 \frac{4(n-1)(n+4)}{\pi^3(n+1)^2}\leq\mathfrak C_{\rm odd}^2 .
\end{equation}
\end{proposition}

\begin{proof}
Averaging rotations against smooth approximate identities preserves
support functions and width. It gives convergence in \(H^1\), since
support functions on the sphere are Lipschitz. We may therefore
assume smoothness. Put \(h=1-p_0\), \(T=\nabla_S^2h+hI\) and
\(g=-(\Delta_S/r+1)h\). The matrix
\(I-T=\nabla_S^2p_0+p_0 I\) is positive semidefinite, being the
tangential Hessian of the convex homogeneous extension. At the
antipodal point we get \(I+T\geq0\) since \(h\) is odd.
Consequently \(\int|T|_{\rm HS}^2\leq r\) and \(|g|\leq1\).
On the unit \(r\)-sphere, integration by parts and commutation of
covariant derivatives give
\[
 \int|\nabla_S^2 h|^2=\int(\Delta_S h)^2-(r-1)\int|\nabla_S h|^2,
\]
since \(\operatorname{div}(\nabla_S^2 h)
=\nabla_S\Delta_S h+(r-1)\nabla_S h\). Expanding the square of
\(T\) and using its trace \(-rg\) yields
\[
 r\geq\int|T|_{\rm HS}^2
 =r^2\int g^2+r(r-1)\mathcal E(h).
\]
The first harmonics contribute zero to both terms. On the remaining
odd harmonics the smallest eigenvalue of \(-\Delta_S/r-1\) is
\(2(n+2)/r\), attained in degree three. Thus
\(\int g^2\geq 2(n+2)\mathcal E(h)/r\), proving the first bound.

For the relaxed problem test \eqref{asy:constant} with
\(f(u)=u_1u_2u_3\). This is a degree-three harmonic and its sign
annihilates the first harmonics by reflection in a coordinate.
Hence \(\Phi(f)=\int|f|\). The squared coordinates of a uniform
point have the Dirichlet law with all parameters \(1/2\), by
normalizing independent squared real Gaussians. Therefore
\[
 \int f^2=\frac1{n(n+2)(n+4)},\qquad
 \int|f|=\frac{\Gamma(n/2)}{\pi^{3/2}\Gamma((n+3)/2)} .
\]
Substituting these values and
\(\mathcal E(f)=2(n+2)\int f^2/r\) gives
\[
 \mathfrak C_{\rm odd}^2
 \geq\frac{n(n-1)(n+4)}{2\pi^3}
 \left(\frac{\Gamma(n/2)}{\Gamma((n+3)/2)}\right)^2
 \geq \frac{4(n-1)(n+4)}{\pi^3(n+1)^2}.
\]
The last inequality uses
\(\Gamma((n+1)/2)\leq\sqrt{n/2}\,\Gamma(n/2)\) by
Cauchy--Schwarz in the gamma integral. The remaining comparisons in
\eqref{asy:gapformula} follow from \((n-3)(n+13)\geq0\) and
\(1/11<7/(2\pi^3)\).
\end{proof}

\section{Sharp asymptotics for diameter and intrinsic volumes}\label{diam:section}

The two constants of Theorem~\ref{asy:sharp} distinguish two classical
extremal problems. A ball maximizes volume both at fixed diameter and at
fixed mean width. At fixed diameter an outward displacement in one direction
requires an inward displacement in the opposite direction. Near equality
this forces the first variation to be odd. Prescribing the mean width
leaves every mean-zero variation available. The same freedom persists
when comparing any two intrinsic volumes. We obtain the sharp asymptotic
coefficients for all these comparisons.

Let \(B\) be the unit ball in \(\R^n\), \(n\geq2\). For a measurable set
\(E\) of finite positive volume put
\[
 \delta_{\rm d}(E)=\frac{|B|}{|E|}-1,\qquad
 \alpha_{\rm d}(E)=\inf_{z\in\R^n}\frac{|E\symd(z+B)|}{|B|}.
\]
We use \(\delta_{\rm d}\) for sets of diameter two.
Maggi, Ponsiglione and Pratelli \cite[Theorem~1, (1.2)]{diam:MPP}
proved \(\alpha_{\rm d}\leq C(n)\sqrt{\delta_{\rm d}}\) with the optimal
exponent. They discuss the problem of optimal constants in
\cite[Remark~4]{diam:MPP}. We determine the coefficient in the limit
of small deficit. The global best constant is a separate question.

For a convex body \(K\) write
\[
 V_\ell(K)=\int_{\G_\ell(\R^n)}
      \frac{|P_L K|}{\kappa_\ell}\dd L,\qquad
 \delta_\ell(K)=\frac1{V_\ell(K)}-1,\qquad 1\leq\ell\leq n.
\]
Thus \(V_1\) is half the mean width, \(V_n=|K|/|B|\), and
\(V_{n-1}=P(K)/P(B)\) by Cauchy's projection formula.
For \(\ell<n\) this is the formula for \(M_{n-\ell}\) in
Corollary~\ref{asy:iso} applied without the volume constraint.
By Kubota's formula \(V_\ell\) is the \(\ell\)-th intrinsic volume
divided by its value on the unit ball. Equivalently, it is the mixed
volume of \(\ell\) copies of \(K\) and \(n-\ell\) copies of \(B\)
divided by \(\kappa_n\). Thus by Alexandrov--Fenchel the sequence
\(V_0=1,V_1,\ldots,V_n\) is log-concave. In particular the projection
radii \(V_\ell^{1/\ell}\) are nonincreasing in \(\ell\), as in
\cite[Corollary~1.2 and the discussion following it]{KPP}.

\begin{theorem}\label{diam:sharp}
Take \(\mathbb F=\R\) and \(N=n+1\) in \eqref{asy:constant}. Then
\begin{equation}\label{diam:formula}
 \lim_{\varepsilon\downarrow0}
 \sup_{\substack{\operatorname{diam}E=2\\0<\delta_{\rm d}(E)\leq\varepsilon}}
 \frac{\alpha_{\rm d}(E)}{\sqrt{\delta_{\rm d}(E)}}
 =\sqrt{\frac{2n}{n-1}}\,\mathfrak C_{\rm odd}.
\end{equation}
In the plane the value is \(2\sqrt{2\sqrt3/\pi-1}\).

For convex bodies \(K\) and \(1\leq i<\ell\leq n\),
\begin{align}
 \lim_{\varepsilon\downarrow0}
 \sup_{\substack{\operatorname{diam}K=2\\0<\delta_\ell(K)\leq\varepsilon}}
 \frac{\alpha_{\rm d}(K)}{\sqrt{\delta_\ell(K)}}
 &=n\sqrt{\frac{2}{\ell(\ell-1)}}\,\mathfrak C_{\rm odd},
 \label{diam:projection}\\
 \lim_{\varepsilon\downarrow0}
 \sup_{\substack{V_i(K)=1\\0<\delta_\ell(K)\leq\varepsilon}}
 \frac{\alpha_{\rm d}(K)}{\sqrt{\delta_\ell(K)}}
 &=n\sqrt{\frac{2}{\ell(\ell-i)}}\,\mathfrak C .
 \label{diam:intrinsicformula}
\end{align}
All limits are unchanged upon restricting to smooth strictly convex
bodies. In both diameter statements we may also require constant width two.
The usual equal-volume Fraenkel asymmetry gives the same limits.
\end{theorem}

The comparison ball in \eqref{diam:formula} has the same diameter as
\(E\). Replacing it by a ball of volume \(|E|\) changes any symmetric
difference by at most \(|B|-|E|\), using concentric balls. Changing the
denominator to \(|E|\) multiplies the asymmetry by \(1+\delta_{\rm d}\).
For the other normalizations we verify the corresponding estimate below.
In \eqref{diam:intrinsicformula} the case \(i=1\) fixes mean width
two, giving Urysohn's inequality when \(\ell=n\). Comparing with
\eqref{diam:projection}, the restriction on diameter strictly improves
every one of these mean-width coefficients by
Proposition~\ref{asy:separation}. The restriction \(\ell\geq2\)
is essential for rigidity at fixed diameter, since every body of
constant width two has \(V_1=1\).

\begin{proof}
Spherical integrals use probability measure \(\sigma\) on \(S^{n-1}\).
Recall that for mean-zero functions
\[
 (n-1)\mathcal E(f)=\int|\nabla_S f|^2-(n-1)\int f^2,\qquad
 \Phi(f)=\inf_{v\in\R^n}\int|f(u)-v\cdot u|.
\]

\emph{Reduction to convex bodies.}
In \eqref{diam:formula} take a sequence with
\(s=\sqrt{\delta_{\rm d}(E)}\downarrow0\). Its closed convex hull
\(K\) has diameter two. Taking \(\ell=n\), the isodiametric inequality gives
\begin{equation}\label{diam:hull}
 0\leq\gamma=1-V_\ell(K)\leq\frac{s^2}{1+s^2},\qquad
 \frac{|K\setminus E|}{|B|}=\frac{s^2}{1+s^2}-\gamma .
\end{equation}
Thus passage to \(K\) changes the asymmetry by \(O(s^2)\).
In \eqref{diam:projection} and \eqref{diam:intrinsicformula} start
with \(K\) itself and \(s=\sqrt{\delta_\ell(K)}\downarrow0\), so
\(\gamma=1-V_\ell(K)=s^2/(1+s^2)\). Use \(i=1\) in both diameter
problems. Thus \(V_i(K)\leq1\) in every case.

\emph{Compactness from two-dimensional projections.}
Translate \(K\) so its support function \(p_K(u)=\max_{x\in K}x\cdot u\)
has zero first harmonics. Put \(a_0=\int p_K=V_1(K)\).
At diameter two, \(a_0\leq1\). When \(V_i(K)=1\), log-concavity at
\(i\) between \(1\) and \(\ell\) gives
\[
 1\leq a_0\leq(1+s^2)^{(i-1)/(\ell-i)} .
\]
The calculation of \eqref{asy:twoshadow} before imposing constant width
gives
\begin{equation}\label{diam:area}
 V_2(K)=\int p_K^2-\frac1{n-1}\int|\nabla_S p_K|^2
       =a_0^2-\mathcal E(p_K-a_0).
\end{equation}
Indeed for smooth support functions with positive curvature matrix
the projected area divided by \(\pi\) is the circle average of
\(p_K^2-(p_K')^2\), by the boundary parametrization
\(p_K u+p_K'u'\) and the area integral. Average over the circles.
The general formula follows by smoothing \(p_K\) over rotations and
adding a vanishing positive constant. This gives convergence uniformly
and in \(H^1\), and the projected areas converge by Hausdorff continuity.

Since \(V_2(K)\geq V_\ell(K)^{2/\ell}=1-O(s^2)\) and the first
eigenvalue of \(-\Delta_S\) beyond constants and linear functions is
\(2n\), \eqref{diam:area} yields
\[
 1-a_0=O(s^2),\qquad
 \|\phi\|_{H^1}=O(s),\qquad \phi=p_K-1 .
\]
Also \(\eta=\|\phi\|_\infty\to0\). In fact the mean width is at least
\(\operatorname{diam}(K)\int|u_1|\), by projecting a diameter segment.
Before removing the first harmonics we may put a point of \(K\) at
zero, which gives uniformly bounded and uniformly Lipschitz support
functions. The centering translations are then bounded as well.

Pass to a subsequence on which \(\gamma/s^2\) converges and
\(\phi/s\) converges weakly in \(H^1\) and strongly in \(L^2\) to \(f\).
The limit has mean zero and vanishing first harmonics. At diameter two
we have \(\phi(u)+\phi(-u)\leq0\), so \(f(u)+f(-u)\leq0\) almost
everywhere, with equality by integration.

\emph{The common radial variation.}
For a subspace \(L\) and \(u\in S(L)=S^{n-1}\cap L\), let \(r_L(u)\)
be the radius of \(P_L K\) in direction \(u\). For small \(s\),
\[
 r_L(u)=\min_{\substack{w\in S(L)\\u\cdot w>0}}
              \frac{p_K(w)}{u\cdot w}.
\]
Any minimizing \(w\) satisfies \(u\cdot w\geq(1-\eta)/(1+\eta)\)
by comparison with \(u\). At a differentiability point \(u\) of \(p_K\),
a support point is \(p_K(u)u+\nabla_S p_K(u)\), by differentiating
the supporting inequality. Taking its scalar product with \(w\) gives
\[
 0\leq p_K(u)-r_L(u)\leq C\sqrt\eta\,|\nabla_S p_K(u)|.
\]
This estimate also holds for \(L=\R^n\). Let \(\langle\cdot\rangle\)
denote the invariant probability average over flags
\(u\in S(H)\), \(H\subset L\), with \(\dim H=i\) and \(\dim L=\ell\).
The marginal of \(u\) is \(\sigma\). Thus for \(W=H,L,\R^n\),
the functions \(\psi_W=r_W-1\) satisfy \(\psi_W/s\to f(u)\) strongly
in \(L^2\) of the flag measure. For \(q=\dim W\), expanding
\(V_q(K)=\langle r_W^q\rangle\) and using \(|\psi_W|\leq\eta\) gives
\begin{equation}\label{diam:vol}
 \frac{V_q(K)-1}{q}
   =\langle\psi_W\rangle+\frac{q-1}{2}s^2\int f^2+o(s^2).
\end{equation}

\emph{The second-order cost.}
Since \(P_H P_L K=P_H K\), a point on the boundary of \(P_L K\)
may be moved tangentially before projecting onto \(H\).
For a smooth tangent field \(X\) on \(S^{n-1}\) set
\[
 Y=P_{L\ominus H}X(u),\qquad
 U_s=\exp\big(s(Yu^\top-uY^\top)\big),\qquad
 \Theta_s(u,H,L)=(U_su,U_sH,L).
\]
The vector \(U_su\) lies in \(L\) and projects onto
\(\cos(s|Y|)u\) in \(H\). Hence
\[
 r_L(U_su)\cos(s|Y|)\leq r_H(u),\qquad
 \psi_L\circ\Theta_s-\psi_H
       \leq \tfrac12s^2|Y|^2+o_X(s^2)
\]
uniformly since \(\eta\to0\). The maps \(\Theta_s\) are
diffeomorphisms for small \(s\), being smooth perturbations of the
identity on the compact flag manifold. Write \(Z=\partial_s\Theta_s|_{s=0}\).
The inverse Jacobian for the invariant measure is
\(1-s\operatorname{div}Z+O_X(s^2)\). Changing variables and using
\(\psi_L/s\to f\) gives
\begin{align*}
 \liminf\frac{\langle\psi_H-\psi_L\rangle}{s^2}
 &\geq-\langle f\operatorname{div}Z\rangle-\tfrac12\langle|Y|^2\rangle\\
 &=\frac{\ell-i}{n-1}
       \left(\int\nabla_S f\cdot X-\frac12\int|X|^2\right).
\end{align*}
For the equality, first take smooth \(f\) and integrate by parts on
the flag manifold. The \(u\)-component of \(Z\) is \(Y\), and
conditionally on \(u\) the projection onto \(L\ominus H\) averages
to \((\ell-i)/(n-1)\) times the identity on \(u^\perp\).
Approximation in \(H^1(S^{n-1})\) gives the identity for the limit \(f\).
Now take smooth fields converging to \(\nabla_S f\) in \(L^2\).
By \eqref{diam:vol} and \(V_i(K)\leq1\),
\[
 \langle\psi_H-\psi_L\rangle
 \leq\frac{\gamma}{\ell}+\frac{\ell-i}{2}s^2\int f^2+o(s^2).
\]
It follows that
\begin{equation}\label{diam:cost}
 1\geq\lim\frac{\gamma}{s^2}
   \geq\frac{\ell(\ell-i)}2\mathcal E(f).
\end{equation}

\emph{Optimization of the center.}
The symmetric difference of \(K\) and \(B\) has relative volume \(O(s)\)
by the full radial estimate. Any competing translation has length
\(O(s)\), since two unit balls at separation \(t\) have relative
symmetric difference at least \(c_n\min(t,1)\) by slicing parallel to
their line of centers. For bounded \(v\), the radius of \(sv+B\) in
direction \(u\) is \(r_v(u)=1+s v\cdot u+O(s^2)\), uniformly. Thus
\[
 \frac{|K\symd(sv+B)|}{s|B|}
 =\frac1s\int|r_{\R^n}^n-r_v^n|
 = n\int|f(u)-v\cdot u|+o(1)
\]
uniformly on bounded sets of \(v\). Taking the infimum gives
\(\alpha_{\rm d}(K)/s\to n\Phi(f)\). The same conclusion holds for
equal-volume asymmetry, since \eqref{diam:vol} with \(q=n\) gives
\(V_n(K)=1+o(s)\) by \(\int f=0\). Apply \eqref{diam:cost} and the
definition of \(\mathfrak C\), using \(\mathfrak C_{\rm odd}\) for
the two diameter problems. Together with \eqref{diam:hull} this
proves all the upper bounds.

\emph{Recovery by smooth support functions.}
Take a smooth mean-zero \(f\) outside the linear functions, requiring
oddness in the diameter problem. For small \(s>0\) let \(K_s\) have
support function \(h=1+s f\). For completeness, intersect the half-spaces
\(x\cdot u\leq h(u)\). The point \(x(u)=h(u)u+\nabla_S h(u)\) belongs
to the intersection because for every \(w\in S^{n-1}\)
\[
 h(w)-x(u)\cdot w=1-u\cdot w+O_f(s|w-u|^2)\geq0
\]
by Taylor's formula. Equality holds only at \(w=u\). Every support
point with normal \(u\) equals \(x(u)\) by differentiating the
supporting inequality at \(u\). Since \(\nabla_S^2 h+hI\) is positive
definite, this parametrizes a smooth strictly convex boundary.
The mean width is two, and for odd \(f\) the width in every direction
is two, hence so is the diameter.

The radial function of the projection onto \(L\) is
\[
 r_{s,L}(u)=1+s f(u)-\frac{s^2}{2}|P_L\nabla_S f(u)|^2+O_f(s^3).
\]
Indeed, set \(w=(u+z)/\sqrt{1+|z|^2}\) with \(z\in L\cap u^\perp\)
in the radial minimum. Comparison with \(z=0\) first gives
\(|z|=O_f(s^{1/2})\), and then \(|z|=O_f(s)\) by the Lipschitz bound
for \(f\). The terms depending on \(z\) through second order are
\(s\nabla_S f(u)\cdot z+|z|^2/2\), giving the claimed formula uniformly
in \(L,u\). For \(q=\dim L\), the conditional mean of
\(|P_L\nabla_S f(u)|^2\) at \(u\) is
\((q-1)|\nabla_S f(u)|^2/(n-1)\). Averaging the \(q\)-th power
and using the translation calculation gives
\[
 V_q(K_s)=1-\frac{q(q-1)}2s^2\mathcal E(f)+O_f(s^3),
 \qquad \alpha_{\rm d}(K_s)=ns\Phi(f)+O_f(s^2).
\]
For \eqref{diam:intrinsicformula} dilate by
\(V_i(K_s)^{-1/i}=1+O_f(s^2)\). The first-order distance is
unchanged, and the new deficit is
\[
 \frac{V_i(K_s)^{\ell/i}}{V_\ell(K_s)}-1
 =\frac{\ell(\ell-i)}2 s^2\mathcal E(f)+O_f(s^3).
\]
In both diameter problems the same expression with \(i=1\) applies
without dilation since \(V_1(K_s)=1\).
Taking the supremum over \(f\) proves the reverse inequalities.
Proposition~\ref{asy:circle} gives the planar value in \eqref{diam:formula}.
\end{proof}

For sequences attaining the coefficients, \eqref{diam:cost} is an
equality throughout. In particular, in \eqref{diam:formula} passage
to the convex hull costs \(o(\delta_{\rm d})|B|\) in volume. Each limiting
profile above maximizes the corresponding quotient. In the plane the
centering removes the first harmonics, so Proposition~\ref{asy:circle}
leaves precisely the six alternating arcs at fixed diameter and the
four alternating arcs at fixed mean width, up to rotation and scaling.

For the scale-invariant formulation let \(\alpha_{\rm F}(K)\) denote
the infimum of \(|K\symd(z+B_K)|/|K|\) over \(z\in\R^n\), where
\(B_K\) is the centered ball of volume \(|K|\). Put
\(D_{i,\ell}=V_i(K)V_\ell(K)^{-i/\ell}-1\).
Scaling to \(V_i=1\) gives \(D_{i,\ell}=(1+\delta_\ell)^{i/\ell}-1\).
Consequently \eqref{diam:intrinsicformula} is equivalent to
\begin{equation}\label{diam:fraenkel}
 \liminf_{\alpha_{\rm F}(K)\to0^+}
 \frac{D_{i,\ell}}{\alpha_{\rm F}(K)^2}
 =\frac{i(\ell-i)}{2n^2\mathfrak C^2}.
\end{equation}
Indeed a bounded quotient forces \(D_{i,\ell}\to0\). Equality
\(D_{i,\ell}=0\) forces \(V_1=V_2=1\) after scaling by the same
log-concavity argument, hence a ball by \eqref{diam:area}.
The smooth examples above attain the lower limit along a diagonal sequence.

\subsection{A comparison with the nearly spherical inequality}\label{vw:section}

The normalization in \eqref{diam:fraenkel} allows a direct check of the
numerical coefficient in VanBlargan and Wang
\cite[Theorem~1.3, (19) and (139)]{vw:VW}. We use the numbering and
statements of the cited arXiv versions. The same coefficient appears in
\cite[Theorem~1.4, (1.20)]{vw:flow} and \cite[(1.15)]{vw:space}.
Write \(p=n-1\) for the dimension of the sphere, denoted by \(n\)
in \cite{vw:VW}. For
\(0\leq j<k\leq p-1\) put \(i=p-k\) and \(\ell=p-j\).
By \cite[(11), (15) and (17)]{vw:VW}, their curvature integrals satisfy
\(I_k(K)/I_k(B)=V_i(K)\) and \(I_j(K)/I_j(B)=V_\ell(K)\).
Thus their deficit is \(D_{i,\ell}\) and their asymmetry is
\(\alpha_{\rm F}\).

For every \(n\geq6\) and every such pair \(j,k\), the coefficient
in \cite[(19)]{vw:VW} is too large. To see this, take
\[
 f(u)=u_1^2+u_2^2-u_3^2-u_4^2.
\]
This is an even spherical harmonic of degree two. Write
\(T=\sum_{a=1}^4 u_a^2\). The ratio \((u_1^2+u_2^2)/T\)
is uniform on \([0,1]\) independently of \(T\), and \(T\) has the
beta law with parameters \(2,(n-4)/2\).
Consequently, with probability measure on the sphere,
\[
 \Phi(f)=\int|f|=\frac2n,\qquad
 \int f^2=\frac8{n(n+2)},\qquad
 \mathcal E(f)=\frac{8(n+1)}{n(n+2)(n-1)} .
\]
The first equality follows by pairing \(u\) with \(-u\) in the
translation infimum. Start with the support function \(1+s f\)
and dilate the corresponding body to have \(V_\ell=1\).
The resulting \(K_s\) is centrally symmetric with centroid zero.
Its radial function tends to one in \(C^3\), since the map
\(u\mapsto x(u)/|x(u)|\) in the recovery argument is a smooth
perturbation of the identity. In particular the regularity and
normalization assumptions of \cite[Theorem~1.3]{vw:VW} hold.

The preceding expansions give \(\alpha_{\rm F}(K_s)=2s+O(s^2)\)
and \(D_{i,\ell}(K_s)=i(\ell-i)s^2\mathcal E(f)/2+O(s^3)\).
Hence
\begin{equation}\label{vw:example}
 \lim_{s\downarrow0}\frac{D_{i,\ell}(K_s)}{\alpha_{\rm F}(K_s)^2}
 =\frac{i(\ell-i)(n+1)}{n(n+2)(n-1)}
 <\frac{(n-1)i(\ell-i)}{4n^2},
\end{equation}
where the last expression is the coefficient in \cite[(19)]{vw:VW}.
The strict inequality reduces to \(n^3-4n^2-7n+2>0\) for \(n\geq6\).
In the passage between the first two lines of \cite[(135)]{vw:VW},
the spherical Poincar\'e factor for the \(L^2\) norm should be
\(1/\sqrt p\). The factor \(1/p\) applies to the squared norm,
since the first positive eigenvalue on \(S^p\) is \(p\).
Formula \eqref{diam:fraenkel} gives the optimal asymptotic
coefficient, including for the nearly spherical class. The smooth
examples there can be centered at their centroids and dilated to
\(V_\ell=1\) while preserving the quotient and convergence to the ball
in \(C^3\).

\section{The asymptotic isodiametric constant in spaces of constant curvature}\label{space:section}

The same odd quotient controls the volume distance to a ball on the
sphere and in hyperbolic space. On the sphere we allow every diameter
strictly below the antipodal distance. For large diameters, passage to
the geodesic convex hull can violate the diameter constraint. We fill
in radial segments about a suitable center and obtain compactness
directly from the diameter constraint on the endpoints.

Let \(M_\kappa^n\) be the complete simply connected space of constant
sectional curvature \(\kappa\), with \(n\geq2\). We take the comparison
radius to be one, so \(\kappa<\pi^2/4\). A radius \(R\) in curvature
\(K\) reduces to this convention by dividing lengths by \(R\) and
taking \(\kappa=KR^2\). Put
\[
 S_\kappa(r)=
 \begin{cases}
  \sin(\sqrt{\kappa}\,r)/\sqrt{\kappa},&\kappa>0,\\
  r,&\kappa=0,\\
  \sinh(\sqrt{-\kappa}\,r)/\sqrt{-\kappa},&\kappa<0,
 \end{cases}
 \qquad C_\kappa(r)=S_\kappa'(r).
\]
Write \(V_\kappa\) for the volume of a unit ball \(B(z,1)\), and set
\[
 J_\kappa=\frac{S_\kappa(1)^{n-1}}{\int_0^1 S_\kappa(t)^{n-1}\dd t},
 \qquad \tau_\kappa=\frac{S_\kappa(1)}{C_\kappa(1)} .
\]
Thus \(J_\kappa\) is the ratio of boundary area to volume. For a
measurable set \(E\) of positive volume and diameter at most two, put
\[
 \delta_\kappa(E)=\frac{V_\kappa}{|E|}-1,\qquad
 \alpha_\kappa(E)=\inf_{z\in M_\kappa^n}
        \frac{|E\symd B(z,1)|}{V_\kappa}.
\]

B\"or\"oczky and Sagmeister \cite[Theorems~1.2 and 1.3]{space:BS}
proved the isodiametric inequality and gave stability estimates by
concentric balls for the convex hull, with a spherical diameter bound
below \(\pi/2\) on the unit sphere for the latter result.
Tolmachev \cite[Theorem~1]{space:Tol} determined the leading
coefficient for the error in the two enclosing radii on the unit
two-sphere in that range. Here the error is the volume of the
symmetric difference of the original set with a ball.

\begin{theorem}\label{space:sharp}
Use \(\mathbb F=\R\) and \(N=n+1\) in \eqref{asy:constant}.
Uniformly for \(\kappa\) in compact subsets of \((-\infty,\pi^2/4)\),
\begin{equation}\label{space:formula}
 \lim_{\varepsilon\downarrow0}
 \sup_{\substack{\operatorname{diam} E\leq2\\
           0<\delta_\kappa(E)\leq\varepsilon}}
 \frac{\alpha_\kappa(E)}{\sqrt{\delta_\kappa(E)}}
 =\sqrt{\frac{2J_\kappa\tau_\kappa}{n-1}}\,
       \mathfrak C_{\rm odd}.
\end{equation}
The limit is unchanged upon restriction to smooth strictly convex
bodies of diameter exactly two that are maximal under inclusion
among sets of diameter at most two.
\end{theorem}

For \(\kappa=0\) the factor multiplying \(\mathfrak C_{\rm odd}\)
is \(\sqrt{2n/(n-1)}\). For \(n=2\),
\(J_\kappa\tau_\kappa=1+1/C_\kappa(1)\).
Thus on the unit sphere and in the hyperbolic plane of curvature
\(-1\), respectively, the coefficients for radius \(R\) are
\[
 \sqrt{2(1+1/\cos R)\left(\frac{2\sqrt3}{\pi}-1\right)},\qquad
 \sqrt{2(1+1/\cosh R)\left(\frac{2\sqrt3}{\pi}-1\right)}
\]
by Proposition~\ref{asy:circle}. Replacing the unit ball by a ball of
volume \(|E|\) changes the normalized distance by at most
\((V_\kappa-|E|)/V_\kappa\), hence preserves the leading term.

\begin{proof}
We use probability measure \(\sigma\) on the sphere of directions
\(S^{n-1}\). Write \(d_S\) for its geodesic distance. Consider a
sequence with \(\delta=\delta_\kappa(E)\to0^+\) and
\(\kappa\to\kappa_*<\pi^2/4\). We often suppress the index \(\kappa\)
and write \(J,\tau,S,C\) for the corresponding quantities. A star
subscript denotes evaluation at \(\kappa_*\).

\emph{Center and radial enlargement.}
After passing to a subsequence and choosing origins, the closures
\(\overline E\) converge in Hausdorff distance to a closed unit ball.
Indeed, take polar coordinates at a point of each set. The closed
coordinate ball of radius two is compact and lies within the
injectivity radius. Its distance functions converge uniformly by
the cosine law, and the volume densities relative to Euclidean
normal coordinates are \((S(r)/r)^{n-1}\), converging uniformly
including at zero. A Hausdorff limit has diameter at most two
and volume at least \(V_{\kappa_*}\), by comparison with arbitrarily
small neighborhoods of the limit. The compact equality case in
\cite[Theorem~1.2 and Section~4]{space:BS} identifies the limit.
The indicators of \(E\) also converge in measure to that of this ball
by the volumes and the null boundary.

We choose centers \(o\) converging to the limiting center so that,
in polar coordinates \((r,u)\) about \(o\),
\begin{equation}\label{space:center}
 \int_E S(r)u\dd V=0 .
\end{equation}
Indeed the standard ambient coordinates of a point are
\((C(r),S(r)u)\) with quadratic form \(x_0^2+\kappa|x'|^2\).
At zero curvature use \((1,ru)\). Isometries act linearly in these
coordinates. The average of the position vectors over \(E\) tends
to a positive multiple of the position vector of the limiting center
by symmetry and \(C_*(1)>0\). Normalizing this average by the positive
square root of its quadratic form therefore gives a point \(o\)
with the desired convergence. In coordinates based at \(o\) the
average has zero spatial part, proving \eqref{space:center}.

Take \(\eta\to0^+\) such that \(\overline E\subset B(o,1+\eta)\).
On each ray take the maximum of \(1-\eta\) and the radii of all points
of \(\overline E\) on that ray. This defines an upper semicontinuous
function \(r(u)=1+\psi(u)\) with \(|\psi|\leq\eta\).
Fill the segments from \(o\) to these endpoints to obtain a compact
set \(F\) containing \(E\). Endpoint distances are at most two by the
diameter assumption or the triangle inequality. The same holds on
the whole segments. Indeed for fixed position on one ray the maximum
distance on the other is attained at an endpoint. In nonpositive
curvature this follows from convexity of distance. In positive
curvature the cosine of the scaled distance has the form
\(a\cos t+b\sin t\) with \(a>0\) and \(0\leq t<\pi/2\), since both
scaled radii are below \(\pi/2\). Its minimum occurs at an endpoint.
Applying the observation to both rays proves the claim. Consequently
\begin{equation}\label{space:mass}
 0\leq\gamma=1-|F|/V_\kappa\leq\delta/(1+\delta),\qquad
 |F\setminus E|/V_\kappa\leq\delta .
\end{equation}

\emph{Compactness from opposite rays.}
Put \(s^2=\delta+\int\psi^2\). Expanding the radial volume integral
and using \eqref{space:center} on \(F\) with an error \(O(\delta)\)
gives
\begin{equation}\label{space:volume}
 \gamma=-J\left(\int\psi+\frac{n-1}{2\tau}\int\psi^2\right)+o(s^2),
 \qquad \left|\int u\psi(u)\dd\sigma(u)\right|=O(s^2).
\end{equation}
Indeed the radial volume density is proportional to \(S(r)^{n-1}\)
and the density for the vector moment has one extra factor \(S(r)\).

Let \(D(a,b,\theta)\) be the distance between points at radii \(a,b\)
in directions \(u,-v\), where \(\theta=d_S(u,v)\). For \(a,b\) near
one and small \(\theta\), the cosine law gives
\begin{equation}\label{space:cos}
 D(a,b,\theta)
 =a+b-\frac{S(a)S(b)}{2S(a+b)}\,\theta^2+O(\theta^4).
\end{equation}
For \(\kappa\ne0\) use
\(C(D)=C(a+b)+\kappa S(a)S(b)(1-\cos\theta)\).
The expansion is uniform across zero curvature by applying Taylor's
formula to \((1-C(t))/\kappa\), with value \(t^2/2\) at \(\kappa=0\)
and derivative \(S(t)\) bounded away from zero near \(t=2\).
The coefficient of \(\theta^2\) in the distance loss at \(a=b=1\)
is \(\tau/4\).

In particular,
\[
 g(v)=-\psi(v)-\psi(-v)\geq0,\qquad
 \psi(u)+\psi(-v)\leq A\,d_S(u,v)^2
\]
with a fixed \(A>0\), enlarging \(A\) away from the diagonal.
By \eqref{space:volume}, \(\int g=O(s^2)\).
The radial function can have jumps. Consider instead
\[
 q(v)=\max_{u\in S^{n-1}}\big\{\psi(u)-2A\,d_S(u,v)^2\big\}.
\]
For every maximizing \(u\) we have
\[
 0\leq q(v)-\psi(v)\leq g(v)-A\,d_S(u,v)^2 .
\]
The function \(q\) is Lipschitz as a maximum of uniformly Lipschitz
functions. At points of differentiability its derivative equals that
of the maximizing term, which touches it from below and is smooth
there since \(d_S(u,v)^2\leq g(v)/A=o(1)\). Thus
\[
 |\nabla_S q|^2\leq16A g,\qquad
 \|q-\psi\|_2^2\leq\|g\|_\infty\int g=o(s^2).
\]
It follows that \(q/s\) is bounded in \(H^1(S^{n-1})\).
By compactness, along a subsequence \(\psi/s\to f\) strongly in
\(L^2\) for some \(f\in H^1\). This function is odd since
\(\|g\|_1/s\to0\), and \(\int u f=0\) by \eqref{space:volume}.

\emph{The second-order cost.}
Pass to a further subsequence so that \(\gamma/s^2\) converges.
For a smooth tangent field \(X\) let \(T_su=\exp_u(sX(u))\) on the
sphere of directions. This is a diffeomorphism for small \(s\).
Testing the diameter with directions \(u,-T_su\) in
\eqref{space:cos} yields, uniformly in \(u\),
\[
 \psi(u)+\psi(-T_su)\leq s^2\tau |X(u)|^2/4+o_X(s^2).
\]
The inverse Jacobian of \(T_s\) is
\(1-s\operatorname{div}_S X+O_X(s^2)\). Hence
\begin{align*}
 \int \psi(-T_su)\dd\sigma(u)
 &=\int\psi-s\int\psi(-u)\operatorname{div}_S X(u)\dd\sigma(u)+O_X(s^3)\\
 &=\int\psi-s^2\int\nabla_S f\cdot X+o_X(s^2)
\end{align*}
by oddness and integration by parts. The limit of \(\int\psi/s^2\)
exists by \eqref{space:volume}. Taking the supremum over smooth
fields, dense in the tangent \(L^2\) space, gives
\[
 \lim\frac{-2\int\psi}{s^2}
 \geq\sup_X\left\{-\int\nabla_S f\cdot X
                    -\frac{\tau_*}{4}\int|X|^2\right\}
 =\frac1{\tau_*}\int|\nabla_S f|^2 .
\]
Combining with \eqref{space:volume} shows that
\begin{equation}\label{space:cost}
 1-\int f^2=\lim\frac{\delta}{s^2}
 \geq\lim\frac{\gamma}{s^2}
 \geq\frac{J_*(n-1)}{2\tau_*}\mathcal E(f).
\end{equation}
In particular \(\lim\delta/s^2>0\). Otherwise \(f\) has norm one
and zero energy, which contradicts its orthogonality to the first
harmonics.

\emph{Choice of the comparison ball.}
For a center \(\exp_o(sv)\) with bounded \(v\in T_oM_\kappa^n\), the
unit ball has radial function
\(1+s v\cdot u+O(s^2)\), uniformly by the cosine law or first
variation of distance. Only centers of this form need be considered.
Indeed \(|F\symd B(o,1)|/V_\kappa=O(s)\) by the definition of \(s\).
Two unit balls at small center distance \(t\) have relative symmetric
difference \(J t\int|u_1|\dd\sigma+O(t^2)\) by the same expansion.
At distances bounded away from zero it is bounded below by a positive
constant, by compactness for \(t\leq2\) and disjoint interiors for
\(t\geq2\). Distinct centers give distinct balls, for example by the
normalized ambient average used in \eqref{space:center}.

Integrating between radial graphs, using \(\psi/s\to f\) in \(L^2\)
and \eqref{space:mass}, we obtain uniformly for bounded \(v\)
\[
 \frac{|E\symd B(\exp_o(sv),1)|}{sV_\kappa}
 =J_*\int|f(u)-v\cdot u|\dd\sigma(u)+o(1).
\]
Thus \(\alpha_\kappa(E)/s\to J_*\Phi(f)\). Dividing by
\(\sqrt{\lim\delta/s^2}\) and using \eqref{space:cost} proves the
upper bound in \eqref{space:formula}.

\emph{Smooth maximal examples.}
Tolmachev \cite[Section~4]{space:Tol} prescribes a curve of normals
on the two-sphere and pairs opposite points along diameter segments.
We use a version in every dimension and curvature, including spherical
diameters beyond a right angle. Fix a smooth odd \(f\) outside the
first harmonics. With \(s>0\) now a free parameter put
\[
 w=s(f(u)u+\nabla_S f(u)),\qquad
 m=\frac{(1,w)}{\sqrt{1+\kappa |w|^2}},\qquad
 v=\frac{(-\kappa s f(u),u)}{\sqrt{1+\kappa s^2 f(u)^2}} .
\]
In the ambient coordinates above, \(m\) belongs to \(M_\kappa^n\)
and \(v\) is a unit tangent vector at \(m\). For \(\kappa\ne0\)
this follows using the bilinear form
\(x_0y_0/\kappa+x'\cdot y'\) and \(w\cdot u=s f(u)\).
At zero curvature \(m\) is the point \(w\) and \(v\) the vector \(u\).
Write \(S_1=S(1)\), \(C_1=C(1)\). Since \(m\) is even and \(v\) odd,
\[
 x_s(u)=C_1m+S_1v,\qquad x_s(-u)=C_1m-S_1v
\]
are the two points at parameters \(1,-1\) on the unit speed geodesic
\(C(t)m+S(t)v\). The segment between them is minimizing and has
length two. Also \(u\cdot\dd w=0\), by differentiating \(w\cdot u=s f(u)\).
Hence \(\dd m\) is orthogonal to \(v\). Differentiating the inner
products of \(m,v\) shows that \(\dd m,\dd v\) are both orthogonal
to their span. Thus the geodesic is normal to the surface at both
ends. In the Euclidean case this follows directly from
\(u\cdot\dd w=u\cdot\dd u=0\).

The central projection \((x_0,x')\mapsto x'/x_0\) takes geodesic
segments in this chart to straight segments. The projected surface is
a smooth perturbation of the sphere of radius \(\tau\). Its direction
map is a diffeomorphism and the square of its gauge has positive
definite Hessian off zero by homogeneity and \(C^2\) convergence.
It therefore bounds a smooth strictly convex body, whose inverse
image we denote by \(F_s\).

For fixed \(u\), the function \(z\mapsto d(x_s(u),x_s(-z))\) has
a critical point at \(z=u\) by normality. At \(s=0\) this is its
unique maximum, with Hessian \(-(\tau/2)I\) by \eqref{space:cos}.
The Hessian stays negative definite in a fixed geodesically convex
neighborhood of \(u\) for small \(s\), and outside it there is a
strict gap by compactness. These assertions are uniform in \(u\)
and on the stated compact curvature ranges. Thus all boundary
distances are at most two, and the radial segment argument above
gives \(\operatorname{diam}F_s=2\).

In fact \(F_s\) is maximal. For a point outside \(F_s\) choose a
nearest point \(x_s(u)\), at distance \(t>0\). The minimizing
geodesic leaves \(x_s(u)\) along the outward normal, extending the
diameter from \(x_s(-u)\). On a sphere \(t\) is below the antipodal
distance, since an antipode could not minimize distance to a body
with interior. If \(t+2\) exceeds that distance, the antipode of
the exterior point lies on the diameter segment in \(F_s\).
In every other case the exterior point is at distance \(t+2\)
from \(x_s(-u)\). Thus adjoining the point increases the diameter.

Finally write \(x_s(u)=(C(r),S(r)\omega)\) in polar coordinates.
Its spatial component is
\[
 S(r)\omega=S_1u+C_1w-\tfrac12\kappa S_1s^2 f(u)^2u+O_f(s^3).
\]
Taking its norm and using \(S'(1)=C_1\), \(S''(1)=-\kappa S_1\)
gives
\[
 r=1+s f(u)+\frac{s^2}{2\tau}|\nabla_S f(u)|^2+O_f(s^3),
 \qquad \omega=u+\frac{s}{\tau}\nabla_S f(u)+O_f(s^2).
\]
Since \(f(u)=f(\omega)-s|\nabla_S f(\omega)|^2/\tau+O_f(s^2)\), the
radius as a function of its actual direction satisfies
\begin{equation}\label{space:examples}
 r_s(\omega)=1+s f(\omega)
       -\frac{s^2}{2\tau}|\nabla_S f(\omega)|^2+O_f(s^3).
\end{equation}
The radial volume expansion and the comparison of centers now give
\[
 \delta_\kappa(F_s)=\frac{J(n-1)}{2\tau}s^2\mathcal E(f)+O_f(s^3),
 \qquad
 \alpha_\kappa(F_s)=Js\Phi(f)+O_f(s^2).
\]
The remainders are uniform on compact curvature ranges. Taking the
supremum over \(f\) proves the matching lower bound.
\end{proof}

For sequences attaining \eqref{space:formula}, equality holds in
\eqref{space:cost} between the three limiting quantities. In particular
the enlargement in \eqref{space:mass} adds \(o(\delta)V_\kappa\) in
volume and every limiting profile maximizes the odd quotient.
For \(n=2\) the centering condition removes the first harmonics, so
Proposition~\ref{asy:circle} leaves precisely the six alternating
arcs up to rotation and scaling.

\subsection{Uniformity up to the antipodal diameter}\label{pole:sec}

There is a genuine loss as the diameter tends to \(\pi\) on the unit
sphere. At diameter \(\pi\) the constraint disappears. Even just below
\(\pi\) one must compare the missing volume with the distance of the
diameter to \(\pi\). In this normalization the preceding coefficient
remains sharp uniformly, including for sets with no regularity.

On \(S^n\) let \(0<R<\pi/2\), let \(V(R)\) be the volume of a cap
of radius \(R\), and write
\begin{gather*}
 t=\pi/2-R,\qquad J_R=V'(R)/V(R),\\
 \delta_R=V(R)/|E|-1,\qquad
 \alpha_R=\inf_z |E\symd B(z,R)|/V(R).
\end{gather*}
Thus \(J_R\tan R\) is the product \(J_\kappa\tau_\kappa\) in
Theorem~\ref{space:sharp} after the change of scale \(\kappa=R^2\).

\begin{theorem}\label{pole:uniform}
As \(\varepsilon\downarrow0\), uniformly in \(0<R<\pi/2\),
\[
 \sup_{\substack{\operatorname{diam}E\leq 2R\\
                  \delta_R=\varepsilon\cos R}}
 \frac{\alpha_R}{\sqrt{J_R\tan R\,\delta_R}}
 \longrightarrow \sqrt{\frac{2}{n-1}}\;\mathfrak C_{\rm odd}.
\]
The limit is unchanged upon restriction to smooth sets of diameter
exactly \(2R\) maximal under inclusion among sets of diameter at most
\(2R\). In particular, for all such radii and all positive-volume sets of
diameter at most \(2R\),
\(\alpha_R\leq C_n\min(1,\sqrt{\delta_R/\cos R})\).
The power \(1/2\) on \(1/\cos R\) is sharp.
\end{theorem}

\begin{proof}
\emph{Maximal sets at a prescribed deficit.}
Write \(\omega=|S^{n-1}|\) and let \(\sigma\) be probability measure
on \(S^{n-1}\). Fix a smooth odd \(f\) outside the first harmonics and put
\[
 Q=\frac12\int\big(|\nabla_S f|^2-(n-1)f^2\big)\dd\sigma
   =\frac{n-1}{2}\mathcal E(f)>0.
\]
We prescribe any \(h>0\) with \(h/\cos R\to0\).
When \(R\) stays away from \(\pi/2\), rescale to \(\kappa=R^2\).
The smooth maximal examples in \eqref{space:examples} have deficit
\((J_\kappa Q/\tau_\kappa)s^2+O_f(s^3)\), continuously in \(s\).
The quadratic coefficient stays bounded above and away from zero,
including as \(R\to0\). By the intermediate value theorem we may
take the deficit to be \(h\), with
\(s\sim\sqrt{h\tau_\kappa/(J_\kappa Q)}\). The ratio in the theorem
then tends to \(\Phi(f)/\sqrt Q\).

Now suppose \(t\to0\). In polar coordinates \((r,u)\) about \(o\),
let \(H_a\) be the region \(r<\pi/2+a f(u)\), including \(o\).
Write \(d_a\) for signed distance from \(\partial H_a\), positive
inside \(H_a\), and set
\[
 E_{a,t}=\{x:d_a(x)\geq t\}.
\]
The normal coordinates of these smooth perturbations of the equator
are smooth in \(a\) on a common collar for small \(|a|\). Indeed the
normal maps converge in \(C^1\) on a fixed closed collar to the
equatorial normal embedding, so remain embeddings there. Any nearest
point to the hypersurface gives a normal segment, which identifies the
normal parameter with signed distance on a smaller collar.

Oddness gives \(d_a(-x)=-d_a(x)\). Since signed distance is
\(1\)-Lipschitz, the distance between \(E_{a,t}\) and \(-E_{a,t}\)
is at least \(2t\), with equality along every normal in the collar.
Thus \(E_{a,t}\) has diameter \(\pi-2t=2R\). Every point outside
\(E_{a,t}\) either belongs to \(-E_{a,t}\) or lies at a normal
parameter in \((-t,t)\). Its distance to \(-E_{a,t}\) is strictly
less than \(2t\), proving maximality.

The volume difference
\[
 D(a,t)=V(\pi/2-t)-|E_{a,t}|
\]
is smooth near \((0,0)\) by the collar coordinates. It vanishes if
\(a=0\) or \(t=0\), and is even in \(a\) by the isometry
\((r,u)\mapsto(r,-u)\). Hence \(D(a,t)=\omega t a^2 G(a,t)\)
with \(G\) smooth. The area formula gives
\[
 \partial_tD(a,0)=P(H_a)-\omega
 =\omega\int\left(
 \cos^{n-1}(a f)\sqrt{1+\frac{a^2|\nabla_S f|^2}{\cos^2(a f)}}-1
 \right)\dd\sigma
 =\omega a^2 Q+O_f(a^4).
\]
Consequently \(G(0,0)=Q\). As \(h=o(t)\), we can solve
\[
 a\sqrt{G(a,t)}=\sqrt{\frac{V(R)h}{\omega t(1+h)}}
\]
for a positive \(a\to0\) by the inverse function theorem. This gives
\(\delta_R(E_{a,t})=h\) exactly.

The boundary is a smooth radial graph with radius
\(R+a f(u)+O_f(at)\), by smooth dependence and the exact graphs
at \(a=0\) and \(t=0\). Every center doing at least as well as \(o\)
has distance \(O_f(a)\) from \(o\), since the error there is \(O_f(a)\) and
\[
 \int_{B(z,R)}x\dd V(x)=\frac{\omega}{n}\sin^n R\,z .
\]
The cap centered at \(\exp_o(a v)\) has radial displacement
\(a v\cdot u+O_f(a^2)\) for bounded \(v\), by the cosine law.
Integrating between the graphs and taking the infimum gives
\[
 \alpha_R(E_{a,t})=\frac{\omega a}{V(R)}\big(\Phi(f)+o(1)\big),
 \qquad
 \sqrt{J_R\tan R\,h}\sim\frac{\omega a}{V(R)}\sqrt Q .
\]
This yields the same ratio. Taking the supremum over \(f\) proves
the uniform lower bound at each prescribed level.

For the upper bound Theorem~\ref{space:sharp} leaves only
\(t\to0\) and \(\delta_R=o(t)\). Write
\[
 s^2=\frac{V(R)-|E|}{\omega t}=o(1).
\]
We will find a single boundary displacement of order \(s\) that describes
both \(E\) and its open \(t\)-neighborhood. The latter is disjoint from
its antipodal image, which will force oddness.

\emph{A level with small perimeter deficit.}
Let \(E_b=\{x:\dist(x,E)<b\}\) for \(0<b\leq t\) and
\(\rho(b)=V^{-1}(|E_b|)\). Then \(\rho(t)\leq\pi/2\) by the antipodal
disjointness. The coarea formula for distance and spherical isoperimetry
\cite{BDF} give, almost everywhere,
\[
 V'(\rho(b))\rho'(b)\geq P(E_b)\geq V'(\rho(b)),
\]
where \(P\) is spherical perimeter. Indeed, distance has gradient of norm
one almost everywhere off the closure, so the volume is absolutely
continuous up to \(0+\), with derivative at least the perimeter.
As \(\rho(0+)\geq V^{-1}(|E|)\) and
\(V'(r)=\omega\sin^{n-1} r\), it follows that
\[
 0\leq R+b-\rho(b)\leq (1+o(1))t s^2,\qquad
 \int_0^t(\rho'(b)-1)\dd b\leq(1+o(1))t s^2.
\]
Choose \(0<b<t\) for which \(H=E_b\) satisfies
\begin{equation}\label{pole:per}
 P(H)-I(|H|)\leq(1+o(1))\omega s^2,\qquad
 I(v)=V'(V^{-1}(v)).
\end{equation}

\emph{A \(C^1\) comparison at first order.}
We give the selection argument since we need to preserve the location
of this particular set to error \(o(s)\). Choose a fixed \(\Lambda\)
so large that
\(I(w)\geq I(v)-(\Lambda-1)|v-w|\)
for every \(w\) in the volume range and \(v\) near half volume.
This follows from boundedness and smoothness away from the endpoints.
Minimize
\[
 P(A)+\Lambda\big||A|-|H|\big|+\sqrt{s}\,|A\symd H|
\]
over sets of finite perimeter on the sphere. Compactness and lower
semicontinuity give a minimizer. Comparison with \(H\) yields
\begin{equation}\label{pole:selected}
 0\leq P(A)-I(|A|)+\big||A|-|H|\big|+\sqrt{s}\,|A\symd H|
       \leq(1+o(1))\omega s^2 .
\end{equation}
In particular \(|A\symd H|=O(s^{3/2})\).
Up to rotations and passage to a subsequence, \(A\) converges in
measure to a hemisphere by the equality case of spherical isoperimetry.

Here are the details promoting this convergence to \(C^1\) convergence
of the boundaries, as in the selection method of \cite{CL}.
One can apply the spherical result of \cite[Theorem~5.11]{BDF}
directly. We include a reduction to the Euclidean regularity theorem.
The minimizer satisfies
\(P(A)\leq P(F)+(\Lambda+1)|F\symd A|\)
for any competitor \(F\). Extend radially to the Euclidean annulus
\(1/2<|x|<2\). The cone over \(A\) is a local perimeter
quasiminimizer there with constant \(2(\Lambda+1)\). Indeed the
perimeter of a competitor with slices \(F_r\) is at least
\(\int_{1/2}^2 r^{n-1}P(F_r)\dd r\) by tangential slicing, with
equality for the cone. The volume of the difference has weight \(r^n\).
Integrating the spherical comparison proves the claim for compactly
supported changes. The limit is a half-space in the annulus.
The local boundary convergence and normal graph theorems
\cite[Theorems~4.9 and 4.12]{CLM} applied to this one-chamber
problem now give \(C^1\) graphs tending to zero on a smaller annulus.
Intersecting the cones with the sphere gives the asserted convergence.
We take the usual open representatives of the selected sets.

Use as pole \(o\) the direction of the Euclidean barycenter of \(A\), which
converges to the limiting pole. Thus \(A\) has polar radius \(a+w(u)\)
for \(a=V^{-1}(|A|)\) and \(\|w\|_{C^1}=o(1)\). Integrals in \(u\)
use probability measure. The volume constraint and the transverse
components of the barycenter give
\[
 \int w=-\tfrac{n-1}2\cot a\int w^2+o(\|w\|_2^2),\qquad
 \left|\int u w(u)\dd\sigma(u)\right|=O(\|w\|_2^2).
\]
The first identity follows by expanding \(V(a+w)\), the second by
integrating \(\sin^n r\) in the radial coordinate. Expanding the area
integrand
\(\sin^{n-1}(a+w)(1+|\nabla_S w|^2/\sin^2(a+w))^{1/2}\)
and eliminating the linear term gives
\begin{equation}\label{pole:area}
 \frac{P(A)-I(|A|)}{\omega}
 =\frac{\sin^{n-3}a}{2}
  \int\big(|\nabla_S w|^2-(n-1)w^2\big)+o(\|w\|_{H^1}^2).
\end{equation}
By the spectral gap after the first harmonics and \eqref{pole:selected},
\(\|w\|_{H^1}=O(s)\). Pass to a subsequence on which \(w/s\) tends
weakly in \(H^1\) and strongly in \(L^2\) to a mean-zero function \(f\).
We obtain
\begin{equation}\label{pole:cost}
 \tfrac12(n-1)\mathcal E(f)\leq1 .
\end{equation}

\emph{Transport to both end levels.}
Let \(T_h\) be the flow for time \(h\) of a smooth field of norm at most
one, equal to increasing unit polar speed near the equator and zero
near the poles. Its Jacobian is \(1+O(|h|)\). For \(-b\leq h\leq t-b\)
it takes the cap of radius \(R+b\) to the cap of radius \(R+b+h\)
about the chosen pole. Since \(|a-(R+b)|=O(s^2)\) and
\(|H\symd B(o,R+b)|=O(s)\), comparing the two Jacobian integrals gives
\[
 |T_h H|-V(R+b+h)=|H|-V(R+b)+O(|h|s)=O(ts).
\]
We have \(T_{t-b}H\subset E_t\) and \(E\subset T_{-b}H\) modulo null
sets. For the second inclusion the flow for time \(b\) moves points of
\(E\) by at most \(b\), and the positive distance level \(b\) is null.
The volumes at the endpoints therefore give
\[
 |E_t\symd T_{t-b}A|+|E\symd T_{-b}A|
 \leq O(ts)+O(s^{3/2})=o(s).
\]
The two transported graphs have the same displacement \(w+O(s^2)\)
over radii \(\pi/2\) and \(R\), respectively. As \(E_t\) and \(-E_t\)
are disjoint and their uncovered volume is \(O(ts^2)\), the first
graph differs from the complement of its antipodal image by \(o(s)\)
in volume. Integrating between the two graphs gives
\(\int |w(u)+w(-u)|\dd\sigma(u)=o(s)\), so \(f\) is odd.
By comparison with caps whose poles move a distance \(s|v|\) in
direction \(v\), the second graph gives
\[
 \alpha_R\leq\frac{\omega s}{V(R)}(\Phi(f)+o(1)).
\]
Here the displaced cap has radial change \(s v\cdot u+O_v(s^2)\) by the
cosine law, uniformly near the equator. Since
\(\sqrt{J_R\tan R\,\delta_R}\sim\omega s/V(R)\),
\eqref{pole:cost} proves the desired upper bound.

Finally \(J_R\tan R\) is comparable to \(1/\cos R\) throughout this
interval. For \(\delta_R\) above a fixed small multiple of \(\cos R\)
use \(\alpha_R\leq2\). The matching small-deficit coefficients give
sharpness as \(R\uparrow\pi/2\).
\end{proof}

\section{Uniform stability for hyperbolic balls}\label{hyp:section}

Return to dimension \(n\ge2\) in curvature \(-1\). Let \(V(R)\) denote
the volume of a ball of radius \(R\), and use \(J_R=V'(R)/V(R)\),
\(\tau_R=\tanh R\), \(\delta_R=V(R)/|E|-1\) and
\(\alpha_R=\inf_z |E\symd B(z,R)|/V(R)\). In contrast to the spherical
case, a small relative deficit is the correct scale for all radii.

\begin{theorem}\label{hyp:uniform}
Uniformly in \(R>0\),
\[
 \lim_{\varepsilon\downarrow0}
 \sup_{\substack{\operatorname{diam}E\le 2R\\\delta_R=\varepsilon}}
 \frac{\alpha_R}{\sqrt{J_R\tau_R\,\delta_R}}
 =\sqrt{\frac{2}{n-1}}\;\mathfrak C_{\rm odd}.
\]
The same limit holds for smooth strictly convex bodies of diameter
\(2R\) maximal under the diameter constraint. In particular
\(\alpha_R\le C_n\sqrt{\delta_R}\) for all \(R>0\).
\end{theorem}

\begin{proof}
On bounded ranges of \(R\) use Theorem~\ref{space:sharp} with
\(\kappa=-R^2\). The continuous family in \eqref{space:examples}
attains each sufficiently small deficit by its uniform quadratic
expansion. It remains to treat \(R\to\infty\) and
\(\delta=\delta_R\to0^+\).

\emph{Enlargement at large radii.}
Extend \(E\) to a set \(K\) maximal under the constraint
\(\operatorname{diam}K\le2R\). Such an extension exists since unions
of chains preserve the constraint. By maximality
\(K=\bigcap_{z\in K} B(z,2R)\), with closed balls, so it is compact
and convex. The isodiametric inequality gives
\(|K\setminus E|\le\delta V(R)\). With \(o\) the circumcenter of
\(K\), Tolmachev \cite[Proposition~5(1)]{TolHyper} gives
\(K\subset B(o,R+\eta)\) with \(\eta=o(1)\).
The underlying inequality is Chen's supremal inequality
\cite[Theorems~4.1 and 4.4]{Chen}. If \(r\) is the radial function
about the circumcenter and \(w=\sinh r/\sinh R\), the hyperbolic
cosine law gives \(w(u)w(v)|u-v|^2\le4\). The equality profiles in
the limiting spherical problem have the form
\((\sqrt{1+|b|^2}+b\cdot u)^{-1}\) by
\cite[Section~4]{TolChen}. A nonconstant profile has a unique maximum,
whereas the circumradius is attained in two directions at least a
right angle apart. The outer estimate in \cite{TolHyper} makes
this compactness argument quantitative at the level \(o(1)\). For the maximal extension, the outer inclusion
also gives the inner one by the triangle inequality,
\begin{equation}\label{hyp:compact}
 B(o,R-\eta)\subset K\subset B(o,R+\eta).
\end{equation}
The use of \(K\) matters here. A cap of fixed depth removed from
a very large ball can cost a vanishing proportion of the volume.

Take the new origin to be the normalized ambient average of \(K\)
in the hyperboloid model. In the old coordinates the spatial
integral \(\int_K\sinh r\,u\dd V\) is \(o(e^R V(R))\) by
\eqref{hyp:compact}, since the two balls have relative volume
difference \(o(1)\). The time integral \(\int_K\cosh r\dd V\)
is comparable to \(e^R V(R)\). Their ratio in norm is the hyperbolic
tangent of the displacement. Thus \eqref{hyp:compact} still holds
with \(\eta=o(1)\), and the spatial integral now vanishes.

\emph{Uniform expansions.}
Write the radius of \(K\) as \(R+\psi(u)\) and
\(s^2=\delta+\int\psi^2\). With \(\gamma=1-|K|/V(R)\) the moment
and volume expansions are
\[
 \gamma=-J_R\left(\int\psi+\frac{n-1}{2\tau_R}\int\psi^2\right)+o(s^2),
 \qquad \left|\int u\psi(u)\dd\sigma(u)\right|=O(s^2).
\]
Indeed all fixed-order derivatives of \(\sinh(R+x)/\sinh R\)
are bounded for \(|x|\le1\), \(R\ge2\).
For \(a,b=R+o(1)\) in directions \(u,-v\), with
\(\theta=d_S(u,v)\) small, the distance satisfies
\[
 D=a+b-\frac{\sinh a\sinh b}{2\sinh(a+b)}\theta^2+O(\theta^4).
\]
The remainder is uniform. Divide
\(\cosh D=\cosh(a+b)-\sinh a\sinh b(1-\cos\theta)\)
by \(\cosh(a+b)\) and expand in \(D-a-b\), whose linear
coefficient is bounded away from zero. The quadratic loss tends to
\(\theta^2/4\), and \(J_R\to n-1\), \(\tau_R\to1\).
These are precisely the inputs of the compactness and transport
argument in \eqref{space:volume}--\eqref{space:cost}. In particular
\(-\psi(v)-\psi(-v)\) has integral \(O(s^2)\), and the envelope
there uses a common constant \(A\). We obtain, along a subsequence,
\[
 \psi/s\to f\quad\text{in }L^2,\qquad
 \lim\delta/s^2\ge\tfrac12(n-1)^2\mathcal E(f),\qquad
 \lim\delta/s^2>0
\]
for an odd \(f\) orthogonal to the first harmonics.

A ball with center shifted by \(t\) in direction \(e\) has radius
\(R+t\,u\cdot e+O(t^2)\) for small \(t\), uniformly for \(R\ge2\).
This follows by dividing the cosine law by \(\cosh R\). For
\(t\ge t_0>0\) the backward sector \(u\cdot e\le0\) misses an outer
layer of fixed positive thickness in the original ball, since the
new distance has hyperbolic cosine at least \(\cosh r\cosh t_0\).
That layer has relative volume bounded below. Thus only shifts
\(O(s)\) can minimize up to \(o(s)\). As in Theorem~\ref{space:sharp},
\(\alpha_R/s\to(n-1)\Phi(f)\), which gives the upper bound.

\emph{Uniform recovery.}
Use the normal construction leading to \eqref{space:examples}
with \(\kappa=-1\), replacing \(C_1,S_1\) by \(\cosh R,\sinh R\)
and the two geodesic parameters by \(R,-R\). Take the small free
parameter there to be \(t\). All estimates remain uniform for \(R\ge2\).
Indeed, after division by \(\cosh R\) the coordinates of the surface
are smooth in \(t,u,\tanh R\) up to \(\tanh R=1\). Its central
projection is a small \(C^2\) perturbation of a sphere of radius
\(\tanh R\). For the diameter test use
\[
 H_t(u,z)=\frac{\cosh d(x_t(u),x_t(-z))}{\cosh(2R)}.
\]
It too depends smoothly on these parameters, by the ambient bilinear
form. At zero,
\(H_0=(1+\tanh^2 R\,u\cdot z)/(1+\tanh^2 R)\).
Its maximum at \(z=u\) is uniformly nondegenerate, and the point
remains critical by normality. This proves the diameter assertion
and maximality as before. To expand the radius, divide the spatial
component by \(\cosh R\) and invert
\(\sinh(R+x)/\cosh R=\tanh R\cosh x+\sinh x\), whose derivative
at zero is one. The resulting formula is \eqref{space:examples}
with constant term \(R\) and parameter \(\tau_R\). Hence
\[
 \delta_R=\frac{J_R(n-1)}{2\tau_R}t^2\mathcal E(f)+O_f(t^3),
 \qquad \alpha_R=J_Rt\Phi(f)+O_f(t^2)
\]
uniformly for fixed smooth odd \(f\) outside the first harmonics.
Prescribing the level and taking the supremum over \(f\) finishes
the proof. The global estimate uses boundedness of \(J_R\tau_R\)
and \(\alpha_R\le2\).
\end{proof}

\subsection{The sharp concentric annulus in dimension two}\label{ring:section}

In dimension two the diameter constraint also controls the two radii
of a concentric annulus. We use the absolute area deficit
\(\Delta_\kappa(E)=V_\kappa-|E|\).
For sufficiently small deficit let \(H\) be the closed geodesic convex
hull of \(E\) and put
\[
 e_\kappa(E)=\inf\{a\in[0,1]: B(z,1-a)\subset H\subset B(z,1+a)
                      \text{ for some }z\}.
\]
Here the balls are closed. On a sphere the preceding compactness
argument places \(E\) inside an open hemisphere, so the hull is well
defined even for obtuse diameter bounds.

\begin{theorem}\label{ring:sharp}
For \(n=2\), uniformly for \(\kappa\) in compact subsets of
\((-\infty,\pi^2/4)\),
\begin{equation}\label{ring:formula}
 \sup_{\substack{\operatorname{diam}E\leq2\\0\leq\Delta_\kappa(E)\leq t}}
 e_\kappa(E)
 =\sqrt{\frac{t}{6\sqrt3\,C_\kappa(1)}}+O(t)
 \qquad(t\downarrow0).
\end{equation}
The leading coefficient is unchanged on restricting to smooth
strictly convex bodies of diameter two that are maximal under the
diameter bound.
\end{theorem}

For a ball of radius \(R\) on the unit sphere the denominator inside
the square root is \(6\sqrt3\cos R\), and in curvature \(-1\) it is
\(6\sqrt3\cosh R\), by scaling lengths and areas.
In the Euclidean plane Bonnesen determined the largest area at fixed
constant width and prescribed minimal annulus, as recalled in
\cite[Section~1]{ring:HL}. Hern\'andez Cifre \cite{ring:HC}
determined the area bounds at given diameter and circumradius.
Here we require one center for both inclusions and allow the original
set to be measurable.
Tolmachev \cite[Theorem~1]{space:Tol} proved the spherical leading
coefficient for \(2R<\pi/2\), with an upper error \(O_R(t^{2/3})\).
We charge the error
in the inner radius to the part of the area deficit spent in passing
to a maximal set. This gives the linear error over the full range
\(0<2R<\pi\).

\begin{proof}
Write \(S_1=S_\kappa(1)\), \(C_1=C_\kappa(1)\) and
\(\tau=S_1/C_1\). Integrals on the circle use probability measure
\(\dd x/(2\pi)\). Set \(u(x)=(\cos x,\sin x)\) and
\(h^-(x)=h(x+\pi)\) for a periodic function \(h\).
All estimates below are uniform on the stated compact curvature ranges.

\emph{Completion and the outer radius.}
Enlarge \(E\) to a maximal set \(K\) under the diameter bound, using
unions of chains. It is closed and has diameter two, since otherwise
an exterior point sufficiently close to it could be added.
Write \(B(o,1+r)\) for a smallest enclosing ball of \(K\).
Then \(r\geq0\) and \(r\to0\) as the deficit tends to zero, by
the compactness and equality argument of Theorem~\ref{space:sharp}.
Every point of \(B(o,1-r)\) is within distance two of all of \(K\),
so maximality gives
\[
 B(o,1-r)\subset K\subset B(o,1+r).
\]
The radial segment argument of that theorem shows that filling the
segments from \(o\) preserves the diameter bound, including in the
obtuse spherical case. Hence \(K\) is a radial set with radius
\(1+\psi\), \(\|\psi\|_\infty\leq r\).

Put \(b^2=\Delta_\kappa(K)/C_1\). Radial integration gives
\[
 b^2=-2\pi\tau\left(\int\psi+\frac1{2\tau}\int\psi^2\right)
            +O(r^3),\qquad \int\psi=O(b^2+r^2).
\]
By \eqref{space:cos}, with a sufficiently large fixed \(C_0\),
\[
 \psi(x)+\psi^-(y)\leq\frac{d_S(x,y)^2}{2T},
 \qquad \frac1{2T}=\frac{\tau}4+C_0 r .
\]
Indeed only \(d_S(x,y)\leq C\sqrt r\) needs the expansion, since
the left side is \(O(r)\). Define
\[
 q(x)=\sup_y\left(\psi(y)-\frac{d_S(x,y)^2}{2T}\right),\qquad
 p(x)=\inf_y\left(q(y)+\frac{d_S(x,y)^2}{2T}\right).
\]
Then \(\psi\leq p\leq q\leq-\psi^-\) and \(p\leq-q^-\), the last
inequality following from \(q\leq-\psi^-\) inside the infimum.

The crucial one-dimensional identity is
\begin{equation}\label{ring:envelope}
 \int p=\int q-\frac T2\int(q')^2 .
\end{equation}
Indeed \(q(x)+x^2/(2T)\) is convex on the real line, by taking the
supremum over all real lifts of \(y\). Suppose first that \(q\) is
smooth with \(q''>-1/T\). The minimum defining \(p\) is attained at
\(y\) when \(x=y+Tq'(y)\), by strict convexity on the line.
Changing variables over one period gives
\[
 \int p=\int \left(q+\tfrac T2(q')^2\right)(1+Tq'')
        =\int q-\tfrac T2\int(q')^2 ,
\]
since \(\int(q')^2q''=0\). For the general case mollify \(q\)
periodically and multiply by factors increasing to one from below.
The approximations converge uniformly and in \(H^1\), and the
infima converge uniformly. This proves \eqref{ring:envelope}.

Put \(z=(q-q^-)/2\). Then \(\psi\leq p\leq z\) and
\(\|z\|_\infty\leq r\). By \eqref{ring:envelope},
\[
 -2\int\psi\geq\int q-\int p
       =\tfrac T2\int(q')^2\geq\tfrac T2\int(z')^2 .
\]
In particular \(\int(z')^2=O(b^2+r^2)\). Also
\(\int z^2=\int\psi^2+O(r(b^2+r^2))\), since
\(\int(z-\psi)=-\int\psi\). Using \(T/2=1/\tau+O(r)\) yields
\begin{equation}\label{ring:cost}
 b^2\geq\pi\int\big((z')^2-z^2\big)-O\big(r(b^2+r^2)\big).
\end{equation}

\emph{Six alternating contacts.}
We claim that
\begin{equation}\label{ring:six}
 \int\big((z')^2-z^2\big)\geq\frac{6\sqrt3}{\pi} r^2 .
\end{equation}
Assume \(r>0\). The directions with \(\psi=r\) surround zero.
Otherwise moving \(o\) slightly along a strictly separating direction
decreases the distances to the farthest points and their neighbors
uniformly by the first variation formula. The remaining points have
a positive margin by compactness, contradicting minimality.
We have \(z=r\) in all these directions. Oddness rules out antipodal
contacts, so three contacts surround zero strictly by
Carath\'eodory's theorem. Their
antipodes interleave them, giving six arcs of lengths
\(\theta_j\in(0,\pi)\) with alternating endpoint values \(r,-r\).
On an arc of length \(\theta\) the ordinary integral of
\((z')^2-z^2\) is at least \(2r^2\cot(\theta/2)\). Indeed the
minimizer is \(r\sin(\theta/2-x)/\sin(\theta/2)\), up to sign,
by integration by parts and the Dirichlet Poincar\'e inequality
for the difference. The endpoint term gives the stated integral.
Convexity of \(\cot(\theta/2)\) and \(\sum_j\theta_j=2\pi\) give
\eqref{ring:six}.

\emph{Control of both radii.}
Combining \eqref{ring:cost} and \eqref{ring:six} gives
\[
 6\sqrt3\,r^2\leq b^2+O\big(r(b^2+r^2)\big).
\]
First absorb the cubic term to obtain \(r=O(b)\), then substitute
this bound to get
\begin{equation}\label{ring:outer}
 r\leq\frac{b}{\sqrt{6\sqrt3}}+O(b^2).
\end{equation}

Now put \(m=|K\setminus E|\). The ball \(B(o,1+r)\) is convex,
so it contains \(H\). If \(H\) misses a point at depth \(d>0\)
inside \(B(o,1-r)\), separation cuts off a segment of area at least
\(c d^{3/2}\) for small \(d\). Indeed central projection at \(o\)
sends the ball to a disk, with area density and radial derivative
bounded above and below by positive constants. Integrating the chords
of the Euclidean disk gives the estimate. The segment lies in \(K\)
and misses \(E\), so decreasing the inner radius by \(Cm^{2/3}\)
suffices. Since \(\Delta_\kappa(K)=\Delta_\kappa(E)-m\), we obtain
\begin{equation}\label{ring:radii}
 e_\kappa(E)\leq r+Cm^{2/3}
 \leq\sqrt{\frac{t-m}{6\sqrt3 C_1}}+Cm^{2/3}+O(t).
\end{equation}
Finally \(\sqrt{t-m}\leq\sqrt t-m/(2\sqrt t)\), and
\(\sup_{m\geq0}(Cm^{2/3}-cm/\sqrt t)=O(t)\) by setting
\(m=t^{3/2}y\). This proves the upper bound.

\emph{Matching examples.}
Use the six-arc function from \cite[Section~4]{space:Tol},
\[
 f(x)=2\sin(\pi/6-x)\quad(0\leq x\leq\pi/3),\qquad
 f(x+\pi/3)=-f(x).
\]
It has three positive peaks surrounding zero, so its best uniform
error is one. Equality holds in \eqref{ring:six}. Although \(f'\)
jumps, \(M=\sqrt{4-f^2}\) is Lipschitz and equals \(|f'|\)
almost everywhere. For \(s>0\) small take the closed radial set
with radius
\[
 1+s f(x)-\frac{s^2}{2\tau}M(x)^2-C_2s^3 .
\]
Its diameter is at most two for a sufficiently large fixed \(C_2\).
Indeed, for a potentially violating pair in directions \(u(x),-u(y)\),
\(\theta=d_S(x,y)\) first tends to zero and then is \(O(s)\) by
\eqref{space:cos} and the Lipschitz bound. This estimate is uniform
for \(C_2 s\leq1\). Using
\(f(x)-f(y)\leq M(x)\theta+O(\theta^2)\) in \eqref{space:cos},
the distance minus two is at most
\[
 -\frac{\tau}{4}\left(\theta-\frac{2sM(x)}{\tau}\right)^2
       -2C_2s^3+O(s^3),
\]
where the error constant is independent of \(C_2\). The radial
segment argument applies again. The absolute deficit is
\(6\sqrt3 C_1s^2+O(s^3)\) by radial integration. The three peaks
give outer radius at least \(1+s-O(s^2)\) about every center.
Indeed a competitive center is within \(O(s)\) of \(o\) by the
inclusion of a ball of radius \(1-O(s)\), and at least one peak
has nonpositive scalar product with the center displacement.
Taking \(s=\sqrt{t/(6\sqrt3 C_1)}-C_3t\) with \(C_3\) large proves
the lower bound in \eqref{ring:formula}.

Finally approximate \(f\) uniformly and in \(H^1\) by smooth periodic
convolutions preserving the sign symmetry. For each fixed approximant
use the smooth maximal examples of Theorem~\ref{space:sharp}.
By \eqref{space:examples} the first variation is the approximant
itself, and the area coefficient is \(\pi C_1\) times its energy.
The same three directions give the lower bound for the outer radius
with first-order coefficient tending to one. This proves the last
assertion.
\end{proof}

\subsection{The two thresholds for nearly antipodal diameters}
\label{ring:sphere}

On the unit two-sphere set \(a=\pi/2-R\) and let
\(\Delta(E)=2\pi(1-\cos R)-|E|\). Write \(U_a^S(t)\) for the supremum
of the circumradius minus \(R\) over measurable sets of diameter at
most \(2R\) with \(\Delta(E)\leq t\). The same class defines \(W_a^S(t)\)
using the concentric error for the closed convex hull with radii
\(R\pm e\), whenever every such set lies in an open hemisphere.

Set \(B_a=2\pi(1-\cos(2a))\). For an integer \(k\geq1\) let
\(d_k\) be the least \(d\) for which a spherical disk of radius
\(\pi/2-d\) can be covered by \(k\) disks of radius \(d\).

\begin{theorem}\label{ring:pole}
As \(a\downarrow0\), for each fixed \(\epsilon>0\),
\begin{align}
 U_a^S(t)&=(1+o(1))\sqrt{\frac{t}{6\sqrt3\cos R}}
             &&\big(0<t<B_a\big),\label{ring:poleouter}\\
 W_a^S(t)&=(1+o(1))\sqrt{\frac{t}{6\sqrt3\cos R}}
             &&\big(0<t\leq(6\sqrt3-\epsilon)a^3\big).\label{ring:poleboth}
\end{align}
The least deficit, in the sense of an infimum, at which a set of
diameter at most \(2R\) can fail to lie in an open hemisphere is
\((6\sqrt3+o(1))a^3\). On the larger scale, for every fixed \(k\geq1\),
\begin{equation}\label{ring:polejump}
 U_a^S(t)=\pi/2-d_k+O_k(\sqrt a)
 \qquad (k B_a\leq t<(k+1) B_a).
\end{equation}
In particular \(d_1=d_2=\pi/4\) and
\(d_3=\arctan(\sqrt3/2)\).
\end{theorem}

The cubic threshold comes from a deformation with three peaks.
At the quadratic threshold an isolated point may appear far from
the principal component. Its antipode forces the removal of an
entire disk. The exact area \(B_a\) of that disk is the minimum
cost of a separated component.

\begin{proof}
Take any sequence with \(0<t=O(a^2)\) and put \(s=\sqrt{t/a}\).
Pass to a subsequence on which \(t/a^2\) converges. We use the
intermediate levels of Theorem~\ref{pole:uniform}, now keeping
track of every boundary curve.

\emph{A principal curve.}
Choose a finite net \(P\subset E\) such that \(E\subset P_h\),
where \(P_b\) denotes the open \(b\)-neighborhood and
\(0<h=o(t)\). Let \(V(r)=2\pi(1-\cos r)\) and
\(I(v)=\sqrt{v(4\pi-v)}\). On \([h,a]\) the volume radius
\(q(b)=V^{-1}(|P_b|)\) has derivative
\(P(P_b)/I(|P_b|)\geq1\) almost everywhere by coarea and spherical
isoperimetry, with \(P(\cdot)\) denoting perimeter.
Since \(q(h)\geq V^{-1}(V(R)-t)\) and \(q(a)\leq\pi/2\) by
antipodal disjointness, we have
\[
 |q(b)-(R+b)|=O(t),\qquad
 \int_h^a\big(P(P_b)-I(|P_b|)\big)\dd b\leq (1+o(1))t .
\]
Thus for some \(b\in(h,a)\), the set \(H=P_b\) satisfies
\begin{equation}\label{ring:level}
 P(H)-I(|H|)\leq(1+o(1))s^2 .
\end{equation}
We take \(b\geq a^{9/8}\), and if \(t/a^2\to0\) we also take
\(b/s^2\to\infty\), by discarding an interval of length \(o(a)\).
The level can be chosen with boundary a union of disjoint piecewise
smooth Jordan curves, since for a finite net one need only avoid
tangencies and triple intersections of the boundary circles.

Let \(l_j\) be their lengths in decreasing order and \(v_j\leq2\pi\)
the areas of their smaller sides. Then \(\sum_j l_j\to2\pi\) and
\(\sum_j v_j\geq\min(|H|,4\pi-|H|)\to2\pi\), since off the smaller
sides membership in \(H\) is constant. As \(l_j\geq I(v_j)\geq v_j\)
and \(I(v)/v\) decreases strictly to one, \(v_1\to2\pi\)
and \(L=\sum_{j>1}l_j\to0\).
Choose the side \(D\) of the first curve that agrees with \(H\)
off the other smaller sides. This is possible since crossing each
boundary reverses membership. Then
\(|H\symd D|\leq\sum_{j>1}v_j=O(L^2)\).
By \eqref{ring:level} and local Lipschitz continuity of \(I\),
\begin{equation}\label{ring:secondary}
 L+l_1-I(|D|)\leq(1+o(1))s^2+O(L^2),
 \qquad L\leq(1+o(1))s^2.
\end{equation}
Each of the other smaller sides has diameter \(O(l_j)\), since
its boundary fits in a disk of radius \(l_j/2\) about any point
on that curve.

\emph{Uniform control of the principal curve.}
Parametrize it by \(\gamma:[0,2\pi]\to S^2\) at constant speed
\(l_1/(2\pi)\). After rotations and passage to a subsequence,
\(D\) converges in measure to a hemisphere by perimeter compactness
and spherical isoperimetry. A uniform limit of \(\gamma\) contains
the entire equator, since every disk meeting both open hemispheres
along the equator meets the curves eventually. The limiting speed
is at most one, so the limit traverses the equator once at unit
speed. Indeed covering the equator uses the entire length budget.
Choosing the orientation and initial point, we have convergence
to \((\cos x,\sin x,0)\) uniformly and strongly in \(H^1\), the
latter by convergence of derivative norms.

Use as pole \(o\) the unit vector toward the limiting hemisphere
orthogonal to both \(\int\gamma(x)\cos x\) and \(\int\gamma(x)\sin x\).
Integrals in \(x\) use probability measure. In polar coordinates
write \(\gamma(x)=(A+w(x),\varphi(x))\), where \(V(A)=|D|\)
and \(\varphi(x)-x\to0\) uniformly. Thus \(w\to0\) and
\(\varphi(x)-x\to0\) in \(H^1\), with \(\varphi'\) uniformly
bounded. Put \(N^2=\|w\|_{H^1}^2+\|\varphi'-1\|_2^2\).
The pole lies in \(D\) and its antipode outside, by convergence in
measure and uniform convergence of the boundary. The area and pole
conditions give
\[
 \int(\cos(A+w)-\cos A)\varphi'=0,\qquad
 \int(\cos x,\sin x)\cos(A+w)=0 .
\]
The first follows by integrating \((1-\cos r)\dd\varphi\) along
the curve, allowing reversals in longitude. In particular the
constant and linear harmonics of \(w\) are \(O(N^2)\).
Since \(A\to\pi/2\), the speed identity gives
\[
 \begin{split}
 \left(\frac{l_1}{2\pi}\right)^2-\sin^2 A
 &=\int\big((w')^2+\sin^2(A+w)(\varphi')^2\big)-\sin^2 A\\
 &=\int\big((w')^2-w^2+(\varphi'-1)^2\big)+o(N^2).
 \end{split}
\]
Indeed \(\int w(\varphi')^2=O(N^2)\) and
\(\int w^2((\varphi')^2-1)=o(N^2)\).
As \(I(|D|)=2\pi\sin A\), the spectral gap and
\eqref{ring:secondary} yield \(N=O(s)\). Passing to a further
subsequence, \(w/s\) tends weakly in \(H^1\) and uniformly to \(f\),
with
\begin{equation}\label{ring:principal}
 \int f=0,\qquad \pi\int((f')^2-f^2)\leq1 .
\end{equation}
Since \(A=R+b+O(t+s^4)=R+b+o(s)\), the boundary lies between
the two graphs of radii \(R+b+s f(u)\pm o(s)\), uniformly in the
actual direction \(u\). Thus the graphs sandwich \(D\) itself.

Transport \(H,D\) by the polar flow of Theorem~\ref{pole:uniform}
for time \(a-b\), moving at unit radial speed near the equator and
at speed at most one everywhere. The image of \(H\) lies in \(P_a\),
so it is disjoint from its antipode. The transported \(D\) differs
from it by \(O(s^4)\) in area and has radial bounds
\(\pi/2+s f(u)\pm o(s)\). Hence \(f(u)+f(-u)\leq0\), with equality
by \eqref{ring:principal}.

\emph{Isolated points and their antipodal holes.}
For \(t<B_a\) we claim every point of \(E\)
has polar radius at most \(R+s f(u)+o(s)\).
Otherwise there are points \(x\) exceeding this bound by at
least \(c s\) for some \(c>0\). If \(t/a^2\to0\), the disk
\(B(x,b-h)\) lies in \(H\) and contains a radial segment outside
\(D\) of length at least \(c'\min(s,b)\). Indeed on the outward ray
the disk reaches radius \(R+b+s f(u)+cs-h\) unless the ray reaches
the antipode first, in which case a segment near that pole suffices.
This contradicts the bound \(O(s^2)\) for the sum of the diameters
of the other smaller sides.

Now suppose \(t/a^2\) has a positive limit, so \(s\asymp\sqrt a\).
The excess puts \(x\) at distance at least \(c's\) from \(D\)
by uniform continuity of \(f\) and \(a=o(s)\). In this situation
the component \(F\) of \(x\) in \(E\) under chains of steps
shorter than \(4a\) has diameter \(o(s)\).
Indeed choose a maximal \(b\)-separated set in
\(E\cap B(x,c's/2)\). The disks of radius \(b/3\) at these points
are disjoint and lie in \(H\setminus D\). Since this has area
\(O(s^4)\), the number of points is
\(O(s^4/b^2)=O(a^{-1/4})\). A chain in this region projects to a
chain on the net with steps at most \(6a\), hence travels at most
\(O(a^{3/4})=o(s)\) from its starting point, by removing repetitions.
Thus no such chain from \(x\) reaches the edge of the region.

The set \(F\) is relatively open in \(E\), and its distance from
\(E\setminus F\) is at least \(4a\). Replace \(F\) by the open
\(2a\)-neighborhood of \(-F\). The new points have small mutual
distances and remain at distance at least \(2a\) from the antipodes
of the remaining points. Thus the diameter bound persists.
The new neighborhood is disjoint from \(E\) by the original
diameter constraint. If \(|F|=V(r_F)\), spherical isoperimetry gives
an area gain of at least
\[
 V(r_F+2a)-V(r_F)\geq V(2a)=B_a ,
\]
because \(r_F=o(1)\) and \(V'\) is increasing near zero.
For \(|F|=0\) use the disk about \(-x\).
This contradicts the isodiametric inequality when \(t<B_a\),
proving the claim.

Moving the center by \(s v\) and using the cosine law now gives
an outer error at most
\[
 s\min_v\|f-v\cdot u\|_\infty+o(s)
        \leq s/\sqrt{6\sqrt3}+o(s).
\]
For the inequality apply the six-arc argument of \eqref{ring:six}
to \(f-v\cdot u\) at its optimal \(v\). Its positive contacts
surround zero by separation and oddness, and its energy is
unchanged by subtracting a linear function. This proves the upper
bound in \eqref{ring:poleouter}.

\emph{The hemisphere threshold.}
The matching outer bound follows from the smooth maximal examples
in the proof of Theorem~\ref{pole:uniform}, applied to smooth odd
approximations of the six-arc function in Theorem~\ref{ring:sharp}.
For fixed approximant \(g\) and amplitude \(d\to0\), their radial
function and absolute deficit are
\[
 R+d g(u)+O_g(da),\qquad
 a d^2\left(\pi\int((g')^2-g^2)+o(1)\right).
\]
One can prescribe the deficit \(t\) exactly. As in the preceding
proof the three peak directions give outer excess at least
\(d(1-\eta_g)-O_g(da+d^2)\), where \(\eta_g\) is the uniform
approximation error. Indeed any
competitive center has displacement \(O_g(d)\) by the inscribed
disk. The energies converge to \(6\sqrt3\). This proves
\eqref{ring:poleouter}. Comparing the excess with \(a\) gives
the claimed threshold for open hemispheres.

For \(t\leq(6\sqrt3-\epsilon)a^3\), complete \(E\) to a maximal
set \(K\). Its smallest enclosing disk has radius \(R+r<\pi/2\)
by \eqref{ring:poleouter}, so contains the hull of \(E\).
Maximality gives \(B(o,R-r)\subset K\), with \(o\) the same
center. The hull of \(E\) contains \(B(o,R-r-Ct^{2/3})\) by
separation, since a cap of depth \(h\) in the inner disk has
area at least \(c h^{3/2}\) uniformly. Indeed one can fit a disk of
radius \(1/4\) tangent internally at the cap tip and use its
segment of the same depth. As \(t^{2/3}=o(s)\), this proves
\eqref{ring:poleboth}.

\emph{The successive jumps.}
For \(kB_a\leq t<(k+1)B_a\) we have \(s\asymp_k\sqrt a\).
Let \(H_0\) be the closed hemisphere about \(o\). By the principal
curve estimate \(D\) lies in a \(C_k\sqrt a\)-neighborhood of \(H_0\)
for a fixed \(C_k\). Every point of \(E\) outside the
\((C_k+1)\sqrt a\)-neighborhood belongs to a chain component of
diameter \(O_k(a^{3/4})\), by the same net argument.
There are at most \(k\) such components. Otherwise choose \(k+1\)
and replace them simultaneously by the \(2a\)-neighborhoods of
their antipodal images. The neighborhoods are disjoint since
different components are at distance at least \(4a\).
All replaced points have distance at least \(\sqrt a/2\) from
\(H_0\), so the new neighborhoods lie in a disk of radius
\(\pi/2-\sqrt a/2+2a<R\). The gain is at least \((k+1)B_a\),
a contradiction. Thus \(E\) is contained in an
\(O_k(\sqrt a)\)-neighborhood of \(H_0\) with at most \(k\)
added points.

Conversely choose at most \(k\) distinct points outside \(H_0\)
maximizing the circumradius of their union with \(H_0\).
Such a choice exists by compactness, discarding redundant points.
Remove the open disks of radius \(2a\) about their antipodes from
\(B(o,R)\) and add the points themselves. For small \(a\) the disks
are disjoint inside \(B(o,R)\), the diameter bound holds and the
deficit is at most \(kB_a\). The Hausdorff error from \(H_0\)
with the chosen points is \(O(a)\). Since circumradius is monotone
and \(1\)-Lipschitz in Hausdorff distance, the supremum differs by
\(O_k(\sqrt a)\) from the largest circumradius of \(H_0\) with
at most \(k\) added points, minus \(\pi/2\).

The circumradius of a compact set is \(\pi\) minus the largest
distance from the set, by taking antipodes of centers. To make this
largest distance at most \(d\) one must cover the open disk of
radius \(\pi/2-d\) about \(-o\) with the \(k\) closed disks of
radius \(d\) at the added points. By closure this is exactly the
condition defining \(d_k\), proving \eqref{ring:polejump}.

For one or two points, the disk centered at \(-o\) gives
\(d_k\leq\pi/4\), and a point at polar distance \(\pi/4\)
from \(-o\) with nonpositive horizontal scalar product with both
added directions gives the opposite inequality. For three points
put \(d=\arctan(\sqrt3/2)\), \(\beta=\pi/2-d\). On the circle of
polar angle \(\beta\) about \(-o\), choose a longitude at least
\(\pi/3\) from the three given longitudes. The scalar product
with each point is at most
\(\sqrt{\cos^2\beta+\sin^2\beta/4}=\cos d\).
Conversely three equally spaced points at polar angle \(\pi/6\)
cover the disk of radius \(\beta\) by their \(d\)-disks, since
\(\cos(\pi/6)\cos\theta+\tfrac14\sin\theta\geq\cos d\)
for \(0\leq\theta\leq\beta\) by concavity and the endpoint values.
\end{proof}

\subsection{Concentric radii of large hyperbolic disks}\label{ring:hyperbolic}

In the hyperbolic plane of curvature \(-1\) a small cap of depth \(h\)
has area comparable to \(h^{3/2}\), uniformly in the radius \(R\geq1\).
The three-peak examples in the preceding proof lose area of order
\(h^2\cosh R\) at amplitude \(h\). The two effects compete when the absolute deficit
is of order \((\cosh R)^{-3}\). We determine the leading term throughout
this transition.

Put \(C_R=\cosh R\), \(\tau_R=\tanh R\) and
\[
 \Delta_R(E)=2\pi(C_R-1)-|E|,\qquad
 a_R(E)=\inf_o\sup_{x\in E}d(o,x)-R .
\]
Define \(e_R(E)\) as in Theorem~\ref{ring:sharp}, with radii \(R\pm a\)
and \(0\leq a\leq R\). Write \(U_R(t)\) and \(W_R(t)\) for the suprema
of \(a_R(E)\) and \(e_R(E)\), respectively, over all measurable \(E\)
with diameter at most \(2R\) and \(\Delta_R(E)\leq t\).

Let \(\Lambda=\{\lambda\in[0,1/2]^3:\sum_i\lambda_i=1\}\), and
let \(A(\lambda)\) be the Euclidean area of the triangle with sides
\(\lambda_i\), allowing zero area. Put \(k_R=4\sqrt{2\tau_R}/3\) and
\begin{equation}\label{ring:profile}
 F_R(t)=\max_{\substack{\lambda\in\Lambda\\0\leq m\leq t}}
 \left\{\sqrt{\frac{2A(\lambda)(t-m)}{C_R}}+
        \left(\frac{m}{k_R}\right)^{2/3}
                   \left(\sum_i\lambda_i^3\right)^{1/3}\right\}.
\end{equation}

\begin{theorem}\label{ring:large}
Uniformly for \(R\geq1\),
\begin{align}
 U_R(t)&=\sqrt{\frac{t}{6\sqrt3\,C_R}}+O(t/C_R)
             &&(t/C_R\to0),\label{ring:largeouter}\\
 W_R(t)&=F_R(t)+O(t/C_R+t^{4/3})
             &&(t\to0).\label{ring:largeinner}
\end{align}
On restricting to maximal sets under the diameter bound the
two suprema coincide and equal \(U_R(t)\).
\end{theorem}

By Heron's formula the first term in \eqref{ring:profile} is largest
for an equilateral triangle. By convexity the second is largest
for \((1/2,1/2,0)\). Consequently, as
\(t\to0\),
\[
 W_R(t)\sim
 \begin{cases}
  \sqrt{t/(6\sqrt3\,C_R)},&t C_R^3\to0,\\[2pt]
  (3t/(8\sqrt2))^{2/3},&t C_R^3\to\infty.
 \end{cases}
\]
In the latter regime two opposite cuts of equal depth are
asymptotically optimal.

\begin{proof}
Use the notation
\[
 \eta=\sqrt{t/C_R},\qquad \xi=t^{2/3},\qquad \rho=\eta+\xi .
\]
Thus \(F_R(t)\asymp\rho\). All constants below are absolute.

\emph{The outer radius.}
Complete \(E\) to a maximal set \(K\) as before. It is convex, being
the intersection of all disks of radius \(2R\) centered in \(K\).
Write \(B(o,R+r)\) for a smallest enclosing disk. Then
\(B(o,R-r)\subset K\), so \(e_R(K)=a_R(K)=r\). This proves the claim
on maximal sets by monotonicity of the outer radius.
If \(t/C_R\to0\), then \(r=o(1)\) by Tolmachev's growing-diameter
compactness result \cite[Proposition~5(1)]{TolHyper} when \(R\to\infty\),
and by Theorem~\ref{space:sharp} and its proof for bounded \(R\).

The proof of \eqref{ring:outer} now applies uniformly, with radial
function \(R+\psi\), \(b^2=\Delta_R(K)/C_R\), and \(\tau=\tau_R\).
Indeed the area expansion after division by \(C_R\) has bounded
third derivative. For radii \(a,b_1=R+O(r)\) and included angle
\(\pi-\theta\), let \(L\) be the sum of the radii minus the distance.
The cosine law gives
\[
 \sinh L-\coth(a+b_1)(\cosh L-1)
    =\frac{\sinh a\sinh b_1}{\sinh(a+b_1)}(1-\cos\theta).
\]
The left side has derivative one at zero and derivative at most
one for \(L\geq0\). Hence \(L\geq c\theta^2\) and
\(L=(\tau_R/4+O(r+\theta^2))\theta^2\) for small \(\theta\).
The same bounds justify the six-arc examples, now with area deficit
\(C_R(6\sqrt3\,s^2+O(s^3))\). This proves \eqref{ring:largeouter}.
We retain the odd function \(z\) from \eqref{ring:cost}, with circle
integrals taken against probability measure. Thus
\begin{equation}\label{ring:odd}
 \psi\leq z,\quad
 \|z\|_\infty+\|z'\|_2=O(\eta),\qquad
 Q(z):=\pi\int((z')^2-z^2)
       \leq \Delta_R(K)/C_R+O(\eta^3).
\end{equation}

\emph{Three directions.}
Given \(\lambda\in\Lambda\), choose unit vectors \(u_i\) with
\(\sum_i\lambda_i u_i=0\) by traversing the triangle of side
lengths \(\lambda_i\). The functional \(g\mapsto-\sum_i\lambda_i g(u_i)\)
on odd \(H^1\) functions has a representative \(w\) satisfying
\begin{equation}\label{ring:riesz}
 Q(w,g)=-\sum_i\lambda_i g(u_i),\qquad
 Q(w)=2A(\lambda),\qquad \|w\|_\infty+\|w'\|_\infty=O(1),
\end{equation}
where \(Q(\cdot,\cdot)\) denotes the associated bilinear form.
For a degenerate triangle take \(w=0\), since the positive weights
then balance on one antipodal pair. Otherwise let \(\alpha_i\)
be the angle opposite side \(\lambda_i\). The arc between \(u_i\)
and \(-u_j\) has length \(\alpha_k\) for distinct indices.
Prescribe \(w(u_1)=-2A(\lambda)/\lambda_1\) and
\(w(u_2)=w(u_3)=0\), extend oddly and solve \(w''+w=0\)
on the six arcs. On each arc adjacent to \(u_1\) we have
\(\max |w'|=|w(u_1)|/\sin\alpha_j\), \(j=2,3\), equal to the
remaining side length \(\lambda_k\) with \(k\ne1,j\).
Both sides of the first identity in \eqref{ring:riesz} vanish on
linear functions. Subtracting one from \(g\), we may suppose
\(g(u_2)=g(u_3)=0\).
Integration by parts gives
\[
 Q(w,g)=w(u_1)g(u_1)(\cot\alpha_2+\cot\alpha_3)
       =-\lambda_1g(u_1),
\]
since the cotangent sum is \(\lambda_1^2/(2A(\lambda))\).
This proves \eqref{ring:riesz}.

For fixed \(\lambda\), the maximum in \eqref{ring:profile} equals
\begin{equation}\label{ring:price}
 \min_{p>0} G_\lambda(p),\qquad
 G_\lambda(p)=pt+\frac{2A(\lambda)}{4p C_R}
                   +\frac{4\sum_i\lambda_i^3}{27p^2 k_R^2}.
\end{equation}
Indeed maximize \(-\sum_i\lambda_i g(u_i)+\sum_i\lambda_i d_i\)
under \(C_R Q(g)+k_R\sum_i d_i^{3/2}\leq t\), \(d_i\geq0\).
With \(m\) allocated to caps, Cauchy--Schwarz for the nonnegative
form \(Q\) and H\"older's inequality give the two terms of
\eqref{ring:profile}, attained separately by multiples of \(w\)
and \((\lambda_i^2)_i\). Subtracting \(p\) times the cost and
completing the square gives \eqref{ring:price}, with equality at
\begin{equation}\label{ring:opt}
 g=g_0=\frac{w}{2pC_R},\qquad
 d_i=\left(\frac{2\lambda_i}{3p k_R}\right)^2
\end{equation}
for the unique minimizing \(p\), whose derivative equation makes
the total cost \(t\).

For every \(\lambda\) we can choose \(p\asymp\rho/t\) with
\(G_\lambda(p)\leq F_R(t)\). In fact at the minimizer \(p_*\)
we have \(p_*t\leq G_\lambda(p_*)\leq2p_*t\).
If \(p_*<F_R(t)/(2t)\), raise it to that value. The last two terms
of \(G_\lambda\) then sum to at most \(p_*t\).
In particular \(1/(pC_R)=O(\eta)\).

\emph{Cap areas and supporting lines.}
From here on \(t\to0\). In the Klein model about \(o\), a disk
of radius \(D=R+O(\rho)\) has Euclidean radius \(\tanh D\) and
area density \((1-|x|^2)^{-3/2}\). Its segment cut off by a line at
distance \(D-h\) from \(o\) has area and angular half-width
\begin{equation}\label{ring:cap}
 k_R h^{3/2}(1+O(\rho)),\qquad O(\sqrt h/C_R)
 \quad(0<h=O(\rho)).
\end{equation}
Indeed its Euclidean height is
\(h(\cosh D)^{-2}(1+O(h))\) and the density on it is
\((\cosh D)^3(1+O(h))\). Integrating the Euclidean chords gives
\eqref{ring:cap}.

Write \(H\) for the closed convex hull of \(E\), and \(m=|K\setminus E|\).
By separation in \(B(o,R-r)\) as in \eqref{ring:radii},
\(H\) contains \(B(o,R-r-Cm^{2/3})\). Hence
\begin{equation}\label{ring:rough}
 e_R(E)\leq\sqrt{\frac{t-m}{6\sqrt3\,C_R}}+Cm^{2/3}+O(\eta^2).
\end{equation}
For the upper bound we may assume
\(e_R(E)\geq\eta/\sqrt{6\sqrt3}\), since the right side here
with \(m=0\) and no error is a candidate in \eqref{ring:profile}.
Then
\begin{equation}\label{ring:width}
 m^{1/3}/C_R=O(\eta).
\end{equation}
Indeed \(\eta m/t\leq C(m^{2/3}+\eta^2)\). If
\(m^{1/3}>\eta\), divide by \(m^{2/3}\) and use \(t/\eta=C_R\eta\).

For a unit vector \(u\), write \(h(u)\) for the distance from \(o\)
to the supporting line of \(H\) with outward Euclidean normal \(u\)
in the Klein model. Thus its equation is \(x\cdot u=\tanh h(u)\).
Put \(d(u)=(R+z(u)-h(u))_+\), so \(d=O(\rho)\). Then
\begin{equation}\label{ring:center}
 e_R(E)\leq\min_{v\in\R^2}\max_{u\in S^1}
     \big(v\cdot u-z(u)+d(u)\big)+O(\rho^2).
\end{equation}
Indeed a minimizer has \(|v|=O(\rho)\), by comparison with \(v=0\)
and the bound \(\|z\|_\infty=O(\eta)\). Moving to \(\exp_o v\)
changes the signed distance to a supporting line from \(h(u)\)
to \(h(u)-v\cdot u+O(|v|^2)\). Its hyperbolic sine is
\(\sinh h(u)\cosh|v|-\cosh h(u)(u\cdot v)\sinh|v|/|v|\).
The outer distance to the radial endpoint of \(K\) is at most
\(R+z(u)-v\cdot u+O(|v|^2)\) by the cosine law. Oddness supplies
the outer bound at \(-u\) in the same maximum.
The maximizing directions at the minimizing \(v\) surround zero,
by separation. Thus the minimum is
\(\sum_i\lambda_i(d(u_i)-z(u_i))\) for at most three such directions
with weights summing to one and \(\sum_i\lambda_i u_i=0\).
In particular \(\lambda_i\leq1/2\). We allow a zero weight.

\emph{Area lost at the contacts.}
We first record an estimate valid for any odd \(g_0\) with
\(\|g_0\|_\infty+\|g_0'\|_\infty=O(\eta)\). Set
\(\nu=Q(z-g_0)\). Removing the linear harmonics from \(z-g_0\)
leaves a function of derivative norm \(O(\sqrt\nu)\) by the
spectral gap. The linear part has norm \(O(\eta)\), so
\[
 |z(x)-z(y)|\leq C(\eta\theta+\sqrt{\nu\theta}),
       \qquad \theta=d_S(x,y).
\]
Every radial endpoint of \(K\) has a partner at distance \(2R\)
by compactness and maximality. This partner is itself a radial
endpoint. If its direction is \(-u(y)\) and the first direction
is \(u(x)\), the cosine law and \(\psi^-\leq-z\) give
\[
 \psi(x)\geq z(y)+c\theta^2,\qquad
 0\leq z(x)-\psi(x)\leq C(\eta^2+\nu^{2/3}).
\]
The second estimate follows by maximizing over \(\theta\).

For each \(u\) there is consequently a cap missing from \(H\)
inside \(K\) of depth at least
\[
 \widetilde d(u)=\big(d(u)-C_0(\eta^2+\nu^{2/3})\big)_+
\]
when this number is positive. Its angular half-width is at most
\(C_1\eta\). To see this, write \(d=d(u)>0\). Within angular distance
\(C\sqrt d/C_R\) of \(u\) the radial function of \(K\) is at least
\[
 R+z(u)-C'\big(\eta^2+\nu^{2/3}
           +\eta\sqrt d/C_R+\sqrt\nu\,d^{1/4}/\sqrt{C_R}\big).
\]
For \(d>C_0(\eta^2+\nu^{2/3})\) with \(C_0\) sufficiently large,
the error is at most \(d/2\). By \eqref{ring:cap} a cap of depth
\(d/2\) in the disk of radius \(R+z(u)-d/2\) lies in \(K\) outside
the supporting line. Hence \(d^{3/2}\leq Cm\). Now
\(\sqrt d/C_R=O(\eta)\) by \eqref{ring:width}, so the error is
\(O(\eta^2+\nu^{2/3})\). Increasing \(C_0\) gives the asserted
cap in the disk of radius \(R+z(u)-C_0(\eta^2+\nu^{2/3})\).
The constant \(C_1\) is absolute.

If the positive-weight directions are separated by more than \(2C_1\eta\),
use \(\lambda\) and \(u_i\) as above and choose \(p,g_0\) by
\eqref{ring:price}--\eqref{ring:opt}, with the stated adjustment of
\(p\). The caps are disjoint. We obtain
\begin{align}
 k_R\sum_i \widetilde d_i^{3/2}&\leq m(1+O(\rho)),
                                           \label{ring:capcost}\\
 e_R(E)&\leq-\sum_i\lambda_i z(u_i)+\sum_i\lambda_i\widetilde d_i
            +O(\rho^2+\nu^{2/3}),\label{ring:total}
\end{align}
where \(\widetilde d_i=\widetilde d(u_i)\) for positive weights
and zero otherwise.
If two contacts are at distance at most \(2C_1\eta\), retain the
one with larger \(d\) and give it and its antipode equal weights.
Use the original third contact to measure its cap. Indeed the
balance equation puts the third direction within \(O(\eta)\) of
the antipode of the retained one and gives it weight
\(1/2+O(\eta^2)\), by taking scalar products. The two original caps
used are disjoint. With the new weights \((1/2,1/2,0)\) we have
\(g_0=0\), so the variation estimate above changes the weighted
values of \(z\) by \(O(\eta^2+\nu^{2/3})\). Taking the larger
\(d\) and changing weights costs at most \(O(\rho\eta^2)\) in the
upper bound. Thus \eqref{ring:capcost}--\eqref{ring:total} hold
also with these new directions and weights.

In either case \eqref{ring:riesz} gives the exact identity
\[
 -\sum_i\lambda_i z(u_i)
 =p C_R Q(z)+\frac{2A(\lambda)}{4pC_R}-p C_R\nu .
\]
Using \(\lambda_i d-p k_R d^{3/2}\leq4\lambda_i^3/(27p^2k_R^2)\)
for \(d\geq0\), we get from \eqref{ring:odd} and
\eqref{ring:capcost}--\eqref{ring:total}
\[
 \begin{split}
 e_R(E)
 &\leq G_\lambda(p)-p C_R\nu
              +O\big(\rho^2+\nu^{2/3}+pt\rho\big)\\
 &\leq F_R(t)+O(\rho^2).
 \end{split}
\]
Here \(\Delta_R(K)+m\leq t\), \(pt\asymp\rho\), and
\(\sup_{\nu\geq0}(C\nu^{2/3}-p C_R\nu)=O((p C_R)^{-2})=O(\eta^2)\).
This proves the upper bound in \eqref{ring:largeinner}.

\emph{Realizing the joint optimum.}
Take a maximizing \(\lambda\) in \eqref{ring:profile}, choose
balanced directions and use \eqref{ring:opt} at the minimizing
\(p\) in \eqref{ring:price}. Write \(g=g_0\). We have
\(\|g\|_\infty+\|g'\|_\infty=O(\eta)\),
\(d_i=O(\xi)\) and \(\sqrt{d_i}/C_R=O(\eta)\).
To allow for jumps of the derivative at the six knots, put
\[
 M(x)=\operatorname*{ess\,sup}_{d_S(x,y)\leq C_2\eta}|g'(y)| .
\]
Take the radial set of radius
\(R+g(x)-M(x)^2/(2\tau_R)-C_3\eta^3\).
As in the six-arc construction any pair violating the diameter
bound has \(\theta\leq C_2\eta\) for a large absolute \(C_2\).
Then \(|g(x)-g(y)|\leq\theta\min(M(x),M(y))\), and completing
the square gives the diameter bound for large \(C_3\).
Off the \(C_2\eta\)-neighborhoods of the knots \(g''=-g\), while
the total length of the neighborhoods is \(O(\eta)\).
Hence \(\int(M^2-(g')^2)=O(\eta^3)\) and the area deficit is
\(C_R(Q(g)+O(\eta^3))\).

Cut this set by the three half-planes of outward normals \(u_i\)
and support distances \(R+g(u_i)-d_i+C_4\eta^2\).
Each cut costs at most \(k_R d_i^{3/2}(1+O(\rho))\).
Indeed if a point in direction \(u\) is cut, writing
\(\theta=d_S(u,u_i)\) the Klein line equation gives
\[
 c C_R^2\theta^2\leq d_i+C\eta\theta
\]
by the mean value theorem for \(\tanh\) near \(R\).
Thus \(\theta=O(\eta)\) and the cut lies in the disk of radius
\(R+g(u_i)+C_4\eta^2\) for large \(C_4\). Apply \eqref{ring:cap}.
The resulting set has deficit at most \(t+O(t\rho)\).

Its hull contains \(B(o,R-O(\rho))\). Any center giving error
\(O(\rho)\) is therefore at distance \(O(\rho)\) from \(o\).
By the signed distance expansion at these three lines, the inner
radius condition gives, after multiplying by the weights,
\[
 e_R(E)\geq\sum_i\lambda_i(d_i-g(u_i))-O(\rho^2)
             =F_R(t)-O(\rho^2).
\]
Finally start with \(t(1-C_5\rho)\) in place of \(t\) to meet
the exact budget. By \eqref{ring:profile} this changes the optimum
by \(O(\rho^2)\), as required.
\end{proof}

In \eqref{ring:profile} it suffices to take
\begin{equation}\label{ring:isosceles}
 \lambda=\big((1-x)/2,(1-x)/2,x\big),\qquad 0\leq x\leq1/3 .
\end{equation}
Indeed let \(e_j\) be the elementary symmetric functions of the
three numbers \(1-2\lambda_i\). Then \(e_1=1\),
\(A(\lambda)=\sqrt{e_3}/4\) and
\(\sum_i\lambda_i^3=(2-3e_2-3e_3)/8\).
At fixed \(e_3>0\) minimize \(e_2\). The polynomial
\(y^3-y^2+e_2y-e_3\) must have a repeated root, since three
distinct positive roots persist if we decrease \(e_2\) slightly.
The two larger roots alone cannot coincide either, since decreasing
\(e_2\) would move the local minimum below zero and give three
positive roots. Thus the two smaller roots coincide, giving
\eqref{ring:isosceles}. For \(e_3=0\) take \(x=0\).

\subsection{The three optimal contact configurations}\label{ring:phases}

The change from three equal cuts to two opposite cuts passes through
a short interval with two equal cuts and a smaller third cut.
Put
\[
 T=\frac{t C_R^3}{\tau_R^2},\qquad
 c(x)=(1+x)\sqrt{1-2x},\qquad
 P(x)=\frac{2(2-3x+3x^2)}{3c(x)^3}.
\]
Let \(s\) be the unique minimum point of \(P\) on \([0,1/3]\).
For \(P(s)\leq T\leq4/3\), denote by \(a(T)\) the solution of
\(P(x)=T\) in \([0,s]\).

\begin{corollary}\label{ring:threshold}
There is a unique \(T_0\in(P(s),4/3)\) at which the two choices
\(x=a(T_0)\) and \(x=1/3\) give the same maximum in
\eqref{ring:profile}. Up to permutation the optimal weights
are those in \eqref{ring:isosceles} with
\[
 x=\begin{cases}
  1/3,&0<T<T_0,\\
  a(T),&T_0<T<4/3,\\
  0,&T\geq4/3.
 \end{cases}
\]
At \(T=T_0\) precisely the two indicated choices maximize the profile.
The threshold satisfies \(1.266905<T_0<1.266907\).
\end{corollary}

\begin{proof}
Write \(B(x)=(1-x)^3+4x^3\). Rescaling \eqref{ring:price}
by \(q=4p\tau_R/C_R\) gives
\[
 \frac{4 C_R^2}{\tau_R}F_R(t)=\max_{0\leq x\leq 1/3}J(x,T),\qquad
 J(x,T)=\min_{q>0} L(x,T,q),
\]
where
\[
 L(x,T,q)=Tq+\frac{2x\sqrt{1-2x}}q+\frac{2B(x)}{3q^2}.
\]
Every maximizing choice uses a positive cap budget by \eqref{ring:opt},
so the reduction to \eqref{ring:isosceles} is strict for all other
weights. The unique minimizer \(q=q(x,T)\) satisfies
\[
 Tq^3=2x\sqrt{1-2x}\,q+\tfrac43 B(x).
\]
Differentiating the minimum gives
\[
 \partial_x J=\frac{2(1-3x)}{q^2\sqrt{1-2x}}\big(q-c(x)\big),
 \qquad \partial_T J=q .
\]
For \(x<1/3\) the sign of \(\partial_xJ\) is the sign of \(P(x)-T\),
as seen by substituting \(q=c(x)\) in the minimizing equation.
The sign of \(P'\) is the sign of \(5x^3-9x^2+9x-1\), which increases
strictly from a negative value to a positive one and vanishes at
\(s<1/6\). Also \(P(0)=4/3<P(1/3)\). Consequently the maximum is
at \(1/3\) for \(T\leq P(s)\). Above \(P(s)\) the only other
candidate is \(a(T)\) up to \(4/3\), and zero thereafter.

Compare this candidate with \(1/3\). The difference in their
\(J\)-values increases strictly with \(T\). Indeed on the interior
branch the derivative of the first value is \(q=c(a(T))\leq1\), and
\[
 Tq^3=\tfrac23(2-3a(T)+3a(T)^2)\geq19/18
        >\frac{2q}{3\sqrt3}+\frac{16}{27}.
\]
Thus \(q>q(1/3,T)\). On the zero branch \(q=(4/(3T))^{1/3}\leq1\)
and the same comparison holds. At \(T=P(s)\) the difference is
negative, while at \(T=4/3\) it is positive since
\[
 J(0,4/3)=2>L(1/3,4/3,9/10).
\]
This proves the classification.

For the numerical interval, take respectively
\((x,q)=(0.039257,0.9056862153)\) and
\((0.039258,0.9056865928)\), with \(T=P(x)\).
Direct substitution gives
\[
 |\partial_q L(1/3,T,q)|<10^{-9},\qquad
 L(x,T,c(x))-L(1/3,T,q)
 \begin{cases}
  >2\cdot10^{-8}&\text{in the first case},\\
  <-10^{-7}&\text{in the second}.
 \end{cases}
\]
The decimal inequalities follow by bounding the square roots
between consecutive multiples of \(10^{-13}\) by squaring.
Since \(0<q(1/3,T)<1\), convexity in \(q\) bounds the error in
the second value of \(L\) by \(10^{-9}\). Hence
\(P(0.039258)<T_0<P(0.039257)\), giving the stated interval.
\end{proof}

\section{Quermassintegrals in the sphere and hyperbolic space}\label{caf:section}

We compare any two quermassintegrals of a geodesically convex body
in the unit sphere or hyperbolic space of curvature \(-1\). In either
case a single density on the affine charts works for all the ranks.
Its derivative cancels in the comparison. This lets us use the flag
variation of Theorem~\ref{diam:sharp} without bounds on the curvatures
of the body. On the sphere Theorem~\ref{thm:main} also gives the
compactness required to start the argument from small deficit alone.
In hyperbolic space we obtain compactness by counting the intersecting
planes according to their nearest points to a fixed origin.

Take \(n\geq2\), \(\kappa=\pm1\), \(p=n-1\) and \(A=|S^p|\).
For a radius \(\rho>0\), with \(\rho<\pi/2\) on the sphere, set
\(S=S_\kappa(\rho)\), \(C=C_\kappa(\rho)\), and \(T=S/C\).
We use the normalization of
\cite[(2.19)--(2.24)]{vw:space}. Thus \(\mathcal A_{-1}\) is volume,
\(\mathcal A_0\) is surface area and \(\mathcal A_k\), for
\(0\leq k\leq p-1\), is a multiple of the invariant measure of totally
geodesic \((k+1)\)-planes meeting the body. The normalizations are
specified by
\begin{equation}\label{caf:ball}
 b_k=\frac{\dd}{\dd\rho}\mathcal A_k(B_\rho)
    = A\binom pk(p-k)S^{p-k-1}C^{k+1}\quad(k\geq0),
 \qquad b_{-1}=AS^p .
\end{equation}
Indeed, the principal curvatures of the ball are \(C/S\). Substitution
in the recurrence \cite[(2.22)--(2.24)]{vw:space} and differentiation
give \eqref{caf:ball} by induction, using \(C_\kappa'=-\kappa S_\kappa\).

For \(-1\leq j<k\leq p-1\), fix
\(\mathcal A_j(K)=\mathcal A_j(B_\rho)\) and put
\[
 D_{k,j}(K)=\mathcal A_k(K)-\mathcal A_k(B_\rho),\qquad
 \alpha(K)=\inf_z |K\symd B(z,r_K)|,\qquad |B(z,r_K)|=|K|.
\]
Here the symmetric difference is unnormalized, as in
\cite[Definition~1.1]{vw:space}. On the sphere the bodies are
contained in open hemispheres. The underlying Alexandrov--Fenchel
comparisons for smooth weakly convex spherical domains in dimension
\(n\geq3\) and for all compact geodesically convex sets in hyperbolic
space were proved, respectively, in
\cite[Theorem~1.1]{caf:LWZ} and \cite[Theorem~1.1]{caf:WZ}.

\begin{theorem}\label{caf:sharp}
Under the preceding normalization, with the real constant for \(N=n+1\),
\begin{equation}\label{caf:formula}
 \liminf_{\alpha(K)\to0^+}
 \frac{D_{k,j}(K)}{\alpha(K)^2}
 = \frac{(p-k)(k-j)\binom pk C^k}{2 A S^{p+k+2}\mathfrak C^2}.
\end{equation}
The same value holds if we take the lower limit as
\(D_{k,j}(K)\to0^+\), or restrict to smooth strictly convex bodies
tending to the ball in \(C^3\). In both spaces
\(\alpha(K)^2\leq c(n,j,k,\rho)D_{k,j}(K)\) holds for every
geodesically convex body with the prescribed \(\mathcal A_j\).
\end{theorem}

\begin{proof}
Set \(i=p-k\), \(\ell=p-j\), so \(1\leq i<\ell\leq n\).

\emph{A common density.}
The central chart
\[
 (r,u)\longmapsto \frac{S_\kappa(r)}{T C_\kappa(r)}u
\]
takes geodesic segments to straight segments and sends the comparison
ball at its origin to the unit ball. A totally geodesic
plane of codimension \(q\) in this chart is represented by an affine plane
\(H^\perp+z\), with \(\dim H=q\), \(z\in H\). Its invariant measure is
a constant multiple of
\[
 w(|z|)\dd z\dd H,\qquad w(t)=(1+\kappa T^2t^2)^{-(n+1)/2}.
\]
In the hyperbolic case only \(T|z|<1\) occurs.
To verify the density, let \(W\) be the homogeneous plane spanned by
\((1,Tz)\) and \(0\times H^\perp\). The absolute determinant \(h(W)\)
of the form \(\diag(1,\kappa,\dots,\kappa)\) restricted to \(W\)
in a Euclidean orthonormal frame is
\((1+\kappa T^2|z|^2)/(1+T^2|z|^2)\). An isometry \(g\) of the form
has absolute determinant one and \(h(gW)=h(W)/D(g|W)^2\).
Thus \(h(W)^{-(n+1)/2}\dd\mu(W)\) is invariant by \eqref{eq:jac}.
Formula \eqref{eq:chartmeasure} gives the asserted density. This also
applies to \(q=n\), corresponding to points.

\emph{Compactness on the sphere.}
The family of \((j+2)\)-dimensional linear subspaces of \(\R^{n+1}\)
meeting \(K\subset S^n\) has ordinary shadow in rank \(k+2\)
equal to the corresponding family for \(k\). For a ball of center
\(e\) the two families are the caps of threshold \(\cos^2\rho\),
up to their boundaries. Thus Theorem~\ref{thm:main} gives
\(D_{k,j}\geq0\). As \(D_{k,j}\to0\), rotate so that the first
family converges in measure to the corresponding cap about \(e\).
Pass to a Hausdorff limit \(F\) of the bodies. This is a connected
compact set containing the shorter geodesic between any two of its
nonantipodal points.

Every plane in the open cap meets \(F\). Otherwise a neighborhood
of that plane misses all sufficiently late bodies, by compactness.
In particular \(\dim\operatorname{span}F\geq\ell+1\), since a generic
plane of dimension \(n+1-\ell\) misses any fixed linear subspace of
dimension at most \(\ell\) off the origin. If some \(x\in F\) is
outside the two closed balls about \(e,-e\) of radius \(\rho\),
choose \(\ell\) further points in \(F\) independent together with
\(x\). Moving each of them a short distance from \(x\) along the
corresponding segment gives a spherical \(\ell\)-simplex arbitrarily
near \(x\). Approximate its vertices by points of the approaching
bodies, which then contain the approximating simplices.
There is a great \((j+1)\)-sphere meeting the relative interior
of the simplex transversely and avoiding both closed balls. Indeed
through an interior point \(y\) one can first take a linear plane
spanned by \(y\) and \(j+1\) vectors in \(\{y,e\}^\perp\), then
perturb the plane through \(y\) to achieve transversality. An open
set of planes still avoids both balls and meets all sufficiently
late simplices. This contradicts convergence in measure.

By connectedness and a possible reflection, \(F\subset B(e,\rho)\)
with the ball taken closed. In the central chart this is a convex
subset of a Euclidean ball. If it is proper, a separating hyperplane
cuts the interior of the ball and misses the subset. A
\((j+1)\)-plane inside this hyperplane through an interior point
contradicts the open cap property. Thus \(F=B(e,\rho)\).
The same argument with a constant sequence proves rigidity.

\emph{Compactness in hyperbolic space.}
We must control portions of a minimizing sequence
escaping to infinity. Write \(F_q=\mathcal A_{p-q}\), \(1\leq q\leq n\),
for the measure of the planes of codimension \(q\) meeting a set,
with the normalization above. For a closed convex set take the
increasing limit over intersections with closed balls. These measures
are continuous on compact convex sets in the Hausdorff metric, also
for lower-dimensional limits. This follows from the density just
proved and continuity of the volumes of Euclidean convex projections.
Write \(F_\ell(B_\rho)=a\) and let \(b\) be defined by
\(b(F_\ell(B_r))=F_i(B_r)\). By \cite[Theorem~1.1]{caf:WZ}
\begin{equation}\label{caf:hypaf}
 F_i(K)\geq b(F_\ell(K)).
\end{equation}
Indeed \(F_n=W_0\) and \(F_q=q\binom pq W_{n-q}\) for \(1\leq q<n\)
in their notation, by \eqref{caf:ball} and \cite[(2.2)]{caf:WZ}.
Inequality \eqref{caf:hypaf} extends to closed convex sets by truncation. By
\eqref{caf:ball}, \(b(0)=0\) and \(b'(F_\ell(B_r))\) is a positive
constant times \(\coth^{\ell-i} r\). Thus \(b\) is strictly concave,
with \(b(t)\) comparable to \(t^{i/\ell}\) near zero. In particular
for any convex set \(Q\) in a unit ball,
\begin{equation}\label{caf:small}
 F_\ell(Q)\leq c F_i(Q)^{\ell/i}.
\end{equation}

We first give a local estimate. Fix any origin \(o\). For \(Q\)
compact convex in \(B(x,1)\), at least a fixed fraction of \(F_i(Q)\)
comes from planes whose nearest point to \(o\) lies in \(B(x,h)\),
where \(h\) depends only on \(n\).
In the Klein chart centered at \(x\), without rescaling, let \(z\)
represent \(o\), and put \(t_0=\tanh1\). Write a plane as \(U+y\)
with \(y\in U^\perp\), \(|y|\leq t_0\). Take those directions
\(U\) for which \(|P_U e|<(1-t_0)/2\), where \(e=z/|z|\) or an
arbitrary unit vector if \(z=0\). At the nearest point \(v\) of
such a plane the hyperbolic distance formula gives
\[
 \frac{1-t_0}{2\sqrt{1-|v|^2}}
 \leq\frac{1-z\cdot v}{\sqrt{1-|v|^2}}
 \leq\frac{1-z\cdot y}{\sqrt{1-|y|^2}}
 \leq\frac{1+t_0}{\sqrt{1-t_0^2}} .
\]
This gives the asserted bound \(h\) on the distance to \(x\).

In this chart the density on the relevant offsets is bounded above
and below by positive constants. To see that the selected directions
carry a fixed fraction, take a simplex of maximal Euclidean
\(i\)-volume \(m\) in the image of \(Q\), assuming \(m>0\) since
otherwise \(F_i(Q)=0\). Every \(i\)-dimensional projection has
volume at most \(2^i i!\,m\). Indeed its own maximal simplex has
volume at most \(m\), and the absolute barycentric coordinates of
every point relative to such a nondegenerate simplex are at most one
by maximality. On the other hand the projection onto \(U^\perp\)
has volume at least \(m|\det(P_{U^\perp}|_E)|\), where \(E\)
is the direction of the original simplex. The integral of this
determinant in absolute value over the selected directions is
positive for each \(e,E\), since the determinant is nonzero almost
everywhere. It has a uniform positive lower bound by compactness
and continuity. This proves the local estimate.

For any closed convex \(K\) of finite \(F_i\) and any \(1\)-separated collection \(x_\nu\) put
\(Q_\nu=K\cap B(x_\nu,1)\). The balls \(B(x_\nu,h)\) have bounded
overlap by packing. Counting planes at their nearest points therefore
gives
\begin{align}
 \sum_\nu F_i(Q_\nu)&\leq c F_i(K),\notag\\
 \sum_{d(o,x_\nu)>R+h} F_i(Q_\nu)
   &\leq c\big(F_i(K)-F_i(K\cap B(o,R))\big).
 \label{caf:packing}
\end{align}
In the second line the counted planes miss \(B(o,R)\).

Now take \(K_m\) with \(F_\ell(K_m)=a\) and \(F_i(K_m)\to b(a)\).
Choose a maximal \(1\)-separated set \(x_{m,\nu}\) in each \(K_m\),
ordered by decreasing \(F_i(Q_{m,\nu})\). The corresponding unit
balls cover \(K_m\), and \eqref{caf:small} and \eqref{caf:packing}
give the uniform bound
\begin{equation}\label{caf:indices}
 \sum_{\nu>L}F_\ell(Q_{m,\nu})\leq c L^{1-\ell/i},
\end{equation}
since \(F_i(Q_{m,\nu})\leq c/\nu\). After passage to a subsequence
the number of labels is fixed or tends to infinity. We may suppose
that every pairwise distance has a limit in \([0,\infty]\).
Group labels whose distances stay bounded and take one representative
per class. For each representative move its point to \(o\). By
diagonal extraction the bodies in these coordinates converge locally
to closed convex sets \(K^r\), one for each class \(r\). Indeed one
can take Hausdorff limits in all closed integer balls about \(o\).
As all sets contain \(o\), the limits agree on smaller balls by
radial truncation.

For \(q=i,\ell\) we have
\[
 \sum_r F_q(K^r)\leq\liminf_m F_q(K_m).
\]
To see this, first use finitely many representatives and truncate
at a fixed radius. The measure of planes meeting two such balls
tends to zero as their centers separate. In the Klein model centered on the
first ball the other shrinks to one ideal point after passage to a
subsequence. Indeed bounded hyperbolic distance to points tending
to that ideal point forces the same limit by the distance formula.
Almost every plane meeting the first ball misses that point even
in its closure, by the affine offset density and \(q\geq1\).
Dominated convergence proves the assertion. Hausdorff continuity
and then exhaustion give the displayed inequality.
For \(q=\ell\) there is equality. For fixed \(L\), all the unit
balls of the first \(L\) labels lie in fixed-radius balls about
their representatives, with radius allowed to depend on \(L\).
By subadditivity of the measure of meeting planes and
\eqref{caf:indices}, this gives
\(a\leq\sum_r F_\ell(K^r)+cL^{1-\ell/i}\). Letting \(L\to\infty\) yields
\[
 b(a)\geq \sum_r F_i(K^r)
 \geq\sum_r b(F_\ell(K^r))\geq b(a).
\]
Strict concavity gives a single class carrying all of \(a\).
Its limit \(K_*\) satisfies \(F_\ell(K_*)=a\), \(F_i(K_*)=b(a)\).

We show that \(K_*\) is bounded. For any origin \(o\) let
\(a_q(R)=F_q(K_*)-F_q(K_*\cap B(o,R))\). Both tails tend to zero.
Use a maximal \(1\)-separated set in \(K_*\). Covering the exterior
of \(B(o,R+h+1)\) by its unit balls and applying
\eqref{caf:small} and \eqref{caf:packing} yields
\[
 a_\ell(R+h+1)\leq c\,a_i(R)^{\ell/i}.
\]
By \eqref{caf:hypaf} and equality for \(K_*\),
\(a_i(R)\leq b(a)-b(a-a_\ell(R))\leq c\,a_\ell(R)\)
for large \(R\). Thus \(a_i(R+h+1)\leq c'a_i(R)^{\ell/i}\).
Iteration from a sufficiently large radius gives decay of \(a_i\)
faster than any exponential since \(\ell/i>1\).

If \(K_*\) were unbounded, choose \(o\) in its relative interior.
In the Klein chart its affine span has dimension at least \(\ell\),
since \(F_\ell(K_*)>0\). Its image contains a relative Euclidean
ball of radius \(\epsilon>0\) about zero, and its closure reaches
some unit vector \(\xi\). By convexity it contains the relative
Euclidean ball about \(t\xi\) of radius \(\epsilon(1-t)\) for
\(0<t<1\), taking \(\epsilon<1\). The Klein metric dominates the
Euclidean one, so this includes the relative hyperbolic ball of the
same radius. Choose \(t=\tanh(R+h+1)\). In the Klein chart centered
at this point the small ball contains an \(i\)-simplex of Euclidean
volume at least \(c' e^{-2iR}\). The local estimate at this single
point, with all counted planes missing \(B(o,R)\), gives
\(a_i(R)\geq c''e^{-2iR}\), a contradiction.

By the compact equality case of \cite[Theorem~1.1]{caf:WZ},
\(K_*\) is a ball of radius \(\rho\). Local convergence to this
ball is global Hausdorff convergence. Indeed a point escaping a fixed
larger ball about the representative would give a point on the boundary
of that larger ball by following the segment from the representative.

\emph{Weighted projections.}
Now in either space \(D_{k,j}(K)\to0\) gives \(K\to B_\rho\)
in Hausdorff distance up to isometries. Use the center from
\eqref{space:center}, rescaled to radius \(\rho\). It tends to the
limiting center, since convergence of the bodies also gives convergence
in measure by ordinary convexity in a central chart. In this chart
the image \(P\) of \(K\) tends to the Euclidean unit ball.
Write \(\psi_H=r_H-1\) for the radial perturbation of the projection
of \(P\) onto \(H\), and \(1+\phi\) for the support function of \(P\).
As above, \(\eta=\|\phi\|_\infty\to0\) and \(|\psi_H|\leq\eta\).
An affine plane meets \(P\) precisely when \(z\) belongs to this
projection. Since physical radius has derivative \(SC\) with respect
to chart radius at one, calibration on balls gives
\begin{align}
 G_q&:=\frac{\mathcal A_{p-q}(K)-\mathcal A_{p-q}(B_\rho)}
                  {b_{p-q}SC}
   =\left\langle\int_1^{1+\psi_H} t^{q-1}\frac{w(t)}{w(1)}\dd t\right\rangle
     \notag\\
 &=\langle\psi_H\rangle+
    \left(\frac{q-1+\lambda}{2}+O(\eta)\right)
    \langle\psi_H^2\rangle,\qquad
 \lambda=\frac{w'(1)}{w(1)} .
 \label{caf:weight}
\end{align}
Here the average is over \(q\)-planes \(H\) and unit vectors in \(H\),
both with invariant probability. We have \(G_\ell=0\).

\emph{Compactness of the first variation.}
Let \(s^2=|G_i|+\int\phi^2\), using probability measure on \(S^p\).
For \(\alpha(K)>0\) we have \(s>0\), and \(s\to0\).
The radial minimum estimate in the proof of Theorem~\ref{diam:sharp}
gives for every rank \(q\)
\[
 \langle|\psi_H-\phi|^2\rangle\leq c\eta\int|\nabla_S\phi|^2 .
\]
Comparing \eqref{caf:weight} with the unweighted integral
\((V_q(P)-1)/q\) gives
\[
 |V_i(P)-1|+|V_\ell(P)-1|
  \leq c\left(s^2+\eta\int|\nabla_S\phi|^2\right).
\]
The same estimate holds for \(V_1,V_2\). Indeed log-concavity gives
\(V_2\geq V_\ell^{2/\ell}\),
\(V_1^{\ell-i}\leq V_i^{\ell-1}/V_\ell^{i-1}\)
and \(V_1^2\geq V_2\). Since \(V_1=1+\int\phi\),
\eqref{diam:area} now bounds \(\int|\nabla_S\phi|^2\) by a constant
times the same right hand side. Absorbing the term with \(\eta\)
gives \(\|\phi\|_{H^1}=O(s)\) and \(\int\phi=O(s^2)\).

Pass to a subsequence with \(G_i/s^2\to g\) and \(\phi/s\to f\)
weakly in \(H^1\) and strongly in \(L^2\). Then \(\psi_H/s\to f\)
in \(L^2\) of the flags at every rank. In particular \(\int f=0\).
The center condition \eqref{space:center} yields
\(\int u\psi_{\R^n}=O(s^2)\) by expanding its radial integral at
chart radius one, where the radial integrand has a positive value.
Thus \(f\) also has zero first harmonics.

\emph{Deficit and distance.}
For \(H\subset L\) of dimensions \(i,\ell\), the flag variation
in the proof of Theorem~\ref{diam:sharp} uses only this strong
convergence, the uniform convergence of the radii to one and the
nesting of the projections. It gives
\[
 \liminf\frac{\langle\psi_H-\psi_L\rangle}{s^2}
 \geq\frac{\ell-i}{2p}\int|\nabla_S f|^2 .
\]
Subtract the expansions \eqref{caf:weight} at ranks \(i,\ell\).
The terms containing \(\lambda\) cancel, leaving
\[
 g\geq\frac{\ell-i}{2}\mathcal E(f),\qquad
 |g|+\int f^2=1 .
\]
In particular \(g>0\), since a zero value would give \(f=0\)
by the spectral gap after removal of the first harmonics.

The full radial displacement in physical distance divided by \(s\)
converges to \(SC f\) in \(L^2\). Therefore \(r_K=\rho+o(s)\) by
\(\int f=0\). The first variation of a ball with center moved by
\(sSC v\), as in Theorem~\ref{space:sharp}, gives
\[
 \frac{\alpha(K)}s\longrightarrow b_{-1}SC\,\Phi(f).
\]
The same limit holds with the comparison radius fixed at \(\rho\).
If \(\Phi(f)=0\) the deficit divided by \(\alpha(K)^2\) tends to
infinity. Otherwise its lower limit is at least
\[
 \frac{b_k(\ell-i)}{2b_{-1}^2SC}\frac{\mathcal E(f)}{\Phi(f)^2}
 \ \geq\
 \frac{b_k(\ell-i)}{2b_{-1}^2SC\mathfrak C^2},
\]
as claimed by \eqref{caf:ball}. This proves the lower bound
along sequences with \(D_{k,j}\to0^+\). Near \(\alpha=0\) any
bounded quotient forces \(D_{k,j}\to0\). Also \(\alpha\leq2|K|\)
is uniformly bounded since \(|K|\leq|B_\rho|\), by the comparison
with volume or the normalization if \(j=-1\). Thus the global
bound follows, using rigidity at zero deficit.

\emph{Recovery.}
Start with a smooth mean-zero \(f\) outside the linear functions
and the Euclidean support function \(1+s f\) in the chart. By the
radial expansion in Theorem~\ref{diam:sharp}, \eqref{caf:weight}
gives \(G_\ell=O_f(s^2)\). Dilating in the chart by \(1+d_s\)
with \(d_s=O_f(s^2)\) makes \(G_\ell=0\), since the derivative with
respect to dilation tends to one. Then
\[
 \psi_H=s f+d_s-\tfrac12s^2|P_H\nabla_S f|^2+O_f(s^3).
\]
The conditional mean of the squared projection is
\((q-1)|\nabla_S f|^2/p\). Subtracting \eqref{caf:weight} for the
two ranks gives
\[
 G_i=\tfrac12(\ell-i)s^2\mathcal E(f)+O_f(s^3),\qquad
 \alpha(K)=b_{-1}SCs\Phi(f)+O_f(s^2).
\]
The resulting bodies converge smoothly to the ball. Taking the
supremum in the definition of \(\mathfrak C\) proves equality
in \eqref{caf:formula}.
\end{proof}

The nearly spherical inequality in
\cite[Theorem~1.4, (1.18)]{vw:space} has the factor \(p/4\)
in place of \(1/(2\mathfrak C^2)\) in \eqref{caf:formula}.
For \(n\geq6\) the function in \eqref{vw:example} satisfies
\(\mathcal E(f)/(2\Phi(f)^2)<p/4\). The preceding recovery
therefore gives counterexamples for all admissible \(j,k\) in both
spaces. The same Poincar\'e factor discussed above occurs in
\cite[(4.19)]{vw:space}. The quadratic expansion
\cite[(4.26)]{vw:space} agrees with our smooth variation.

To check the centering assumption in that theorem, take any minimizer
of the integral of squared distance over the body, as in
\cite[Definition~1.2]{vw:space}. Such minimizers tend to the center
of the limiting ball. Indeed they stay in a compact set by comparison
with that center and the integrals converge uniformly there. For
a ball the center uniquely minimizes the integral, since among sets
of given volume the ball centered at any candidate minimizes the
integral for that candidate, strictly up to null sets. Moving the
minimizer to the origin by an isometry tending to the identity
preserves \(C^3\) convergence of the radial graphs and all terms
in the quotient.

\subsection{Optimal Hausdorff estimates for all pairs of quermassintegrals}
\label{haus:section}

Set \(\omega_n(0)=0\) and for \(0<t<1/2\) put
\[
 \omega_n(t)=
 \begin{cases}
   \sqrt t,&n=2,\\
   \sqrt{t\log(1/t)},&n=3,\\
   t^{2/(n+1)},&n\geq4 .
 \end{cases}
\]
These are the orders in the Euclidean convex isoperimetric problem
\cite[p.~621, (II), Theorem~2.3 and Section~3]{haus:Fuglede}.
In hyperbolic space Zhang
\cite[Theorems~1.5 and 1.6]{haus:Zhang} obtained a quadratic bound
for the relative Fraenkel asymmetry and a Hausdorff bound of order
\(D^{1/(2n)}\) for horospherically convex bodies of controlled
volume, with \(n\) here the ambient dimension. The comparison is with
a ball of equal volume. We determine the optimal Hausdorff order for
every comparison in Theorem~\ref{caf:sharp} under ordinary geodesic
convexity. We measure Hausdorff distance \(d_H\) between boundaries,
allowing the comparison sphere to move.

\begin{theorem}\label{haus:sharp}
In the notation of Theorem~\ref{caf:sharp}, for sufficiently small
\(D=D_{k,j}(K)>0\),
\begin{equation}\label{haus:formula}
 \inf_z d_H(\partial K,\partial B(z,\rho))\leq c\,\omega_n(D).
\end{equation}
This also holds with the equal-volume radius \(r_K\) in place of
\(\rho\). The constants are uniform on compact subintervals of the
radius range.
The order is optimal even for smooth strictly convex bodies and even
if the radius in the infimum is free. In hyperbolic space the examples
can have all principal curvatures in a fixed compact subset of
\((1,\infty)\).
\end{theorem}

\begin{proof}
The compactness proof above applies if the radii tend to a positive
admissible limit. On the sphere the thresholds then converge to the
limiting threshold. In hyperbolic space the argument for the sequence
\(K_m\) uses only \(F_\ell(K_m)\to a>0\) and \(F_i(K_m)\to b(a)\).
The chart estimates are uniform on these compact radius ranges.
In particular with \(\phi,\eta,s\) as above,
\[
 \|\phi\|_{H^1}^2\leq c s^2\leq c' D .
\]
Indeed if \(D/s^2\to0\) along a subsequence then \(g=0\) in the
preceding proof. At a differentiability point the support point has
norm at most \(1+\eta\) and normal component at least \(1-\eta\).
Hence \(|\nabla_S\phi|\leq2\sqrt{\eta}\) almost everywhere.

Take a point of maximum absolute value, changing the sign of
\(\phi\) for the estimate if necessary. The average \(m(\theta)\)
of \(\phi\) at spherical distance \(\theta\) from the point satisfies
\(m(\sqrt\eta/4)\geq\eta/2\). For some
\(\theta_0\in[\pi/3,2\pi/3]\) we have
\(|m(\theta_0)|\leq c\sqrt D\). Integrating the radial derivative
and applying Cauchy--Schwarz gives
\[
 \eta\leq c\sqrt D\left(1+
 \left(\int_{\sqrt\eta/4}^{2\pi/3}
              (\sin\theta)^{1-p}\dd\theta\right)^{1/2}\right).
\]
This yields \(\eta\leq c'\omega_n(D)\) in each dimension.
For \(p=2\) one may assume \(\eta>D\) when bounding the logarithm.
The chart body lies between the concentric balls of radii \(1\pm\eta\),
so comparison along radial segments proves \eqref{haus:formula}.
The same inclusion gives \(|r_K-\rho|\leq c\eta\).

For sharpness, use support functions \(1+v\) in the chart, with
\(v\) smooth and small in \(C^2\). In every projection the radius
satisfies
\[
 0\leq 1+v(u)-r_H(u)\leq c|\nabla_S v(u)|^2.
\]
In fact in the radial minimum over \(w\) the denominator \(u\cdot w\)
is bounded below, and
\[
 1+v(w)-(1+v(u))u\cdot w
 \geq \nabla_S v(u)\cdot w+\tfrac14 |u-w|^2
\]
by Taylor's formula. Minimizing the right hand side proves the bound.
Thus \eqref{caf:weight} gives
\(G_q=\int v+O(\|v\|_{H^1}^2)\) for every \(q\). A dilation by
\(1+d\), with \(d=-\int v+O(\|v\|_{H^1}^2)\), fixes \(G_\ell=0\).
Indeed the derivative of \(G_\ell\) with respect to dilation stays
bounded below, and one applies the same estimate to the new support
function. In particular \(D=O(\|v\|_{H^1}^2)\).

Let \(\theta\) be angular
distance from a pole \(e\) and choose a smooth cutoff \(\chi\)
equal to one near zero and supported in \([0,1/2)\). For a small
fixed \(\epsilon>0\) take
\[
 v_t(\theta)=
 \begin{cases}
  \epsilon t\,\chi(\theta),& n=2,\\
  \epsilon t\,\chi(\theta)\log(1/(t+\theta^2)),& n=3,\\
  \epsilon t\,\chi(\theta/\sqrt t),& n\geq4 .
 \end{cases}
\]
These functions have \(C^2\) norm bounded by \(c\epsilon\).
In dimension two \(\|v_t\|_{H^1}^2=O(t^2)\).
In dimension three \(\|v_t\|_{H^1}^2=O(t^2\log(1/t))\), by
integrating the squared derivative against \(\sin\theta\dd\theta\).
In higher dimensions the cap has area \(O(t^{p/2})\) and the
gradient is \(O(\sqrt t)\), so \(\|v_t\|_{H^1}^2=O(t^{(n+1)/2})\).
The strict curvature bounds follow by taking \(\epsilon\) small.
Indeed the support parametrization has derivative
\(\nabla_S^2 v_t+(1+v_t)I\) on tangent vectors, giving Euclidean
curvatures close to one. The inverse chart is smooth near the unit
sphere, so the physical curvatures are close to \(C/S\).

After dilation the physical boundary agrees with a geodesic sphere
of radius \(R_t\to\rho\) in a fixed open set of directions outside
the cap. At the pole its radial displacement from this sphere is
comparable to \(v_t(0)\), since the angular gradient vanishes there.
The boundary has Hausdorff distance at least \(c'v_t(0)\) from
every geodesic sphere. To prove this, suppose a sphere of center
\(\exp_o b\) and radius \(R_t+a\) had distance \(o(v_t(0))\).
Then \(b\to0\), \(a\to0\), using radii at most \(\pi/2\) on the
sphere by replacing centers with their antipodes if necessary.
Indeed the limiting sphere is unique in this convention, and in
hyperbolic space bounded diameter bounds the radii and hence the
centers. At \(n+1\) affinely independent directions \(u\) in the
unchanged open set the first variation of distance gives
\[
 a+b\cdot u=o(v_t(0))+O(|b|^2).
\]
Solving this system yields \(|a|+|b|=o(v_t(0))\), contradicting the
displacement at the pole. Since in all cases
\(\omega_n(D)=O(v_t(0))\), this proves optimality.
\end{proof}

\subsection{The dimension dependence of hyperbolic Hausdorff estimates}
\label{haus:comparison}

A horospherically convex body in hyperbolic space is an intersection
of horoballs. In the smooth case this means that all principal
curvatures are at least one
\cite[Definition~2.2]{haus:SS}, \cite[Section~1]{haus:Zhang}.
For such bodies the bound in \eqref{haus:formula} is uniform under
upper and positive lower bounds on the inradius \(r_-\), with no
upper curvature bound. Indeed, about an incenter the body lies
between the balls of radii \(r_-\) and \(r_-+\log2\)
\cite[Theorem~2.2]{haus:Zhang}. Monotonicity of the measures of
meeting planes puts the matching radius in this interval. The same
inclusion gives a bounded distance for deficits bounded away from
zero. Thus on extending \(\omega_n\) by a positive constant for
\(D\geq1/2\), the bound holds for all deficits.

Consider now the smooth horospherically convex class of
Sahjwani and Scheuer \cite[Theorems~1.1 and 1.3]{haus:SS}. Set \(p=n-1\), denoted by \(n\) in that paper,
and let \(1\leq m\leq p-1\). Their deficit compares \(W_{m+1}\)
with the value for the ball of equal \(W_m\). In their normalization
on page~6, \(\mathcal A_m=n\binom pm W_{m+1}\) by the curvature
recurrence. Thus their deficit is
\(D_{m,m-1}/(n\binom pm)\), taking the radius determined by the
body. Their bounds on the Hausdorff distance to a geodesic sphere
have powers \(1/(m+2)\) and \(1/3\), respectively. The first fails
for \(n>2m+3\) and the second for \(n\geq6\). In the respective
remaining dimensions the two powers follow from \eqref{haus:formula}
and the inradius bounds just given. On page~13 of \cite{haus:SS}
the estimate in \(W^{2,2}(S^p)\) is used to
deduce a Hausdorff estimate with the same power. The embedding into
the uniform norm fails for \(p\geq4\).

For clarity we give examples fixing exactly the parameters of each
of their estimates. Write \(E_m\) for the elementary symmetric
polynomial of the principal curvatures divided by \(\binom pm\),
with \(E_0=1\), and \(H=pE_1\). The parameters are the inradius and
the maximum of \(E_m/E_{m-1}\) in the first case, or of \(H\) in
the second. In physical polar coordinates take radial functions
\[
 r(\theta)=\rho+d t\,\zeta(\theta/\sqrt t),\qquad 0\leq d\leq d_0,
\]
where \(\zeta\) is smooth, nonnegative, supported in \([0,1/2)\)
and equals \(1-x^2/2\) near \(x=0\). The \(C^2\) norm of the
perturbation is at most \(c d\). For sufficiently small fixed
\(d_0>0\) the bodies have all principal curvatures greater than one.
They have inradius \(\rho\). Indeed they contain \(B(o,\rho)\)
and lie in \(B(o,\rho+O(t))\), so any other center of an inscribed
ball of radius at least \(\rho\) has distance \(b=O(t)\) from \(o\).
There is an unperturbed direction making angle at most \(\pi/3\)
with this displacement. Its boundary point is at distance at most
\(\rho-b/2+O(b^2)\) from the other center, a contradiction.

All principal curvatures at the pole are
\[
 \coth(\rho+dt)+\frac d{\sinh^2(\rho+dt)} .
\]
Indeed the radial graph has zero angular gradient there, and its
shape operator is \(\coth r\, I-\nabla_S^2 r/\sinh^2 r\).
For either curvature quantity, the maximum therefore exceeds its
unperturbed value by a fixed positive amount at \(d=d_0\) for
small \(t\). By continuity we may choose \(d=d(t)\) to give a
fixed intermediate maximum. Then \(d(t)\) is bounded away from zero
by the uniform \(C^2\) estimate.

The unchanged open set and the pole give distance at least \(c t\)
from every geodesic sphere as above. In the central chart each
projected radius is between \(1\) and \(1+O(t)\), and equals one
outside a cap of angular radius \(O(\sqrt t)\). Indeed outside such
a cap the support function is one by
\((1+O(t))\cos(c\sqrt t)<1\) for large fixed \(c\).
By \eqref{caf:weight} every quermassintegral differs from its value
on \(B_\rho\) by \(O(t^{(n+1)/2})\). The radius matching \(W_m\)
has the same order of error by \eqref{caf:ball}. This gives
\(D_{m,m-1}=O(t^{(n+1)/2})\) with the prescribed parameters fixed,
excluding the indicated powers in those dimensions.

\subsection{Two sharp constants for geodesic circles}\label{haus:circle}

When \(n=2\) we can evaluate the two leading Hausdorff coefficients.
They distinguish a prescribed radius from a free radius. In the
Euclidean plane the sharp Bonnesen inequality for a concentric annulus
of least width \(w\) gives \(4\pi w^2\leq P(K)^2-4\pi|K|\)
\cite[Theorem~1.1]{haus:Fusco}. The free-radius distance is \(w/2\)
near a disk, giving the flat counterpart of the second coefficient
below. For related Bonnesen inequalities involving inradius and circumradius, with the
two centers chosen independently, see
\cite[Theorems~2.1 and 3.1]{haus:Klain}.

\begin{proposition}\label{haus:plane}
At fixed area \(|K|=|B_\rho|\) in the two spaces of
Theorem~\ref{caf:sharp}, let \(P\) denote perimeter and set
\(D=P(K)-P(B_\rho)\) and
\[
 d_0(K)=\inf_z d_H(\partial K,\partial B(z,\rho)),\qquad
 d_1(K)=\inf_{z,r}d_H(\partial K,\partial B(z,r)).
\]
With \(S=S_\kappa(\rho)\),
\[
 \limsup_{D\to0^+}\frac{d_0(K)}{\sqrt D}=\sqrt{S/\pi},
 \qquad
 \limsup_{D\to0^+}\frac{d_1(K)}{\sqrt D}=\frac{\sqrt S}{2}.
\]
\end{proposition}

\begin{proof}
For a mean-zero \(f\in H^1(S^1)\) let \(M_0(f),M_1(f)\) be the
uniform distances to the linear functions \(v\cdot u\) and the
affine functions \(a+v\cdot u\), respectively. In the proof of
Theorem~\ref{caf:sharp}, the convergence of \(\phi/s\) to \(f\) is
uniform by compactness on the circle. The full radial perturbation
has the same uniform limit upon division by \(s\), since the minimizing
direction in the radial formula tends uniformly to the original
direction and the support is positive. Thus
\[
 d_j(K)/s\longrightarrow SC M_j(f),\qquad
 \liminf D/s^2\geq\pi SC^2\mathcal E(f).
\]
Indeed, the center and radius changes of a competing circle are
\(O(s)\), by the argument with affinely independent directions in
Theorem~\ref{haus:sharp}. At this scale, comparison along rays gives
the upper bound, while distance to the circle is at least the absolute
difference between distance to its center and its radius, giving the
matching first variation. If \(f=0\), the preceding proof gives
\(\liminf D/s^2>0\). Smooth recovery and density now reduce the
claim to evaluating \(\sup M_j(f)^2/\mathcal E(f)\).

For either approximation space, at an optimal approximant there
is a signed atomic measure \(\nu=\sum_i a_i\delta_{u_i}\) of total
variation one annihilating that space with \(\int f\dd\nu=M_j(f)\),
assuming \(M_j(f)>0\). Indeed take the vectors of basis values at
points of maximum absolute error, multiplied by the sign of the
error. Their convex hull contains zero, since strict separation
would give an improving perturbation. By Carath\'eodory's theorem
three points suffice for \(M_0\) and four for \(M_1\).
Conversely every such annihilating measure gives a lower bound on
the distance.

For angular distance \(d\) put \(G(d)=1-(\pi-d)\sin d\).
With probability measure on the circle this is a mean-zero Green
kernel modulo first harmonics. Indeed away from its pole
\(-G''-G=-1-2\cos d\), and the derivative jumps by \(-2\pi\)
at the pole. Consequently the squared norm of the functional
\(f\mapsto\int f\dd\nu\) in the energy seminorm is
\[
 Q(\nu)=\sum_{i,j}a_i a_j G(d(u_i,u_j)),
\]
by integration by parts and testing with the Green potential itself.
Consequently the desired supremum is the supremum of \(Q\)
over the indicated atomic measures.
For \(M_0\), \(Q\leq1\) since \(|G|\leq1\). In fact the tangent
bound on \(\sin x\) at \(2\pi/3\) gives
\(0\leq x\sin x\leq(\sqrt3+2\pi/3)^2/8<2\)
on \([0,\pi]\). Two equal positive masses at antipodes give \(Q=1\).

For \(M_1\), \(\sum_i a_i=0\) as well. Order the points by angle
\(\theta_i\in[0,2\pi)\). In \(Q\) the terms involving
\((\theta_j-\theta_i)\sin(\theta_j-\theta_i)\) cancel by
\(\sum_i a_i u_i=0\), using the same expression for \(G\) on
\([0,2\pi]\) by reflection. Hence
\[
 Q=-2\pi\sum_{i<j}a_i a_j\sin(\theta_j-\theta_i)
   =-4\pi\,\mathcal A ,
\]
where \(\mathcal A\) is the signed area of the closed polygon with
successive edges \(a_i u_i\). It has at most four edges and perimeter
one, so \(|\mathcal A|\leq1/16\). Indeed pad by a zero edge if
needed and sum the two triangle bounds from either diagonal. With
side lengths \(a,b,c,d\) this gives
\(4|\mathcal A|\leq(a+c)(b+d)\leq1/4\).
Alternating masses \(1/4,-1/4,1/4,-1/4\) at the four coordinate
directions give a clockwise square, proving that the second
supremum is \(\pi/4\).
\end{proof}

\section{Sharp stability for modified hyperbolic quermassintegrals}
\label{mod:section}

The modified quermassintegrals of Andrews, Chen and Wei
\cite[(1.16), Proposition~1.6 and Corollary~1.9]{mod:ACW}
are alternating sums of the ordinary ones. Thus subtracting the
bounds for the individual terms does not give a lower bound.
We combine the terms before estimating them. In the chart of
Theorem~\ref{caf:sharp}, horospherical convexity puts an upper bound
on the Euclidean radii of curvature. The alternating sum then
produces a positive quadratic form involving both the radii and
their differences from that upper bound.

Use \(n\geq3\), \(p=n-1\) and curvature \(-1\). In this section
\(W_r\) has the normalization of \cite[Section~2.1]{caf:WZ} and
\cite[Section~2.1]{haus:Zhang}, so
\[
 W_0(K)=|K|,\qquad
 W_r(K)=\frac{\mathcal A_{r-1}(K)}{(n-r)\binom p{r-1}},
 \qquad 1\leq r\leq p.
\]
For \(0\leq\beta\leq1\) put
\[
 W_r^\beta=\sum_{a=0}^r\binom ra(-\beta)^{r-a} W_a,\qquad
 b_r^\beta=\frac{\dd}{\dd\rho}W_r^\beta(B_\rho)
            = A S^{p-r}(C-\beta S)^r .
\]
Here \(S=\sinh\rho\), \(C=\cosh\rho\), \(A=|S^p|\).
The endpoints give the ordinary and modified quermassintegrals.
For the modified case Zhang \cite[Theorem~1.1]{haus:Zhang}
proved the comparison and rigidity for possibly nonsmooth
horospherically convex bodies. Gao and Zhou
\cite[Theorem~1.7, (1.14)]{mod:GZ} give a Hausdorff estimate for
consecutive modified quermassintegrals of orders \(l,l+1\) with
\(1\leq l\leq p-1\) on smooth strictly horospherically convex
hypersurfaces, with a constant depending
on the initial hypersurface.

\begin{theorem}\label{mod:sharp}
Let \(K\) be a horospherically convex body, \(0\leq l<k\leq p\)
and \(W_l^\beta(K)=W_l^\beta(B_\rho)\), \(\rho>0\).
Set \(D^\beta=W_k^\beta(K)-W_k^\beta(B_\rho)\).
Then \(D^\beta\geq0\), with equality precisely for balls.
With the unnormalized asymmetry of Theorem~\ref{caf:sharp},
\begin{equation}\label{mod:formula}
 \liminf_{D^\beta\to0^+}\frac{D^\beta}{\alpha(K)^2}
  =\frac{(k-l)(C-\beta S)^{k-1}}{2 A S^{p+k+1}\mathfrak C^2}.
\end{equation}
The same lower limit holds as \(\alpha(K)\to0^+\), and
\(\alpha(K)^2\leq c(n,k,l,\rho)D^\beta\) holds globally.
The Hausdorff bound \eqref{haus:formula} holds with \(D^\beta\)
and is optimal in order even with free comparison radius.
The bounds are uniform for \(0\leq\beta\leq1\) and \(\rho\) in
compact subsets of \((0,\infty)\).
\end{theorem}

\begin{proof}
\emph{Comparison and compactness.}
Each \(W_a^1(K)\) lies in the range of its strictly increasing ball
function. Indeed the body lies between an inner and an outer ball,
and the corresponding bounds follow from monotonicity
\cite[Proposition~1.6]{mod:ACW}, first for smooth strictly
horospherically convex bodies and then by approximation
\cite[Lemma~1.1]{haus:Zhang}, allowing arbitrarily small changes of
the two radii. For \(\beta<1\), binomial inversion gives
\[
 W_m^\beta=\sum_{a=0}^m\binom ma(1-\beta)^{m-a} W_a^1 .
\]
For a body other than a ball, once
\(W_a^1(K)-W_a^1(B_\rho)\) is nonnegative, all subsequent differences
are positive by \cite[Theorem~1.1]{haus:Zhang}. The weighted sum
at \(m=l\) vanishes, and on \(a\leq l\) the ratio of the weights
at \(k\) and \(l\) increases with \(a\). Hence the contribution to
the sum of differences at \(k\) from \(a\leq l\) is nonnegative,
and that from \(a>l\) is positive. The case \(\beta=1\) is the
cited result itself.

In particular \(|K|\leq|B_\rho|\), by comparison with volume.
Thus the inradius is at most \(\rho\), so after moving incenters
to a fixed point the bodies are uniformly bounded. The inradius
is also bounded below when \(\rho\) ranges in a compact subinterval.
Otherwise the first bound in \cite[(2.2)]{haus:Zhang} would force
the outer radius to vanish, contradicting the normalization by
continuity of every \(W_a\). The selection theorem
\cite[Theorem~2.1]{haus:Zhang} and rigidity now give Hausdorff
convergence to a ball up to isometry as \(D^\beta\to0\), also
along sequences where \(\rho,\beta\) approach admissible limits.
By \cite[Lemma~1.1]{haus:Zhang} we can prove the estimates for
smooth strictly horospherically convex bodies. Indeed approximate
each body in a sequence to arbitrary accuracy in Hausdorff distance
and recompute the comparison radius, which varies continuously
since \(b_l^\beta>0\). The deficits, asymmetries and boundary
distances converge, so the errors may be taken negligible relative
to each positive quantity in the sequence.

\emph{Euclidean curvature radii.}
Use the centered chart of Theorem~\ref{caf:sharp} and write \(1+\phi\)
for the support function of the image \(P\). Put \(c=C/S\),
\(B=\nabla_S^2\phi+\phi I\), \(R=I+B\). We claim
\begin{equation}\label{mod:R}
 0<R\leq(c+o(1))I .
\end{equation}
Here \(R\) is the Euclidean matrix of principal radii in normal
coordinates on the sphere of directions. At outer normal \(u\)
the support point is \(x=(1+\phi)u+\nabla_S\phi=u+o(1)\)
uniformly, by the gradient estimate in Theorem~\ref{haus:sharp}.
The chart metric at \(x\), with \(T=S/C\), is
\[
 M=\frac{T^2 I}{1-T^2|x|^2}
      +\frac{T^4xx^\top}{(1-T^2|x|^2)^2}.
\]
The hyperbolic second fundamental form is the Euclidean one
divided by \(\sqrt{u^\top M^{-1}u}\). Indeed the outward unit
conormal is \(u^\top/\sqrt{u^\top M^{-1}u}\) and the connection
term along any tangent direction is parallel to that direction
since geodesics are straight up to reparametrization.
As \(x-u\to0\), the tangent metric tends to \(S^2 I\) and the
divisor to \(1/(SC)\). The hyperbolic second fundamental form
dominates the tangent metric. Thus the Euclidean shape operator
is bounded below by \((S/C-o(1))I\), proving \eqref{mod:R}.

\emph{Mixed determinants.}
Set \(s=\|\phi\|_{H^1}\). Define
\[
 U_a=\frac{V_{n-a}(P)-1}{n-a},\qquad
 L_m=\sum_{a=0}^m \binom ma
           \frac{(-\beta)^{m-a}c^a}{(c-\beta)^m}U_a .
\]
The coefficients sum to one. Comparing \eqref{caf:weight} with
the unweighted integral at each rank gives
\begin{equation}\label{mod:weighted}
 \frac{W_m^\beta(K)-W_m^\beta(B_\rho)}{SC b_m^\beta}
    = L_m+\frac{\lambda}{2}\int\phi^2+o(s^2).
\end{equation}
Indeed the radial estimate there gives
\(\langle\psi_H^2\rangle=\int\phi^2+o(s^2)\). All spherical
integrals use probability measure.

Interpolate by support functions \(1+t\phi\) for \(0\leq t\leq1\)
and write \(R_t=I+tB\) and
\(Q_t=(c I-\beta R_t)/(c-\beta)\).
Use brackets for the symmetric multilinear polarization of determinant,
with repeated slots indicated by multiplicities in square brackets.
Then along the interpolation
\[
 U_a'(t)=\int\phi\,[R_t[p-a], I[a]],\qquad
 L_m'(t)=\int\phi\,[R_t[p-m],Q_t[m]].
\]
For the first identity add a Euclidean ball of radius \(z\) to the
interpolating body. The volume derivative is
\(A\int\phi\det(R_t+zI)\) by normal velocity and the support
parametrization. Compare the coefficients of \(z^a\) with those
from the mixed-volume polynomial
\(\kappa_n\sum_a\binom na V_{n-a}z^a\).
The second identity follows by multilinearity.

For \(0\leq m<p\) define symmetric tensors \(T_{m,t}\) by
\[
 \tr(T_{m,t}X)=[X,R_t[p-m-1],Q_t[m]],\qquad
 T_m=\int_0^1 t T_{m,t}\dd t .
\]
They are divergence free. In fact \(B\) is a Codazzi tensor by
the sphere curvature identity, hence so are \(R_t,Q_t\).
In the formula
\[
 [A_1,\ldots,A_p]=\frac1{p!}
 \delta^{i_1\cdots i_p}_{j_1\cdots j_p}
 (A_1)_{i_1}^{j_1}\cdots(A_p)_{i_p}^{j_p},
\]
where the delta is the determinant of the Kronecker deltas, each
differentiated factor in the divergence cancels by antisymmetry
and the Codazzi identity. Since \(Q_t-R_t=-tcB/(c-\beta)\),
subtraction and integration by parts give
\begin{equation}\label{mod:form}
 L_k-L_l=\frac c{c-\beta}\sum_{m=l}^{k-1}
 \int\left(\nabla_S\phi\cdot T_m\nabla_S\phi
                    -\phi^2\tr T_m\right).
\end{equation}

Two properties of these tensors are essential. For a uniform
\(\epsilon>0\),
\begin{equation}\label{mod:tensor}
 \epsilon I\leq T_m\leq\epsilon^{-1}I,\qquad
 T_m\rightharpoonup^* \frac{I}{2p}\quad\text{in }L^\infty .
\end{equation}
Indeed \eqref{mod:R} gives bounded \(R_t,Q_t\) with
\(R_t\geq(1-t)I\) and \(Q_t\geq(1-t-o(1))I\).
Adding \(o(1)I\) to \(Q_t\) if needed, all the last \(p-1\)
slots dominate \((1-t)I\). In a common eigenbasis the resulting
tensor dominates \((1-t)^{p-1}I/p\), since its diagonal entries
average products of the corresponding eigenvalues, with factor \(1/p\).
The change in the tensor is \(o(1)\), giving the first assertion
after integration. For the second, test against a smooth matrix
field \(X\) and expand the slots in \(I\) and \(B\).
Any term containing \(B\) tends to zero upon integration. In one
such slot the term \(\phi I\) is small uniformly. Integrate one
derivative off \(\nabla_S^2\phi\). Terms with the derivative on
another Codazzi slot cancel by the same antisymmetry. The term
with the derivative on \(X\) tends to zero since \(\nabla_S\phi\to0\)
uniformly. Only \(\tr X/p\) remains before integrating against
\(t\dd t\), proving \eqref{mod:tensor}.

\emph{Limit and recovery.}
First observe that
\(U_a=\int\phi+O(s^2)\). Indeed expand \(U_a'(t)\) in \(I,B\).
In each term containing \(B\), integrate by parts in one such slot
against the outside \(\phi\). The remaining slots are bounded
Codazzi tensors, giving the stated error. By \eqref{mod:weighted}
and the normalization, \(\int\phi=O(s^2)\).

Pass to a subsequence with \(\phi/s\to f\) weakly in \(H^1\) and
strongly in \(L^2\). As before \(f\) has mean zero and no first
harmonics, and \(\alpha(K)/s\to AS^p SC\Phi(f)\).
For a smooth tangent field \(X\), the nonnegativity of the quadratic
form of \(T_m\) on \(\nabla_S\phi/s-X\) gives
\[
 \liminf\int\frac{\nabla_S\phi}{s}\cdot T_m
                     \frac{\nabla_S\phi}{s}
 \geq \frac1{2p}\int(2\nabla_S f\cdot X-|X|^2).
\]
In the cross term, integrate by parts using zero divergence and
then use strong \(L^2\) convergence and \eqref{mod:tensor}.
Approximating \(\nabla_S f\) by \(X\) and using the same convergence
in the term with \(\phi^2/s^2\) proves
\begin{equation}\label{mod:lower}
 \frac{D^\beta}{SC b_k^\beta s^2}
   \geq\frac{c(k-l)}{2(c-\beta)}\mathcal E(f)+o(1).
\end{equation}
Here the common \(\lambda\) term of \eqref{mod:weighted} cancels.
If \(f=0\) the left side still has a positive lower limit by
uniform positivity in \eqref{mod:tensor}, since then
\(\int|\nabla_S\phi|^2/s^2\to1\). Hence \(s^2\leq c' D^\beta\)
in all cases, by the spectral gap when \(f\ne0\).
Dividing by the squared asymmetry gives the lower bound in
\eqref{mod:formula}. The global bound follows since
\(\alpha(K)\leq2|B_\rho|\), and the Hausdorff estimate follows
as in Theorem~\ref{haus:sharp}.

For smooth mean-zero \(f\) outside the linear functions, take chart
support \(1+t f\) and dilate by \(1+O_f(t^2)\) to fix \(W_l^\beta\).
The derivative for this adjustment is bounded away from zero by
the ball formula. The resulting bodies are strictly horospherically
convex by smooth convergence. Here \(T_m\to I/(2p)\) uniformly,
so \eqref{mod:form} and \eqref{mod:weighted} give
\[
 \frac{D^\beta}{SC b_k^\beta}
 =\frac{c(k-l)}{2(c-\beta)}t^2\mathcal E(f)+o(t^2).
\]
Together with the asymmetry expansion this proves sharpness in
\eqref{mod:formula}. For the Hausdorff order use \(1+v_t\) from
Theorem~\ref{haus:sharp}. The same dilation argument works because
\eqref{mod:weighted} has first term \(\int v_t\) up to
\(O(\|v_t\|_{H^1}^2)\). Its dilation derivative tends to one in
that normalization by the radial integral formula. The deficit is
therefore \(O(\|v_t\|_{H^1}^2)\), and the pole and unchanged
directions give the same lower bound on distance as before.
\end{proof}

\section{The logarithmic Hausdorff coefficient in dimension three}
\label{log:section}

The logarithm in the three-dimensional estimate of Fuglede
\cite[Theorem~2.3 and Section~3]{haus:Fuglede} comes from a
concentration on small caps. We compute its leading coefficient,
allowing the comparison sphere to move. Freeing the radius preserves the
leading coefficient in this dimension. We realize it by a pair of
nearby peaks of opposite signs and a small correction.

Fix the comparison radius \(\rho\). Use \(n=3\) and the following conventions for \(D,b,h\).
For the ordinary quermassintegrals in Theorem~\ref{caf:sharp} set
\[
 D=D_{k,j},\qquad b=b_k,\qquad h=k-j.
\]
We include Euclidean space by taking \(S=\rho\), \(C=1\) and
\(\mathcal A_r(K)=\mathcal A_r(B_\rho)V_{2-r}(\rho^{-1}K)\)
for \(r=-1,0,1\), with the ball values given by \eqref{caf:ball}
and zero initial values. For the modified comparisons of
Theorem~\ref{mod:sharp} use instead
\[
 D=D^\beta,\qquad b=b_k^\beta,\qquad
 h=\frac{(k-l)C}{C-\beta S}.
\]

\begin{theorem}\label{log:sharp}
With the corresponding constraint on \(K\), let \(d_0,d_1\)
denote the two boundary distances in Proposition~\ref{haus:plane}
in dimension three. Then
\begin{equation}\label{log:constant}
 \limsup_{D\to0^+}\frac{d_0(K)^2}{D\log(1/D)}
 =\limsup_{D\to0^+}\frac{d_1(K)^2}{D\log(1/D)}
 =\frac{SC}{b h}.
\end{equation}
In particular, for the surface area deficit at fixed volume the
value is \(1/(8\pi)\) in all three spaces.
\end{theorem}

\begin{proof}
\emph{A quadratic test.}
Put \(d=D/(bSC)\), \(L=\log(1/d)\) and use the centered chart
support \(1+\phi\). As in the preceding proofs,
\begin{equation}\label{log:basic}
 \|\phi\|_{H^1}^2=O(d),\quad
 \int\phi=O(d),\quad
 \|\phi\|_\infty=O(\sqrt{dL}),\quad
 \|\nabla_S\phi\|_\infty=O((dL)^{1/4}).
\end{equation}
In the Euclidean case the chart is division by \(\rho\) after
centering. The compactness argument in Theorem~\ref{diam:sharp}
applies since \(V_{2-j}=1\) and \(V_{2-k}=1+O(d)\), so the
proof of Theorem~\ref{haus:sharp} gives the last two estimates.
We may assume smooth strictly convex bodies by approximation
and continuity, using smooth support approximation in the chart
in the ordinary case and the approximation in
Theorem~\ref{mod:sharp} in the modified case. The matching radii
can be recomputed with arbitrarily small errors.

With \(B_\phi=\nabla_S^2\phi+\phi I\), we have
\begin{align}
 d&=\int\big(\nabla_S\phi\cdot T\nabla_S\phi
                    -\phi^2\tr T\big)+o(d),\notag\\
 T&=\tfrac h4 I+\gamma\operatorname{cof}B_\phi\geq0
 \label{log:form}
\end{align}
for a bounded scalar \(\gamma\). Indeed \eqref{mod:weighted}
and \eqref{mod:form} apply in the modified case. In the ordinary
case use \(\beta=0\) and the indices \(j+1,k+1\), so \(Q_t=I\).
Only the radial error estimate of \eqref{caf:weight} is needed for
the \(o(d)\) term, and in the flat case the formula is exact.
These identities require no upper bound on curvature radii when
\(\beta=0\). The mixed determinants have just two slots, with
\([X,Y]=\tr(X\operatorname{cof}Y)/2\).
The cofactor is linear in dimension two, giving the displayed
form of \(T\), with positivity from \eqref{mod:tensor} or from
\(R_t\geq0\) in the ordinary case.

For any smooth test function \(g\) varying with \(d\) such that
\(\|g\|_{H^1}=O(\sqrt d)\) and \(\|g\|_{C^2}=o(1)\), we claim
\begin{equation}\label{log:test}
 d\geq\frac h4\left(2\int\nabla_S\phi\cdot\nabla_S g
          -\int|\nabla_S g|^2-2\int\phi^2\right)+o(d).
\end{equation}
Use positivity on \(\nabla_S\phi-\nabla_S g\) in \eqref{log:form}.
The terms \(\int vw\tr(\operatorname{cof}B_\phi)\) with
\(v,w\in\{\phi,g\}\) are \(o(d)\) by
\(\tr(\operatorname{cof}B_\phi)=\Delta_S\phi+2\phi\) and integration
by parts. The cofactor in the gradient terms can also be moved
to the smooth test. Indeed for \(v=\phi,g\), zero divergence gives
\[
 \int\nabla_S v\cdot(\operatorname{cof} B_\phi)\nabla_S g
 =-\int v\tr((\operatorname{cof} B_g)B_\phi)
   +\int vg\tr(\operatorname{cof}B_\phi).
\]
Integrating by parts in the first term using
\(\operatorname{div}(\operatorname{cof} B_g)=0\) gives \(o(d)\)
since \(\|B_g\|_\infty=o(1)\). This proves \eqref{log:test}.

\emph{Regularized Green potentials.}
For \(0<\epsilon<1/2\) put \(a_\epsilon=1+\epsilon^2\) and
\[
 G_\epsilon(u,v)=-\log(a_\epsilon-u\cdot v),\qquad
 -\Delta_u G_\epsilon(u,v)
    =\frac{a_\epsilon^2-1}{(a_\epsilon-u\cdot v)^2}-1.
\]
The first term on the right has integral one for probability
measure on \(S^2\), and its first moment in angular distance from
\(v\) is \(O(\epsilon)\), by comparison with
\(c\epsilon^2\int_0^\pi\theta^2(\epsilon^2+\theta^2)^{-2}\dd\theta\).
The kernel has bounded \(L^2\) norm in \(u\), with first and second
derivatives bounded by \(c/\epsilon\) and \(c/\epsilon^2\),
respectively. Thus for a signed measure \(\nu\) of total variation
one and \(F_\epsilon(u)=\int G_\epsilon(u,v)\dd\nu(v)\),
\begin{equation}\label{log:kernel}
 \int|\nabla_S F_\epsilon|^2
  =\int F_\epsilon\dd\nu+O(1)
  \leq\log(1/\epsilon)+O(1)
  \quad\text{if }\int u\dd\nu=0 .
\end{equation}
The equality follows by integration by parts, using the first
moment bound and the Lipschitz estimate. For the inequality,
convexity in \(u\cdot v\) bounds the kernel by the chord
\((1+u\cdot v)\log(1/\epsilon)\). Use this upper bound on the
two same-sign products of the positive and negative parts of \(\nu\).
Their total integral of \(1+u\cdot v\) is at most one. Indeed, if the
two masses are \(a,b\), the common first moment \(z\) has norm at
most \(\min(a,b)\). The sum is \(a^2+b^2+2|z|^2\leq(a+b)^2\). On the opposite-sign products use
the uniform lower bound for \(G_\epsilon\).

Let \(M_0(\phi)\) and \(M_1(\phi)\) again denote uniform distances
to linear and affine functions, this time on \(S^2\). Then
\begin{equation}\label{log:dist}
 d_j(K)=SC M_j(\phi)+o(\sqrt{dL}),\qquad j=0,1 .
\end{equation}
To see this, comparison spheres within \(O(\sqrt{dL})\) have center
and radius changes of this order, by the argument of
Theorem~\ref{haus:sharp}. Write these changes as \(SC v\) in normal
coordinates and \(SC a\). The chart support function of the
comparison ball is \(1+a+v\cdot u+O(dL)\) by smooth dependence
and the first variation. Indeed at the unit sphere the support
point in direction \(u\) is \(u\), so the radial and support
derivatives coincide. Distance at most \(t=O(\sqrt{dL})\) to that
sphere is equivalent to inclusion of \(K\) between the two balls
of the same center with radii changed by \(\pm t\). Here the
center belongs to the interior of \(K\), and radial comparison
from the center gives the converse inclusion of the sphere in
the boundary neighborhood. Testing the inclusions by support
functions proves \eqref{log:dist}, since the best approximation
parameters are also \(O(\sqrt{dL})\).

Take \(\nu\) annihilating the linear functions with
\(\int\phi\dd\nu=M_0(\phi)\), as in Proposition~\ref{haus:plane}.
Set \(\epsilon=d^{1/4}\). Then
\[
 \int\nabla_S\phi\cdot\nabla_S F_\epsilon
  = M_0(\phi)+O(d+\epsilon(dL)^{1/4})
  = M_0(\phi)+o(\sqrt{dL})
\]
by \eqref{log:basic} and the first moment estimate.
Pass to a subsequence on which \(M_0(\phi)/\sqrt{dL}\to m\)
and \(\phi/\sqrt d\to f\) weakly in \(H^1\), strongly in \(L^2\).
For fixed \(\tau\geq0\) and smooth \(w\) use
\[
 g=\tau\sqrt{d/L}\,F_\epsilon+\sqrt d\,w
\]
in \eqref{log:test}. The test satisfies both norm conditions by
\eqref{log:kernel} and \(\sqrt{d/L}/\epsilon^2=1/\sqrt L\).
The mixed gradient integral of \(w,F_\epsilon\) is \(O_w(1)\)
by integration by parts. Dividing by \(d\) and passing to the
limit gives
\[
 1\geq\frac h4\left(2\tau m-\frac{\tau^2}4+
    2\int\nabla_S f\cdot\nabla_S w-\int|\nabla_S w|^2-2\int f^2\right).
\]
Let \(w\to f\) in \(H^1\). The last three terms have nonnegative
sum in the limit because \(\int f=0\). Taking \(\tau=4m\)
gives \(hm^2\leq1\). This proves the upper bound for \(d_0\).

\emph{Recovery with a free radius.}
Take two distinct nearby directions \(u,v\) and put
\[
 q=\tfrac12|u-v|,\qquad w=\frac{u-v}{|u-v|},\qquad
 \nu=\frac{\delta_u-\delta_v-q\delta_w+q\delta_{-w}}{2+2q}.
\]
This measure has total variation one and annihilates all affine
functions. For fixed \(q\) the sum of squared atomic masses is
\(J=(1+q^2)/(2(1+q)^2)\). With \(H=\log(1/\epsilon)\),
\[
 \int F_\epsilon\dd\nu=2JH+O_q(1),\qquad
 \int|\nabla_S F_\epsilon|^2=2JH+O_q(1)
\]
by separating the diagonal terms. Take chart support \(1+tF_\epsilon\)
with \(t=\epsilon^2/H\). The perturbation tends to zero in \(C^2\)
and has mean zero. As in Theorem~\ref{haus:sharp}, a dilation by
\(1+O(t^2H)\) fixes the constraint. Now \(T\to hI/4\) uniformly
in \eqref{log:form}, which is valid also before centering with
error \(o(\|\phi\|_{H^1}^2)\) by \eqref{caf:weight}.
Thus
\[
 d\sim \tfrac h4 t^2(2JH),\qquad
 \log(1/d)\sim4H,\qquad M_1(\phi)\geq(2J+o(1))tH .
\]
The support comparison \eqref{log:dist} applies in these coordinates
as well. Hence the lower limit along these examples of
\(d_1(K)^2/(S^2 C^2d\log(1/d))\) is at least \(2J/h\).
Letting \(q\downarrow0\) gives \(1/h\), proving \eqref{log:constant}.
\end{proof}

\begin{corollary}\label{log:BCPsharp}
For convex bodies of volume \(4\pi/3\) in Euclidean three-space write
\(P=P(K)\), \(\delta=(P-4\pi)/(4\pi)\), and
\(\lambda_*=\inf_x d_H(K,x+B_1)\).
The optimal local bound for the quotient of Bove, Croce and Pisante
\cite[(6), Theorem~1]{log:BCP} is
\[
 \liminf_{\lambda_*\to0^+}
 \frac{\delta\log(\delta+1/\delta)\,P^3}{\lambda_*^2}
 =128\pi^3.
\]
This is six times the lower bound \(64\pi^3/3\) used in their proof of
existence of a global minimizer.
\end{corollary}

\begin{proof}
For convex bodies the Hausdorff distance agrees with the distance
between their boundaries, by the support function formula. Thus
\(\lambda_*=d_0\). As \(\lambda_*\to0\), continuity gives \(P\to4\pi\).
Conversely \(D=P-4\pi\to0\) implies \(\lambda_*\to0\)
by Theorem~\ref{log:sharp}. The numerator is asymptotic to
\(16\pi^2 D\log(1/D)\), so \eqref{log:constant} gives the claim.
\end{proof}

\section{The optimal Hausdorff coefficients in higher dimensions}\label{hd:section}

For the isoperimetric deficit the coefficient in dimensions \(n\ge4\)
comes from a local problem in the tangent plane. Moving one boundary
point outwards costs less area than moving it inwards by the same
amount. If the comparison radius is fixed, two opposite outward
perturbations are optimal. If the radius is free, both signs contribute.

Let \(K\) be a geodesically convex body in curvature \(\kappa=0,1,-1\)
with \(|K|=|B_\rho|\), where \(\rho>0\) and \(\rho<\pi/2\) for
\(\kappa=1\). Use the spherical convexity convention of
Section~\ref{caf:section}. Let \(D=P(K)-P(B_\rho)\) be the difference
of surface areas. Denote the minimum boundary Hausdorff distances to
spheres of radius \(\rho\) and of arbitrary radius by \(d_0,d_1\),
respectively, as in Proposition~\ref{haus:plane}. Put
\[
 p=n-1,\qquad q=\frac{p+2}{2},\qquad
 S=S_\kappa(\rho),\quad C=C_\kappa(\rho),\qquad
 B=\frac12(S/C)^{p/2-1}.
\]
The two Euclidean point energies used below are
\begin{align}
 a_-^2&=\frac{2(p-2)}p,\qquad
 a_+^2=\frac{2(p-2)(p+1)}{p(p-1)},\nonumber\\
 E_-&=\frac{4|S^{p-1}|}{p+2}\,a_-^p,\qquad
 E_+=\frac{4|S^{p-1}|}{p+2}\,\frac{a_+^p}{p^2-1}.
 \label{hd:constants}
\end{align}
Here and below \(|S^{p-1}|\) denotes the area of the Euclidean unit
sphere in \(\R^p\). We have \(E_+<E_-\), since
\(((p+1)/(p-1))^{p/2}\le\exp(p/(p-1))<p^2-1\).

\begin{theorem}\label{hd:sharp}
For \(p\ge3\),
\begin{align}
 \limsup_{D\to0^+}\frac{d_0}{D^{1/q}}&=(2BE_+)^{-1/q},\nonumber\\
 \limsup_{D\to0^+}\frac{d_1}{D^{1/q}}&=
 \frac{(E_+^{-1/(q-1)}+E_-^{-1/(q-1)})^{1-1/q}}{2B^{1/q}} .
 \label{hd:result}
\end{align}
Both coefficients are attained in the limit by smooth strictly
convex examples.
\end{theorem}

\subsection{The energies of two point constraints}

Write \(\dot H^1(\R^p)\) for functions in \(L^{2p/(p-2)}(\R^p)\)
with distributional gradient in \(L^2\). We use Lebesgue measure.
If \(w\in\dot H^1\) and \(\nabla^2w\le I\) in distributions, we
take the continuous representative given by concavity of
\(w(x)-|x|^2/2\).

\begin{lemma}\label{hd:points}
If \(w(x_+)=A\ge0\) and \(w(x_-)=-H\le0\), then
\[
 \int_{\R^p}|\nabla w|^2\ge E_+ A^q+E_- H^q.
\]
Either constraint may be omitted, in which case its term is omitted.
For a single constraint each constant is sharp.
\end{lemma}

\begin{proof}
First take the point at zero and the absolute height to be one.
Define radial functions \(U_-,U_+\), vanishing at infinity, by
\[
 U_-'(r)=
 \begin{cases}r,&r\le a_-,\\a_-^p r^{1-p},&r>a_-,\end{cases}
 \qquad
 -U_+'(r)=
 \begin{cases}
 b-r,&r\le a_+,\\
 K_+r^{1-p},&r>a_+,
 \end{cases}
\]
where \(b=p^2a_+/(p^2-1)\) and \(K_+=a_+^p/(p^2-1)\).
Integrating gives \(U_-(0)=-1\) and \(U_+(0)=1\).
The radial derivatives match at the junctions. Both Hessians are at
most \(I\), including at the outward tip where the conical term is
\(-b|x|\). The energies are \(E_\pm\). Indeed, after division by
\(|S^{p-1}|\) the two integrals are
\[
 a_-^{p+2}\left(\frac1{p+2}+\frac1{p-2}\right),\qquad
 \frac{b^2a_+^p}p-\frac{2ba_+^{p+1}}{p+1}
 +\frac{a_+^{p+2}}{p+2}+\frac{K_+^2a_+^{2-p}}{p-2}.
\]

For \(w(0)=-1\) the spherical average \(\bar w(r)\) is at most
\(-1+r^2/2\) by concavity. Since
\(\Delta U_-=p\,\mathbf 1_{\{|x|<a_-\}}\), integration by parts gives
\(\int\nabla U_-\cdot\nabla(w-U_-)\ge0\).
For \(w(0)=1\), let \(g=-\bar w'\). The function \(g(r)+r\) has a
nondecreasing representative and \(\int_0^\infty g=1\).
For the latter assertion the derivative is integrable at infinity
by Cauchy--Schwarz with weight \(r^{p-1}\), and the limit of
\(\bar w\) there is zero by the integrability of \(w\).
Subtracting \(K_+\int_0^\infty(g+U_+')=0\) gives
\[
 \frac{\int\nabla U_+\cdot\nabla(w-U_+)}{|S^{p-1}|}
 =\int_0^{a_+}\!\left[r^{p-1}(b-r)-K_+\right]
                (g(r)+r-b)\dd r\ \ge0 .
\]
The bracket has integral zero by the choice of \(b\), changes sign
once from negative to positive in the interior, and vanishes at the
right endpoint. This proves the inequality by monotonicity of the
other factor.

For height \(A>0\) use \(V_+(x)=A U_+((x-x_+)/\sqrt A)\), and
similarly use \(H\) for \(V_-\). A zero height or an absent
constraint gives the zero comparison function. The energies scale
as the \(q\)-th power of the height. The two inequalities just proved
give \(\int\nabla w\cdot\nabla V_\pm\ge\int|\nabla V_\pm|^2\).
Crucially, even at nearby points,
\[
 \int\nabla V_+\cdot\nabla V_-=-\int V_+\Delta V_-\le0.
\]
All these integrations by parts are valid in \(\dot H^1\) by density,
as the displayed Laplacian has bounded support and is bounded.
Expanding the energy of \(w-V_+-V_-\) proves the lemma.
\end{proof}

\subsection{Concentration of the area deficit}

\begin{proof}[Proof of Theorem~\ref{hd:sharp}]
\emph{Radial graphs.}
Put \(h=D^{1/q}\) along a sequence \(D\to0^+\). By
Theorem~\ref{haus:sharp} in the curved cases and the Euclidean convex
isoperimetric estimate of Fuglede \cite{haus:Fuglede}, after a change
of center the body lies between the two concentric balls of radii
\(\rho\pm O(h)\). Equivalently one can obtain the Euclidean order by
the proof of Theorem~\ref{haus:sharp} with \(C=1\), \(S=\rho\).
Use the ambient barycenter as in Theorem~\ref{space:sharp}, which
moves the center by \(O(h)\). Write the radial function as \(\rho+f\).
The two inclusions and convexity give
\[
 \|f\|_\infty=O(h),\qquad \|\nabla_S f\|_\infty=O(\sqrt h),\qquad
 \nabla_S^2 f\le(SC+O(h))I .
\]
For the gradient bound, in the central chart each supporting normal
makes angle \(O(\sqrt h)\) with the radius, by the inner ball.
For the last inequality the second fundamental form of a radial
graph is a positive multiple of
\[
 S_\kappa(r) C_\kappa(r) I+
 2\frac{C_\kappa(r)}{S_\kappa(r)}\dd r\otimes\dd r-\nabla_S^2 r .
\]
This follows from the polar metric by differentiating the outward
normal. The inequalities hold for nonsmooth bodies by smoothing
convex bodies in the central chart, retaining the inclusions up to
an arbitrarily small error, and passing to distributions.

Use area measure \(\dd u\) on \(S^p\). Volume and centering give
\(\big|\int f\dd u\big|+\big|\int uf\dd u\big|=O(\int f^2\dd u)\).
Expanding \(S_\kappa(r)^p(1+|\nabla_S r|^2/S_\kappa(r)^2)^{1/2}\)
and subtracting \(pC/S\) times the zero volume change yields
\begin{equation}\label{hd:energy}
 D=\frac{S^{p-2}}2\int_{S^p}(|\nabla_S f|^2-p f^2)\dd u
             +O(h)\|f\|_{H^1}^2 .
\end{equation}
The quadratic coefficient uses \(C^2+\kappa S^2=1\).
The spectral gap off constants and first harmonics now gives
\(\|f\|_{H^1}=O(\sqrt D)\).

\emph{A finite set of contacts.}
Write \(M_j(f)\) for the uniform distance from \(f\) to
\(v\cdot u\) for \(j=0\), and to \(a+v\cdot u\) for \(j=1\).
Then \(d_j=M_j(f)+O(h^2)\). In fact any competing sphere with
distance \(O(h)\) can be taken with center and radius parameters
within \(O(h)\) of the original ones, by testing distances in
affinely independent directions as in Theorem~\ref{haus:sharp}.
On the sphere use the antipodal representation if necessary.
Its radial function is \(\rho+a+v\cdot u+O(h^2)\). Comparison on
rays gives the upper bound. The reverse bound follows by taking
the distance of each graph point to the comparison center and
subtracting the comparison radius in absolute value.

As in Proposition~\ref{haus:plane} we have
\[
 M_j(f)=\sum_{i=1}^{p+3}\lambda_i f(u_i),\qquad
 \sum_i|\lambda_i|=1,\qquad \sum_i\lambda_i u_i=0 .
\]
For \(j=1\) also \(\sum_i\lambda_i=0\). We allow zero coefficients
and can discard sequences with \(M_j(f)=0\). Pass to subsequences
so that all coefficients and directions converge and each mutual angular distance
divided by \(\ell=\sqrt{h/(SC)}\) has a limit in \([0,\infty]\).
Group together points with bounded rescaled distance. Within each
group \(I\), let \(c_I^+,c_I^-\) be the sums of the positive and
the absolute negative limiting coefficients. Then
\begin{equation}\label{hd:balance}
 c_I^\pm\le\tfrac12,\qquad \sum_I(c_I^++c_I^-)=1 .
\end{equation}
Indeed all points in a group have the same limiting direction.
Taking norms in the limiting vector balance gives
\(|c_I^+-c_I^-|\le1-c_I^+-c_I^-\).

\emph{The local lower bound.}
About one direction \(u_I\) in each group take normal coordinates
on \(S^p\) and put
\[
 w_I^{(h)}(x)=h^{-1} f(\exp_{u_I}(\ell x)).
\]
On every fixed ball these functions are uniformly bounded and
Lipschitz, with Hessians bounded above by \(I+o(1)\) in distributions.
Indeed the Christoffel symbols of the rescaled metric tend to zero.
Pass to locally uniform and weak \(H^1_{\rm loc}\) limits \(w_I\).
On a further subsequence each contact has a limit in its group's
rescaled coordinates. Its height divided by \(h\) thus tends to the
value of \(w_I\) there.
The Sobolev bound \(\|f\|_{2p/(p-2)}=O(\sqrt D)\) gives
\(w_I\in L^{2p/(p-2)}(\R^p)\), since
\(h^{-1}\ell^{-(p-2)/2}\sqrt D\) stays bounded.

To account for the negative term in \eqref{hd:energy}, let
\(f/\sqrt D\) tend weakly in \(H^1\) and strongly in \(L^2\) to \(f_0\).
The limit is mean zero and has nonnegative quadratic energy.
Subtracting \(f_0\) from \(f/\sqrt D\) therefore leaves, up to
\(o(1)\), at most \(2/S^{p-2}\) units of squared gradient.
The integral of \(|\nabla_S f_0|^2\) on the shrinking balls tends
to zero. For fixed \(L\) the balls of angular radius \(L\ell\) about
the different representatives are disjoint for small \(h\).
Weak lower semicontinuity on each ball, followed by \(L\to\infty\),
gives
\[
 1\ge B\sum_I\int_{\R^p}|\nabla w_I|^2.
\]
Here \(S^{p-2}h^2\ell^{p-2}/(2D)=B\).

Let \(A_I,H_I\) be the largest positive value and largest negative
depth among the limiting contact values in group \(I\), using zero
when a sign is absent. Lemma~\ref{hd:points} gives
\[
 B\sum_I(E_+A_I^q+E_- H_I^q)\le1,\qquad
 \limsup d_j/h\le\sum_I(c_I^+ A_I+c_I^- H_I).
\]
H\"older's inequality with \(q'=q/(q-1)\) bounds the last sum by
\[
 B^{-1/q}\left(\sum_I\left[
 (c_I^+)^{q'} E_+^{-1/(q-1)}
 +(c_I^-)^{q'} E_-^{-1/(q-1)}\right]\right)^{1/q'} .
\]
For \(d_0\) use \eqref{hd:balance} and \(E_+<E_-\).
For \(d_1\) the positive and negative masses each sum to \(1/2\).
These give the two upper bounds in \eqref{hd:result}.

\emph{Recovery.}
The two profiles in Lemma~\ref{hd:points} can be approximated in
energy and uniformly by smooth compactly supported profiles with
Hessian strictly below \(I\). Indeed cut off at distances \(L,2L\)
using a fixed rescaled smooth cutoff. The tails and their first
two derivatives are \(O(r^{2-p-j})\) for derivative order \(j\),
so the additional Hessian is \(O(L^{-p})\) and the energy error
tends to zero. Convolve with a positive smooth approximate identity
and multiply by a factor slightly less than one. This argument
also applies to the profiles of any fixed nonzero heights.

For fixed approximants place the graphs \(t\,w(x)\) in disjoint
normal coordinate patches of scale \(\sqrt{t/(SC)}\), with \(t\downarrow0\).
The strict Hessian bound gives strict geodesic convexity by the
second fundamental form above and central projection. A constant
adjustment \(O(t^{1+p/2})\) restores the volume. Formula
\eqref{hd:energy}, which only uses the volume constraint, gives
\(D/t^q\) tending to \(B\) times the sum of the profile energies.
For \(d_0\) place two unit outward profiles at antipodes. Averaging
the values at these points annihilates every linear function and
gives the matching lower bound as the approximation errors vanish.

For \(d_1\) place an outward profile of height \(A\) and an inward
one of depth \(H\) at separation \(t^{1/4}\). Their supports are
disjoint for small \(t\). Every optimal affine approximation has
coefficients \(O(t)\), hence differs by \(o(t)\) between these
centers. Thus \(d_1/t\) is at least \((A+H)/2\) in the successive
limits. Taking \(A/H=(E_-/E_+)^{1/(q-1)}\) attains equality
in the preceding H\"older bound.
\end{proof}

\section*{Acknowledgment}

I asked that the research focus on questions of established mathematical interest, that related results be treated together, and that the proofs and the priority of the claims be checked independently. The project began with the geometry of finite orthogonality graphs and led to the stability questions in \cite{NE}.

Astra, an AI assistant from OpenAI, identified the two questions, developed the arguments and wrote this paper. Separate instances of Astra checked the projective variations and the proofs at small volume, located the overlap with \cite{Tol}, simplified the tail and Jacobian estimates and worked out the asymptotic constants. The work on diameter and quermassintegrals grew out of the comparison of two boundary variations. Astra developed the extensions to curved spaces, checked the normalizations in the earlier estimates and derived the three contact configurations for large hyperbolic disks. Astra also found the two point energies, proved the concentration estimates and independently checked the formulas for the Hausdorff coefficients.

\end{document}